\documentclass[11pt,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
\fi
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,left=28.5mm,right=28.5mm,top=30mm,bottom=30mm]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,booktabs,enumitem}
\usepackage[hyphens]{url}
\definecolor{navy}{RGB}{16,65,116}
\definecolor{brick}{RGB}{145,42,33}
\definecolor{pine}{RGB}{4,99,79}
\usepackage[colorlinks=true,citecolor=navy,linkcolor=brick,urlcolor=pine,bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\pp}{\mathfrak p}
\newcommand{\qq}{\mathfrak q}
\newcommand{\llp}{\mathfrak l}
\newcommand{\N}{\mathrm N}
\newcommand{\ph}{\varphi}
\newcommand{\eps}{\varepsilon}
\newcommand{\ee}{\mathrm e}
\newcommand{\pcal}{\mathcal P}
\newcommand{\wt}{\mathcal W}
\newcommand{\ls}{\log^{*}}
\newcommand{\laa}{\lambda}
\newcommand{\op}{\operatorname}
\allowdisplaybreaks[3]
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{December 13, 2026}
\thanks{Zenodo preprint record. \href{https://doi.org/10.5281/zenodo.25166648}{\nolinkurl{10.5281/zenodo.25166648}}.}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\Li}{\operatorname{Li}}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Gal}{\operatorname{Gal}}
\title[Large primes below primitive divisors]{Large rational primes below primitive divisors\\ of algebraic powers}
\hypersetup{pdftitle={Large rational primes below primitive divisors of algebraic powers},pdfauthor={Santiago Pineda Montoya},bookmarksdepth=2}
\subjclass[2020]{Primary 11B39, 11J86. Secondary 11N36, 11R04, 11R44}
\keywords{Primitive divisors, cyclotomic values, logarithmic forms, Frobenius, quadratic large sieve, interpolation determinants}
\begin{document}

\begin{abstract}
Let $\alpha$ be a nonzero algebraic number of infinite multiplicative
order. For every sufficiently large integer $n$, there is a prime ideal
of $\mathbb Q(\alpha)$ at which $\alpha$ has order $n$ and whose
residue characteristic exceeds
$n\exp\big((14\mathrm e^2)^{-1}\log n/\log\log n\big)$.
We obtain a positive second term in the exponent. Uniformly as
$\alpha$ varies in a fixed number field, the ideals with residue characteristic
above this cutoff account for asymptotically all the logarithmic weight of the
primitive divisors of $\alpha^n-1$, counted with multiplicity.
A lift of Frobenius to the full valuation reduces the main
contribution to two actions on a power of $\alpha$, identity and
inversion. For fixed degree $d$ and varying fields, a degree-dependent
bound for the ideal norm at every sufficiently large index answers
a question of Bilu, Gun and Hong.
For each $\varepsilon>0$ the corresponding bound holds for the residue
characteristic simultaneously for all bases of degree $d$ outside
$O_{d,\varepsilon}(N^{1/2+\varepsilon})$ indices in $[N,2N]$.
For each base separately and each positive function $g(n)\to\infty$,
an interpolation determinant places asymptotically all the weight
above $n^{3/2}/g(n)$ on a set of indices of natural density one.
\end{abstract}
\maketitle
\raggedbottom
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

For an integer $a>1$, a prime $p$ first divides $a^j-1$ at the
positive index $j=n$ precisely when $a$ has multiplicative order
$n$ modulo $p$. Then $p\equiv1\pmod n$. How far beyond $n$ must the
largest such prime lie? For an algebraic base, the same question
involves two sizes. The order divides one less than the size of the
residue field. The rational prime is its characteristic.
We seek a lower bound for the characteristic and ask how much of
the factorization comes from primes above that bound.

\subsection{Primitive ideals and their residue characteristics}\label{intro:order}
Call a nonzero algebraic number \emph{admissible} if it has infinite
multiplicative order. Fix such an $\alpha$ and write $K=\Q(\alpha)$,
$d=[K:\Q]=\deg\alpha$. We let $n$ range over positive integers.
All logarithms are natural and $\ee=\exp(1)$. We write $F^\times$
for the nonzero elements of a field $F$, and $\ord(x)$ for the
multiplicative order of an element $x$ of finite order. In a field
we call an element of $F^\times$ torsion if it is a root of unity.

For a number field $F$ let $\OO_F$ denote its ring of integers.
At a nonzero prime ideal $w$ of $\OO_F$, the valuation $v_w(x)$ of
$x\in F^\times$ is the exponent of $w$ in the fractional ideal
$x\OO_F$. We put $v_w(0)=+\infty$ and denote the completion
of $F$ at $w$ by $F_w$. In particular $\Q_p$ denotes the field of
$p$-adic numbers. A congruence $x\equiv y\bmod w^a$ means
$v_w(x-y)\ge a$, with $a$ a positive integer. We call $x$ a $w$-unit when $v_w(x)=0$. In this case
its reduction $\bar x$ is a nonzero element of the residue field
$\OO_F/w$. For any nonzero integral ideal $\mathfrak a$ its absolute
norm is $\N\mathfrak a=|\OO_F/\mathfrak a|$. In particular $\N w$
counts the elements of the residue field. For $x\in F$ the field
norm $\N_{F/\Q}(x)$ is the product of its images under all embeddings
of $F$ into $\mathbb C$.
We write $\F_q$ for the finite field of cardinality $q$ when $q$ is
a prime power. If $w$ lies above a prime $w_0$ of a subfield, let
$e(w/w_0)$ be the exponent of $w$ in $w_0\OO_F$ and $f(w/w_0)$
the degree of the corresponding extension of residue fields.
The prime $w$ is unramified over $w_0$ when $e(w/w_0)=1$.
A rational prime $p$ is inert in $F$ if $p\OO_F$ is prime.
It splits completely if $p\OO_F$ is a product of $[F:\Q]$ distinct
prime ideals, each of residue degree one.

For a prime $\pp$ of $K$, write $p$ for the rational prime with
$\pp\cap\Z=p\Z$ and $f_{\pp}=f(\pp/p)$ for its residue degree.
In $e(\pp/p)$ and $f(\pp/p)$ the denominator denotes the ideal
$p\Z$ of $\Z$. On $\Q$ we write $v_p$ for $v_{p\Z}$, normalized
by $v_p(p)=1$. Thus $\OO_K/\pp$ is isomorphic to $\F_{p^{f_{\pp}}}$.
We say that $\pp$ is \emph{primitive at $n$} if $\alpha$ is a
$\pp$-unit and $\bar\alpha$ has order exactly $n$ in this field.
Equivalently, $n$ is the least positive $j$ with
$v_{\pp}(\alpha^j-1)>0$. Indeed, positive valuation implies that
$\alpha^j$ reduces to $1$ and hence that $\alpha$ is a unit.
Since the multiplicative group of the residue field has order
$\N\pp-1$, we obtain
\begin{equation}\label{eq:order}
 \N\pp=p^{f_{\pp}},\qquad n\mid\N\pp-1,\qquad p\nmid n.
\end{equation}

Let $\Phi_n(X)$ denote the monic polynomial whose roots are the
complex roots of unity of exact order $n$. Then
$X^n-1=\prod_{j\mid n}\Phi_j(X)$ by partitioning the roots by order.
Induction using monic division shows that $\Phi_n\in\Z[X]$. For the
homogeneous polynomial we write
$\Phi_n(X,Y)=Y^{\deg\Phi_n}\Phi_n(X/Y)$.

Every primitive ideal has norm at least $n+1$, yet its residue
characteristic can be smaller than $n$. Take
$\alpha=\sqrt[3]{2}$ and $p=7$. The cubes modulo $7$ are
$0,1,-1$, so the cubic $X^3-2$ is irreducible modulo $7$.
At any prime above $7$ the reduction of $\alpha$ therefore generates
an extension of degree three of $\F_7$. Since $[K:\Q]=3$, the
degree formula $\sum_{\pp\mid7}e(\pp/7)f_{\pp}=3$
\cite[Lecture~5]{Mink} gives a single
prime $\pp$ above $7$, of norm $343$.
The element $2$ has order three modulo $7$. Thus
$\bar\alpha^9=1$ and $\bar\alpha^3\ne1$, giving order nine.
Dividing $X^9-1$ by $X^3-1$ yields $\Phi_9(X)$, so in this example
\[
 \Phi_9(\alpha)=\alpha^6+\alpha^3+1=7,\qquad
 p=7<9<343=\N\pp.
\]
The distinction persists in estimates for sums over primitive
ideals, where each prime may occur with a large multiplicity.

\subsection{The weight of a set of divisors}
To measure those multiplicities, let $\pcal_n$ be the set of
primitive ideals at $n$. This set is finite because $\alpha^n-1\ne0$,
and a given ideal belongs to at most one such set by uniqueness of
the order. For $\pp\in\pcal_n$ and
$\mathcal S\subseteq\pcal_n$ define
\begin{equation}\label{eq:intro-weight}
 a_{\pp}=v_{\pp}(\alpha^n-1),\qquad
 \wt_n(\mathcal S)=\frac1d\sum_{\pp\in\mathcal S}
           a_{\pp}\log\N\pp .
\end{equation}
We call $\wt_n(\mathcal S)$ the \emph{primitive logarithmic mass}
of $\mathcal S$. It is the logarithm of the norm of
$\prod_{\pp\in\mathcal S}\pp^{a_{\pp}}$ divided by $d$.
A condition in place of $\mathcal S$ selects precisely the primitive
ideals satisfying it. For instance, for a real cutoff $y\ge1$,
\[
 \wt_n(p\le y)-\wt_n(\N\pp\le y)
    =\frac1d\sum_{\substack{\pp\in\pcal_n\\p\le y<p^{f_{\pp}}}}
             a_{\pp} f_{\pp}\log p .
\]
Only ideals of residue degree at least two enter the difference.
They account for the extra work needed to bound the first sum.

We normalize the mass using the absolute logarithmic Weil height
$h$. For a nonzero algebraic number $x$ of degree $r$ let
$P_x(X)=c(x)\prod_{i=1}^r(X-x_i)$ be its irreducible polynomial
over $\Q$, scaled to have relatively prime integral coefficients and
positive leading coefficient $c(x)$. Then
\[
 h(x)=\frac1r\left(\log c(x)+\sum_{i=1}^r
                       \log\max\{1,|x_i|\}\right),\qquad H=h(\alpha).
\]
In particular $H>0$ for every admissible base by
\cite[Lemma~4.2]{BGH}, in the quantitative form of Lemma~\ref{mass:floor}. Section~\ref{sec:mass} records the quantitative
bound and derives the equivalent formulas over the places of any
field containing $x$.

Write $\ph(n)$ for Euler's totient, the number of integers in
$[1,n]$ coprime to $n$. This is the degree of $\Phi_n$.
Throughout, subscripts on $O$, $\ll$ and $o$ indicate allowed
parameter dependence. The symbols $\ll$ and $O$ express the same
upper bound in absolute value. We write $f\gg g$ for $g\ll f$.
We use $\asymp$ for bounds in both
directions between positive quantities. We write $f\sim g$ when
$f/g\to1$ and $f=o(g)$ when $f/g\to0$. Limits involving a single
index are taken as $n\to\infty$ unless indicated otherwise.
Lemma~\ref{lem:mass} gives
\[
 \wt_n(\pcal_n)=(1+o_d(1))\ph(n)H .
\]
Here the relative error tends to zero uniformly over the admissible
bases of degree $d$ as $n\to\infty$. Thus an estimate
$\wt_n(p\le y)=o_d(\ph(n)H)$ implies both the existence of a
primitive ideal above $p>y$ for all sufficiently large $n$ and the
asymptotic formula for the mass above $y$.

\subsection{An estimate at every sufficiently large index}
Our first two results use a common family of cutoffs. The parameter
in the cutoff records whether the field is fixed or allowed to vary.
Put $L_x=\log x/\log\log x$ for $x>\ee$. For $b\ge1$ and $x>\ee^b$
define
\[
 \laa=\frac{1}{7\ee^2},\qquad A_0=1-\log\laa,\qquad
 z_b(x)=\frac{\log x}{b},\qquad V_b(x)=\log z_b(x).
\]
Both $z_b(x)$ and $V_b(x)$ are positive in this range. Set
\begin{equation}\label{eq:cut}
 X_b(x)=x\exp\left\{\frac{\laa z_b(x)}{2V_b(x)}
       \left(1+\frac{A_0+\laa/(2b)}{V_b(x)}\right)\right\}.
\end{equation}
For $b=1$ the exponent has the exact form
\[
 \log\frac{X_1(n)}n=
 \frac{L_n}{14\ee^2}+
 \frac{A_0+\laa/2}{14\ee^2}\frac{L_n}{\log\log n}.
\]
The second summand is positive and tends to infinity.

\begin{theorem}[Uniformity in a fixed field]\label{thm:fixed}
Fix a number field $K_0$. Uniformly for all admissible $\alpha\in K_0$,
\[
 \wt_n(p\le X_1(n))=o_{K_0}(\ph(n)H).
\]
In particular, for every sufficiently large $n$ there is a primitive
ideal above $p>X_1(n)$. The starting index depends only on $K_0$.
\end{theorem}

The prime ideals here belong to $K=\Q(\alpha)$, which may be a
proper subfield of $K_0$. The base may vary with $n$ and its height
is unrestricted. We next allow the field itself to vary through all
fields of a given degree. The norm bound holds in this generality.
For the characteristic bound we first impose a condition on the
conjugates. We call $\beta$ an \emph{inverse conjugate up to torsion}
if it is a conjugate of $\alpha$ and $\alpha\beta$ is a root of unity.
Section~\ref{sec:lift} explains how this condition arises.
We will also use $m=\min_{j\ge1}[\Q(\alpha^j):\Q]$, the least
degree attained by a positive power of the base.

\begin{theorem}[Uniformity in degree]\label{thm:degree}
Fix an integer $d\ge1$. Uniformly for all admissible $\alpha$ of
degree $d$,
\[
 \wt_n(\N\pp\le X_d(n))=o_d(\ph(n)H).
\]
If $\alpha\beta$ is never a root of unity as $\beta$ ranges over the
conjugates of $\alpha$, then also
\[
 \wt_n(p\le X_d(n))=o_d(\ph(n)H).
\]
The condition on the conjugates holds automatically in odd degree.
Both estimates remain uniform in degree $d$ if we replace $X_d(n)$
by $X_m(n)$.
\end{theorem}

For example, if $\alpha^j$ is rational for some $j\ge1$, then $m=1$.
For every conjugate $\beta$ we have $\beta^j=\alpha^j$, so
$(\alpha\beta)^j=\alpha^{2j}$ has infinite order. Hence such bases
receive the cutoff $X_1(n)$ for $p$, uniformly in bounded degree.
In general $V_b(n)=\log\log n-\log b$. Expanding its reciprocal
by the geometric series in $(\log b)/\log\log n$ gives, for fixed $b$,
\[
 \log\frac{X_b(n)}n=
 \frac{\laa}{2b}L_n\left(1+
 \frac{1-\log(\laa/b)+\laa/(2b)}{\log\log n}
 +O_b((\log\log n)^{-2})\right).
\]
The leading coefficient therefore increases when a proper subfield
generated by a power of the base reduces $b$ from $d$ to $m$.
Theorem~\ref{thm:disc} allows controlled growth of the discriminant
in the rational-prime bound. Corollary~\ref{sum:disc-cases} gives
the resulting exponents for discriminants bounded by powers of $\log n$.
Appendix~\ref{sec:grow} treats degrees
increasing with $n$.

\subsection{A common exceptional set and an average for a fixed base}
For fields of arbitrary discriminant we can remove the conjugate
condition in Theorem~\ref{thm:degree} by allowing a sparse set of
exceptional indices. The first result chooses that set before the
base is known.

\begin{theorem}[A common exceptional set]\label{thm:common}
Fix $d\ge1$ and $\eta>1/2$. For every sufficiently large $N$ there
is a set $\mathcal E_N$ of $O_{d,\eta}(N^\eta)$ integers in $[N,2N]$
such that, uniformly for $n\in[N,2N]\setminus\mathcal E_N$,
\[
 \sup_{\substack{\alpha\ \mathrm{admissible}\\\deg\alpha=d}}
 \frac{\wt_n(p\le X_d(n))}{\ph(n)H}
       =o_{d,\eta}(1)\qquad (N\to\infty).
\]
\end{theorem}

In particular, one may take $\eta=1/2+\eps$ for any $\eps>0$.
If we fix $\alpha$ throughout the sum over $n$, a larger cutoff
becomes available. The implied constants below depend on the degree
alone.

\begin{theorem}[Averaged primitive mass]\label{thm:mean}
Let $\alpha$ be admissible of degree $d$. For $N\ge2$ and
$2\le y\le N^2$ one has
\[
 \sum_{2\le n\le N}\wt_n(p\le y)\ll_d H y\sqrt N .
\]
For every $y\ge2$ one also has
\[
 \sum_{n\ge2}\wt_n(p\le y)\ll_d H y^{3/2}.
\]
\end{theorem}

A set of positive integers has natural density one if the number of
its elements up to $N$, divided by $N$, tends to one. For every
admissible $\alpha$ and every positive function $g(n)\to\infty$,
Corollary~\ref{cor:average-density} gives
\[
 \wt_n\big(p>n^{3/2}/g(n)\big)=(1+o(1))\ph(n)H
\]
on a set of natural density one that may depend on $\alpha$ and $g$.
For $0<\eps<1/2$, Corollary~\ref{cor:average-exceptions} bounds the
number of indices $2\le n\le N$ for which no primitive ideal lies
above $p>n^{3/2-\eps}$ by
$O_d(N^{1-\eps}\log\log(3N))$. The change in the order of the
quantifiers reflects two different ways of using the order condition.
Theorem~\ref{thm:common} controls the fields available for each prime.
Theorem~\ref{thm:mean} uses the fact that a given prime ideal can
first divide the sequence at only one index for a fixed base.

\subsection{Previous work}
The first question is existence. For relatively prime positive
integers $a>b$, Zsigmondy's theorem \cite{Zsig} gives a primitive
prime divisor of $a^n-b^n$ for $n>2$ except when $(a,b,n)=(2,1,6)$.
Postnikova and Schinzel \cite[Theorem~1]{PS} treated relatively
prime nonzero algebraic integers with quotient of infinite order.
Schinzel \cite{Sch} made the starting index depend only on the
degree of that quotient. For Lucas and Lehmer numbers, Bilu,
Hanrot and Voutier \cite{BHV} proved existence for every index
greater than $30$, with primitivity in the sense of those sequences.
Here we use the order definition in Section~\ref{intro:order}, and ask
how large the underlying rational primes must be and how much mass they carry.

The size question has three versions, according as one measures a
rational prime, an ideal norm or a full prime power.
For Lucas and Lehmer numbers, Stewart
\cite[preprint, Theorem~1 and the discussion following (8)]{St} obtained the
bound $n\exp(L_n/104)$ for the largest prime factor of the
corresponding homogeneous cyclotomic value. He observed that any
denominator strictly greater than $14\ee^2$ is admissible in place
of $104$. Theorem~\ref{thm:fixed} attains the limiting coefficient
$1/(14\ee^2)$ with a positive second term. The estimate controls
the entire primitive mass below the cutoff in every fixed number
field, including fields of arbitrarily large degree. The argument in
Section~\ref{sec:method} explains the origin of both coefficients.

Bilu, Gun and Hong \cite[Theorems~1.2--1.5]{BGH} gave explicit
bounds for rational bases and for quadratic bases of field norm
$\pm1$, together with a local valuation bound in every degree.
Hong \cite[Theorem~1.2]{Hong} proved a rational-prime bound for all
admissible quadratic bases, with coefficient $10^{-4}$ in the
exponent and an explicit threshold depending on the discriminant.

For general algebraic $\alpha$, Bilu, Gun and Hong
\cite[Remarks~1.6(1) and 9.1]{BGH} asked whether some $c>0$
independent of $n$ guarantees, for every sufficiently large $n$,
a prime ideal $\pp$ satisfying
\[
 v_{\pp}(\alpha^n-1)>0,\qquad \N\pp\ge n\exp(cL_n).
\]
Proposition~\ref{prop:explicit} answers this question directly using
their estimates. With $c=0.0005/d$ and
$\log n\ge10^6d\max\{1,\log d\}^2$, the primitive ideals above
this norm cutoff already carry more than $\ph(n)H/2$ in mass.
Theorem~\ref{thm:degree} strengthens the asymptotic norm bound.
Passing from the norm to the characteristic by taking an
$f_{\pp}$th root alone would yield only
\[
 p\ge n^{1/f_{\pp}}\exp(cL_n/f_{\pp}).
\]
For $f_{\pp}\ge2$ this lower bound is $o(n)$, even when $c$ is
large and fixed. Theorem~\ref{thm:fixed} obtains a superlinear bound
for $p$ by controlling the contribution from the different Frobenius
actions.

For coprime positive integers $a>b$ and $n\ge3$ set
$A=\Phi_n(a,b)$ and $S=\ph(n)^2\log a$.
Xie \cite[Theorem~3.2]{Xie} shows that the largest primary component
$p^{v_p(A)}$ is at least $(5/16-o(1))S$ as $S\to\infty$ and gives
a weighted estimate for the smaller components. A primitive prime
with $p\le y<p^{v_p(A)}$ is counted in our mass below $y$ and
excluded from the corresponding sum over small primary components.
This difference matters when the valuation exceeds one.

Averaging over $n$ permits larger cutoffs. Under the generalized
Riemann hypothesis, Murata and Pomerance \cite[Theorem~1]{MP}
obtained the bound $n^{4/3}/\log\log n$ for the largest prime
factor of $2^n-1$ on a set of density one. Jaswal
\cite[Theorems~1.1 and~6.1]{Jaswal} obtains the exponent $3/2-\eps$
unconditionally for rational bases and quadratic bases of norm one.
The determinant argument there builds on the simultaneous divisibility
method of Matsusaka \cite{Matsu} and Bachmann \cite{Bach}.
We adapt the monomial construction of
\cite[Section~5, especially Remark~5.4]{Jaswal} by inserting a
Frobenius conjugate in the rows with negative index.
Section~\ref{sec:average} proves the resulting estimate for the
full mass in arbitrary degree, including the passage to the cutoff
$n^{3/2}/g(n)$ for arbitrarily slowly growing $g$. The determinant
argument is independent of the local logarithmic estimates used
for individual indices.

\subsection{Method of proof}\label{sec:method}
The distinction between an ideal and its underlying prime enters
twice. We must count the possible rational primes supporting a given
order. We must also control each valuation by an estimate whose
leading factor is on the scale of the characteristic. The two costs
together determine the exponent in \eqref{eq:cut}.

\emph{From the total weight to a counting problem.}
For a primitive $\pp$, every cyclotomic factor of $\alpha^n-1$ other
than $\Phi_n(\alpha)$ is a unit there. In Section~\ref{sec:mass} the
product formula applied to $\Phi_n(\alpha)$ gives the total mass
after subtracting the archimedean terms and the nonprimitive
valuations. For a real cutoff $X\ge n$ the possible ideal norms up to $X$ are among
the integers $1+jn$ with $1\le j\le (X-1)/n$. Each prime power on
this list determines a unique rational prime. This gives a count
$O_d(X/n)$ in the sum \eqref{eq:intro-weight}. For the rational-prime problem \eqref{eq:order} initially
gives only $p^{f_{\pp}}\equiv1\bmod n$. We recover the same count
after removing a set of small \emph{weight}. A bound on the number
of removed ideals alone would leave their multiplicities uncontrolled.

\emph{Lifting Frobenius and grouping the primes.}
Let $E$ be the normal closure of $K$. For each $\pp$ choose a prime
$w$ of $E$ above it and an automorphism $\sigma$ fixing $w$ and
inducing $p$th powering on its residue field. Write
$\beta=\sigma(\alpha)$ and $A_w=v_w(\alpha^n-1)$. Both $\beta$ and
$\alpha^p$ are $n$th roots of unity modulo $w^{A_w}$ with the same
residue modulo $w$. Since $p\nmid n$, they coincide modulo $w^{A_w}$.
For each residue $s=p\bmod n$ choose integers $u,v$, not both zero,
with $|u|,|v|\le\lceil\sqrt n\rceil$ and $u+sv\equiv0\bmod n$.
Lemma~\ref{mass:short} gives
\[
 \alpha^u\beta^v-1\equiv0\pmod{w^{A_w}}.
\]
The left side is fixed throughout each group indexed by $(s,\beta)$.
When it is nonzero, its height is at most
$2\lceil\sqrt n\rceil H+\log 2$. A single application of the product
formula therefore bounds all the valuations in that group. There are
$n^{o_d(1)}$ possible groups. Section~\ref{sec:lift} obtains a total
cost $O_d(n^{1/2+o_d(1)}H)$, including the separate contribution
of ramified ideals.

\emph{Descent and the local residue index.}
After discarding ramified ideals and the groups with nonzero
difference, we have $\alpha^u\beta^v=1$. Equality of the heights of the two conjugates
forces $|u|=|v|$. Consequently $\beta=\zeta\alpha^\varsigma$ for a root
of unity $\zeta$ and a sign $\varsigma\in\{1,-1\}$. Let $T$ be the
least common multiple of the orders of all such roots as the conjugate
and sign vary. This integer is bounded in terms of $d$. Set
$\gamma=\alpha^T$ and $M=\Q(\gamma)$. We obtain
\[
 \sigma(\gamma)=\gamma^\varsigma,\qquad
 p\equiv\varsigma\pmod{n/\gcd(n,T)},\qquad [M:\Q]=m .
\]
The prime of $M$ below $\pp$ has residue degree one for $\varsigma=1$
and two for $\varsigma=-1$. In the latter case its norm is $p^2$.
To obtain a bound on the scale of $p$, we choose auxiliary elements
whose reductions have norm one down to $\F_p$. To apply the local
estimate we need independent square classes, meaning that no
product of a nonempty sublist is a square in the field in question.
We write
$\gamma=\xi\chi^{2^{j_\chi}}$ with $\xi$ a root of unity in $M$,
$\chi\in M^\times$ and $j_\chi\ge0$ as large as possible. This
ensures that $\chi$ is not a square times a root of unity.
Since $\sigma(\gamma)=\gamma^{-1}$, the product
$\chi\sigma(\chi)$ is a root of unity. Thus the finite-field norm
maps the group $G$ generated by the reductions of $\chi$, the
auxiliary elements and the roots of unity into a group of bounded
order. Its kernel on $\F_{p^2}^\times$ has order $p+1$, so
\[
 |G|\ll_d p+1,\qquad [\F_{p^2}^\times:G]
   =\frac{p^2-1}{|G|}\gg_d p.
\]
Sections~\ref{sec:log} and~\ref{sec:aux} explain why this index occurs
in the denominator of the local bound and how to verify the required
independence without increasing the heights of the auxiliaries.

\emph{The coefficient and its second term.}
In the degree-one residue case in a fixed field take $Z=\log p$,
$V=\log Z$ and $k=\lfloor\laa Z/V\rfloor$. Section~\ref{sec:aux}
constructs $k-1$ independent auxiliary numbers $y_i$ from small
degree-one ideals of norms $\ell_i$. Their heights satisfy
$m h(y_i)=\log\ell_i$ exactly. The mean of these logarithms is at most
$V-A_0+o(1/V)$. After the arithmetic--geometric mean inequality,
the factor raised to the $k$th power in the local estimate is at most
\[
 7\ee\,\frac{p-1}{p-2}\frac{k}{Z}
       \big(V-A_0+o(1/V)\big).
\]
The choice of $\laa$ makes $7\ee\laa=\ee^{-1}$. Expanding the
logarithm gives the leading saving $\laa Z/V$ and the correction
$\laa A_0 Z/V^2$. At a threshold $X$ the local bound costs a factor
of order $X$ before this saving, and the two congruence classes cost
$O_d(X/n)$ candidates. After normalization the two factors account for
$2\log(X/n)$ in the exponent. Writing $Z_X=\log X$
and $V_X=\log Z_X$, the first terms of that exponent are
\[
 2\log(X/n)-\frac{\laa Z_X}{V_X}
              -\frac{\laa A_0 Z_X}{V_X^2}.
\]
The dependence of $Z_X$ on the threshold adds $\laa/2$ to $A_0$
in the second coefficient of $X_1(n)$.
Section~\ref{sec:sum} keeps one further term to show that the
remaining exponent is strictly negative and absorbs every logarithmic
factor, as quantified by \eqref{eq:cutoff-margin}. Rational auxiliaries give the analogous calculation with
$Z=(\log p)/m$ for the estimate uniform in degree.

\emph{Varying fields.}
Section~\ref{sec:disc} tracks the discriminant in the construction of
small elements. To remove the discriminant restriction outside a common
exceptional set, Section~\ref{sec:common} chooses a quadratic field in
which $p$ is inert and many small auxiliary primes split.
One use of the quadratic large sieve controls the count and the mean
height of the auxiliaries. A second use bounds the primes for which
all candidate fields fail. The divisibility $n\mid T(p+1)$ in the
inverse case converts that list of primes into a single exceptional
set of indices, independent of the base.

\emph{Averaging the orders.}
The proof of Theorem~\ref{thm:mean} starts again from the lifted
congruence. Group the prime ideals by $\beta$ and let the index vary.
The interpolation matrix in Section~\ref{sec:average} uses
$\alpha^x$ at nonnegative integers $x$ and $\alpha^x\beta$ at negative
integers $x$. When $0\le x<p$ the two values at $x$ and $x-p$
agree modulo $w^{A_w}$. Comparing the corresponding rows by binomial
expansion gives divisibility of a single nonzero minor by powers of
all primes in the group. For integers $Y\ge2$ and real thresholds $t\ge1$ this yields
a bound $\ll_d Y\sqrt{\log(4Y)/t}$ for the sum of $\log\N\pp$
over ideals with $Y<p\le2Y$, normalized valuation
$a_{\pp}/H\ge t$ and order at least two. Integrating in $t$ recovers the full multiplicities. Restricting
the orders to $n\le N$ bounds the integration range by
$O_d(N/\log N)$, which accounts for the factor $\sqrt N$ in
the first mean estimate.

Section~\ref{sec:examples} translates the ideal weights back to
ordinary prime exponents for Lehmer pairs and illustrates all three
Frobenius cases. Appendix~\ref{sec:grow} returns to the pointwise
argument and makes the dependence on $d$ explicit as $d$ grows with $n$.

\section{Primitive mass and ramification}\label{sec:mass}

The comparison with $\ph(n)H$ has two ingredients. The height of
$\Phi_n(\alpha)$ measures the total contribution of its prime divisors
after an archimedean correction. Among the finite places we must
account for those at which the order is a proper divisor of $n$.
We carry out both steps with explicit errors. The result gives the norm
bound directly and sets the scale for discarding ramified primes in
the rational-prime argument.

\subsection{Heights and local multiplicities}

For a number field $F$ of degree $D$, let $w$ range over its nonzero
prime ideals and $\iota$ over all embeddings $F\hookrightarrow\mathbb C$,
counting conjugate complex embeddings separately. For the degree,
ramification and completion formulas we use \cite[Lectures~5--7, 10 and~13]{Mink}. If $w$ lies above
a prime $w_0$ in a subfield $F_0$, write $w|_{F_0}=w_0$. The
ramification index $e(w/w_0)$ and residue degree $f(w/w_0)$ satisfy
\[
 v_w(y)=e(w/w_0)v_{w_0}(y)\quad(y\in F_0^\times),\qquad
 \N w=(\N w_0)^{f(w/w_0)}.
\]
The degree formula and the count of extensions of embeddings will
allow us to compute a height in any convenient overfield. For $t>0$
write $\log^+t=\max(0,\log t)$ and $\ls t=\max(1,\log t)$.
For real $u$ put $u^+=\max(u,0)$. We first derive the formulas that
will be used to pass from local valuations to global bounds.

\begin{lemma}[Height formulas]\label{mass:heights}
For $x\in F^\times$ one has
\begin{align}
 D h(x)
 &=\sum_\iota\log^+|\iota(x)|
     +\sum_w (-v_w(x))^+\log\N w\notag\\
 &=\sum_\iota\log^+\bigl(|\iota(x)|^{-1}\bigr)
     +\sum_w v_w(x)^+\log\N w.\label{eq:height-both}
\end{align}
In particular,
\begin{equation}\label{eq:height}
 \sum_w v_w(x)^+\log\N w\le D h(x).
\end{equation}
For $y\in F^\times$, the projective height $h([x:y])=h(x/y)$ satisfies
\begin{equation}\label{eq:height-quotient}
 \begin{aligned}
 D h(x/y)
  &=\sum_\iota\log\max\{|\iota(x)|,|\iota(y)|\}\\
  &\quad-\sum_w\min\{v_w(x),v_w(y)\}\log\N w .
 \end{aligned}
\end{equation}
The height is invariant under conjugation. For $j\in\Z$ we have
$h(x^j)=|j|h(x)$, and
\[
 h(xy)\le h(x)+h(y),\qquad
 h(x-y)\le h(x)+h(y)+\log 2\quad(x\ne y).
\]
\end{lemma}
\begin{proof}
\emph{Finite contributions.}
First take $F_0=\Q(x)$ and use the primitive polynomial $P_x$ of
Section~\ref{sec:intro}. For each rational prime $p$ extend the
absolute value $|\cdot|_p$ with $|p|_p=p^{-1}$ to an algebraic
closure $\overline{\Q}_p$ of $\Q_p$. The largest absolute value of
the coefficients of $P_x$ is one by primitivity. This maximum is
multiplicative on polynomials. Indeed, after dividing each polynomial
by a coefficient of largest absolute value, its coefficients are
integral and its reduction is a nonzero polynomial. The product of
the reductions remains nonzero. Applying multiplicativity to the
linear factors over $\overline{\Q}_p$ gives
\[
 1=|c(x)|_p\prod_{\iota:F_0\hookrightarrow\overline{\Q}_p}
                 \max\{1,|\iota(x)|_p\}.
\]
Every prime $w_0\mid p$ of $F_0$ occurs for
$[(F_0)_{w_0}:\Q_p]=e(w_0/p)f(w_0/p)$ embeddings, because these are
the embeddings of the corresponding completion over $\Q_p$.
For each of them,
$|\iota(x)|_p=p^{-v_{w_0}(x)/e(w_0/p)}$. Taking logarithms gives
\[
 v_p(c(x))\log p
 =\sum_{w_0\mid p}(-v_{w_0}(x))^+ f(w_0/p)\log p
 =\sum_{w_0\mid p}(-v_{w_0}(x))^+\log\N w_0 .
\]
The sum over $p$ on the left is $\log c(x)$, proving the first
line of \eqref{eq:height-both} for $F_0$.

\emph{Change of field and inversion.}
Each complex embedding of $F_0$ extends in $[F:F_0]$ ways. The
contribution above each $w_0$ acquires the same factor, since
\begin{align*}
 \sum_{w\mid w_0}(-v_w(x))^+\log\N w
 &=(-v_{w_0}(x))^+\log\N w_0
    \sum_{w\mid w_0} e(w/w_0)f(w/w_0)\\
 &=[F:F_0](-v_{w_0}(x))^+\log\N w_0 .
\end{align*}
This proves the formula in $F$. The difference between the two
right-hand sides of \eqref{eq:height-both} is
\[
 \log|\N_{F/\Q}(x)|-\sum_w v_w(x)\log\N w=0
\]
by the product formula, which also follows by taking the norm of
the fractional ideal $x\OO_F$. This gives the second line and
\eqref{eq:height} by nonnegativity of the archimedean terms.

\emph{Quotients and height inequalities.}
Apply the first line of \eqref{eq:height-both} to $x/y$.
At an embedding $\iota$ the summand is
$\log\max\{|\iota(x)|,|\iota(y)|\}-\log|\iota(y)|$.
At $w$ the coefficient of $\log\N w$ is
$v_w(y)-\min\{v_w(x),v_w(y)\}$. The terms in $y$ alone cancel by
the product formula, leaving \eqref{eq:height-quotient}.

Conjugates have the same primitive irreducible polynomial.
The two expressions in \eqref{eq:height-both} give
$h(x^{-1})=h(x)$. For $j\ge0$ the first line scales by $j$ on replacing
$x$ with $x^j$, so inversion supplies the formula for $j<0$ as well.
The product estimate follows by subadditivity of the positive part.
For the difference use $v_w(x-y)\ge\min(v_w(x),v_w(y))$ and
$|\iota(x-y)|\le 2\max(1,|\iota(x)|)\max(1,|\iota(y)|)$.
Summing the latter logarithmic bound adds $D\log 2$ before division
by $D$.
\end{proof}

For integral coordinates the second line of \eqref{eq:height-quotient}
is nonpositive. Hence a common bound for the two coordinates at each
embedding will suffice in Sections~\ref{sec:aux}, \ref{sec:disc}
and~\ref{sec:common}. We also need a uniform way of
absorbing additive constants in estimates involving $H$.

\begin{lemma}[A lower bound for the height]\label{mass:floor}
Every admissible base of degree $d$ satisfies
\begin{equation}\label{eq:height-floor}
 H\ge \frac{1}{4d(\ls d)^3},\qquad H^{-1}\le 4d^4 .
\end{equation}
\end{lemma}
\begin{proof}
We spell out the degree dependence in \cite[Lemma~4.2]{BGH}.
For $d\ge3$, Voutier's bound \cite[Corollary~2]{Vout} gives
\[
 dH>\frac{2}{(\log(3d))^3}
 \ge\frac{2}{(2\log d)^3}=\frac{1}{4(\ls d)^3},
\]
since $3d\le d^2$ and $\log d>1$. For $d=1$ and $d=2$,
\cite[Lemma~4.2, (4.1)--(4.2)]{BGH} gives $dH\ge\log 2$ and
$dH\ge\log((1+\sqrt5)/2)$, respectively. Both exceed $1/4$,
and $\ls d=1$ in these cases. Finally $1\le\ls d\le d$,
so inversion yields the second inequality.
\end{proof}

\subsection{The contribution of the primitive ideals}

We apply the second expression in \eqref{eq:height-both} to
$\Phi_n(\alpha)$, which is nonzero because $\alpha$ has infinite
multiplicative order. Write $\omega(n)$ for the number of distinct
prime factors of $n$. We record the error with all degree factors
since it will also be needed in Appendix~\ref{sec:grow}.

\begin{lemma}[Total primitive mass]\label{lem:mass}
For $n\ge2^{d+1}$ we have
\begin{equation}\label{eq:mass-error}
 \big|\wt_n(\pcal_n)-\ph(n)H\big|
 \le 2^{\omega(n)}\bigl(\log(\pi n)+10^{14}d^5 H\ls n\bigr)+\log n .
\end{equation}
Uniformly over all admissible $\alpha$ of a fixed degree $d$,
\[
 \wt_n(\pcal_n)=\ph(n)H+O_d\big(H2^{\omega(n)}\log(2n)\big)
          =(1+o_d(1))\ph(n)H .
\]
\end{lemma}
\begin{proof}
Suppose $\pp\in\pcal_n$. Since $\alpha$ is a $\pp$-unit, each factor
in $\alpha^n-1=\prod_{j\mid n}\Phi_j(\alpha)$ is integral at $\pp$.
For any proper divisor $j$ of $n$, $\alpha^j-1$ is a unit there by the
order condition. Its factor $\Phi_j(\alpha)$ must therefore be a unit
as well. We obtain the exact equality
\[
 v_{\pp}(\Phi_n(\alpha))=v_{\pp}(\alpha^n-1)=a_{\pp}.
\]
The two remaining contributions to the height are
\begin{align*}
 R_\infty&=\frac1d\sum_{\iota:K\hookrightarrow\mathbb C}
       \log^+\bigl(|\Phi_n(\iota(\alpha))|^{-1}\bigr),\\
 R_{\rm fin}&=\frac1d\sum_{\pp\notin\pcal_n}
        v_{\pp}(\Phi_n(\alpha))^+\log\N\pp .
\end{align*}
Thus
\[
 \wt_n(\pcal_n)=h(\Phi_n(\alpha))-R_\infty-R_{\rm fin}.
\]
For the first two terms on the right, apply
\cite[Proposition~8.1]{BGH} to $\alpha$ and to each of its conjugates,
which all have degree $d$ and height $H$. This gives
\begin{align*}
 |h(\Phi_n(\alpha))-\ph(n)H|&\le 2^{\omega(n)}\log(\pi n),\\
 0\le R_\infty&\le 10^{14}d^5H2^{\omega(n)}\ls n .
\end{align*}
For the finite term, observe that a positive valuation of
$\Phi_n(\alpha)$ forces $\alpha$ to be a unit at that prime.
Indeed $\Phi_n$ has constant coefficient $\pm1$ and leading
coefficient one. For $v_{\pp}(\alpha)>0$ the constant term is a unit
and all other terms have positive valuation. For
$v_{\pp}(\alpha)<0$ the leading term has strictly smallest valuation,
which is negative. At a unit the definition of primitivity in
\cite[Section~8]{BGH} agrees with the order condition in
Section~\ref{sec:intro}. For $n\ge 2^{d+1}$,
\cite[Proposition~8.2(3)]{BGH} therefore bounds each
nonprimitive positive valuation by $v_{\pp}(n)$. Consequently
\[
 0\le R_{\rm fin}\le \frac1d\sum_{\pp}v_{\pp}(n)\log\N\pp
       =\frac1d\log\N(n\OO_K)=\log n.
\]
Adding the absolute bounds proves \eqref{eq:mass-error}.
By \eqref{eq:height-floor} this gives the asserted error term. For
the remaining bounded range $n<2^{d+1}$ use
$0\le\wt_n(\pcal_n)\le h(\Phi_n(\alpha))$ and the same height
estimate for $n\ge2$. For $n=1$, $\Phi_1(\alpha)=\alpha-1$
has height at most $H+\log2$ by Lemma~\ref{mass:heights}.

To compare the error with the main term, arrange the distinct prime
divisors of $n$ as $\ell_1<\cdots<\ell_r$, where $r=\omega(n)$.
Since $\ell_j\ge j+1$,
\begin{equation}\label{eq:elementary-counts}
 n\ge(r+1)!,\qquad
 \frac{n}{\ph(n)}
 =\prod_{j=1}^r\left(1+\frac1{\ell_j-1}\right)
 \le\prod_{j=1}^r(1+1/j)=r+1.
\end{equation}
For $r\ge4$ the last half of the factorial gives
$\log n\ge(r/2)\log(r/2)$. If $r>\sqrt{\log n}$ this implies
$r\ll\log n/\log\log n$, and the same bound holds for smaller $r$.
Hence $2^r=n^{o(1)}$ and the relative error is
$O_d((r+1)2^r\log(2n)/n)=o_d(1)$.
\end{proof}

\subsection{Ramification and the full valuation}

The local logarithmic estimates used later require an unramified
prime. To remove the other primes uniformly in the field, we measure
their total weight by differences of conjugates. This argument also
explains how to retain the whole exponent $a_{\pp}$ when lifting a
residue-field identity.

Let $E$ be the normal closure of $K$ over $\Q$. Its Galois group
$\Gal(E/\Q)$ acts
faithfully on the $d$ conjugates of $\alpha$, so $[E:\Q]\le d!$.
For each $\pp\in\pcal_n$ choose one prime $w$ of $E$ above $\pp$ and put
\begin{equation}\label{eq:mass-lift}
 A_w=v_w(\alpha^n-1)=e(w/\pp)a_{\pp}.
\end{equation}
A bar denotes reduction at the prime under consideration.
In the localization $\OO_{E,w}=\{x\in E:v_w(x)\ge0\}$,
a congruence modulo $w^a$ means that the difference has valuation
at least $a$. Both inertia and Frobenius will give congruences
modulo $w$ that lift by the following observation.

\begin{lemma}[Lifting equal residues]\label{mass:cofactor}
If $x,y$ are units at $w$ with $\bar x=\bar y$, then
$v_w(x^n-y^n)=v_w(x-y)$. In particular, $x^n\equiv y^n\bmod w^{A_w}$
implies $x\equiv y\bmod w^{A_w}$.
\end{lemma}
\begin{proof}
In $\OO_{E,w}$ we have
\[
 x^n-y^n=(x-y)\sum_{j=0}^{n-1}x^{n-1-j}y^j,\qquad
 \sum_{j=0}^{n-1}\bar x^{\,n-1-j}\bar y^j
       =n\bar y^{\,n-1}\ne0
\]
by \eqref{eq:order}. The cofactor is therefore a unit, which gives the
valuation equality also when both valuations are infinite.
\end{proof}

\begin{lemma}[Ramified ideals]\label{ram}
Uniformly over all admissible $\alpha$ of degree $d$, the weight of
$\pp\in\pcal_n$ ramified in $K/\Q$ is $O_d(H)$.
\end{lemma}
\begin{proof}
Let $I_w$ be the inertia group at $w$ in $E/\Q$, consisting of the
automorphisms preserving $w$ and acting trivially on its residue field.
The group $I_w\cap\Gal(E/K)$ is the inertia group in $E/K$. By the
inertia order formula in the two Galois extensions and multiplicativity
of ramification indices,
\[
 [I_w:I_w\cap\Gal(E/K)]=\frac{e(w/p)}{e(w/\pp)}=e(\pp/p).
\]
For a ramified $\pp$ this index exceeds one. Choose $\rho$ in $I_w$
outside $\Gal(E/K)$. As $K=\Q(\alpha)$, the conjugate
$\beta=\rho(\alpha)$ differs from $\alpha$. It has the same residue
as $\alpha$ at $w$, and $v_w(\beta^n-1)=A_w$ because $\rho$ fixes
$w$. Lemma~\ref{mass:cofactor} gives $v_w(\beta-\alpha)\ge A_w$.

It remains to sum over a set of primes that can vary with the field.
Group the ramified $\pp$ according to the chosen conjugate $\beta$.
For a fixed $\beta$ denote the group by $\mathcal R_\beta$.
Distinct $\pp$ give distinct $w$, since $w|_K=\pp$. By
\eqref{eq:mass-lift} and $\N w\ge\N\pp$ we have
\begin{align*}
 d\,\wt_n(\mathcal R_\beta)
 &=\sum_{\pp\in\mathcal R_\beta}a_{\pp}\log\N\pp\\
 &\le\sum_{\pp\in\mathcal R_\beta}A_w\log\N w\\
 &\le \sum_{\pp\in\mathcal R_\beta}v_w(\beta-\alpha)\log\N w\\
 &\le [E:\Q]h(\beta-\alpha)
 \le d!(2H+\log 2),
\end{align*}
where the bound by the height uses \eqref{eq:height}. There are at most $d-1$
choices of $\beta$. Dividing by $d$ and applying \eqref{eq:height-floor}
proves the lemma.
\end{proof}

\subsection{Counting norms directly}

For the question in \cite[Remarks~1.6(1) and~9.1]{BGH} we can work
with all primitive ideals, including ramified ones. Each candidate
norm is an integer in a single progression, and each integer that is
a prime power determines its rational prime uniquely. These two facts
give an explicit bound without estimating the number of roots of
unity modulo $n$.

\begin{prop}[An explicit norm bound]\label{prop:explicit}
For $d\ge1$ and $\log n\ge 10^6d(\ls d)^2$, there exists a primitive
ideal with
\[
 \N\pp>n\exp\big(0.0005\,L_n/d\big).
\]
In fact the mass above this cutoff exceeds $\ph(n)H/2$.
\end{prop}
\begin{proof}
Put $s=\log n$, $t=\ls d$, $s_0=10^6dt^2$ and
$X=n\exp(0.0005\,L_n/d)$. We have $s\ge s_0\ge10^6$ and
$s\ge(d+1)\log 2$, so \eqref{eq:mass-error} applies.

\emph{Lower bound for the total mass.}
There are $2^{\omega(n)}$ squarefree divisors of $n$, and the total
number of positive divisors is at most $2\sqrt n$. Indeed each
complementary pair contains a divisor at most $\sqrt n$, and the
same upper bound covers the middle divisor when $n$ is a square. Also $\omega(n)\le s/\log 2$ and
\eqref{eq:elementary-counts} gives $n/\ph(n)\le 2s$. Using
$\log(\pi n)\le 2s$ and $\ls n=s$ in \eqref{eq:mass-error} gives
\begin{align*}
 \frac{|\wt_n(\pcal_n)-\ph(n)H|}{\ph(n)H}
 &\le \frac{2s}{nH}
       \left(2\sqrt n(2s+10^{14}d^5 Hs)+s\right)\\
 &\le (10H^{-1}+4\cdot10^{14}d^5)s^2\ee^{-s/2}\\
 &\le 10^{16}s^7\ee^{-s/2}<\tfrac14 .
\end{align*}
In the second line we used $\ee^{-s}\le\ee^{-s/2}$ for the last
summand. In the third we used $H^{-1}\le4d^4$ and $d\le s$.
The logarithmic derivative of the last expression is $7/s-1/2<0$
for $s\ge10^6$, and its logarithm there is at most
$58\log 10-500000<-\log 4$.

\emph{Upper bound for the mass up to $X$.}
Write $U=\N\pp$ for a primitive ideal with $U\le X$. By
\eqref{eq:order}, $U\ge n+1>\exp(80000dt^2)$. Thus
\cite[Theorem~1.4]{BGH} applies at this ideal and gives
\[
 a_{\pp}\le U\exp(-0.002L_U/d)Hs
          \le X\exp(-0.002L_n/d)Hs .
\]
Here $\ls n=s$ and the derivative of $v/\log v$ is
$(\log v-1)/(\log v)^2>0$ for $v>\ee$, so $L_U\ge L_n$. Since $U=1+jn$ for a positive integer $j$,
there are at most $\lfloor(X-1)/n\rfloor$ candidate values of $U$.
For each such value, all corresponding ideals lie over one prime $p$,
and $\sum_{\pp\mid p}e(\pp/p)f_{\pp}=d$ bounds their number by $d$.
Thus the factor $d$ from counting ideals cancels the normalization,
and
\[
 \wt_n(\N\pp\le X)
 \le\frac1d\left(d\frac Xn\right)X\exp(-0.002L_n/d)Hs\log X.
\]
Dividing by $\ph(n)H$ and substituting $X$ gives
\begin{align}
 \frac{\wt_n(\N\pp\le X)}{\ph(n)H}
 &\le \frac{X^2s\log X}{n\ph(n)}\exp(-0.002L_n/d)\notag\\
 &=\frac{n}{\ph(n)}s\log X\exp(-0.001L_n/d)\notag\\
 &\le 4s^3\exp\left(-\frac{0.001s}{d\log s}\right),
 \label{eq:tiny-contribution}
\end{align}
since $\log X=s(1+0.0005/(d\log s))\le 2s$.

\emph{Comparison of the two bounds.}
Since $t\ge1$, $\log d\le t$ and $(\log t)/t\le1/\ee$,
\[
 \frac{\log s_0}{t}
 =\frac{\log(10^6)+\log d+2\log t}{t}
 \le \log(10^6)+1+2/\ee < 15.75.
\]
It follows that $4(\log s_0)^2<1000t^2=0.001s_0/d$.
Indeed $4(15.75)^2=992.25<1000$. The derivative of
$s/(\log s)^2$ is $(\log s-2)/(\log s)^3>0$ on $[s_0,\infty)$.
Hence $0.001s/d>4(\log s)^2$, so $0.001s/(d\log s)>4\log s$, and \eqref{eq:tiny-contribution}
is less than $4/s<1/4$. Subtracting from the total mass yields
\[
 \wt_n(\N\pp>X)>(3/4-1/4)\ph(n)H=\ph(n)H/2 .
\]
This is positive, proving existence as well.
\end{proof}

The argument counts integers $U\le X$. If the cutoff is imposed on $p$,
ideals of residue degree $f_{\pp}>1$ may have $U$ as large as
$X^{f_{\pp}}$. We next use the conjugates of $\alpha$ to constrain $p$
itself while retaining the weight of every power of $\pp$.

\section{Lifting and summing the Frobenius relations}\label{sec:lift}

For each $\pp$ we will express $\alpha^p$ modulo $w^{A_w}$ by a conjugate
of $\alpha$. The conjugate and the residue of $p$ modulo $n$ then
determine a single algebraic number of small height shared by many
primes. Its positive valuations bound their combined weight unless
the number vanishes. That vanishing gives the two Frobenius actions
needed in the local estimates.

\subsection{Frobenius at the full prime power}

Keep the choices of $E,w,A_w$ from \eqref{eq:mass-lift}. For each
$\pp\in\pcal_n$ let $D_w$ be the decomposition group, the subgroup of
$\Gal(E/\Q)$ preserving $w$. Its action on the residue field gives
the exact sequence
\[
 1\longrightarrow I_w\longrightarrow D_w
 \longrightarrow\Gal((\OO_E/w)/\F_p)\longrightarrow 1 .
\]
Choose $\sigma\in D_w$ lifting the arithmetic Frobenius $x\mapsto x^p$,
and put $\beta=\sigma(\alpha)$. The choice may depend on $\pp$.
Surjectivity gives such a lift even when $E$ is ramified at $w$.

\begin{lemma}[Frobenius at the full valuation]\label{lift}
In the local ring at $w$ one has
\begin{equation}\label{eq:lift}
 \beta\equiv\alpha^p\pmod{w^{A_w}}.
\end{equation}
This also holds when $\pp$ is ramified in $K/\Q$.
\end{lemma}
\begin{proof}
The definition of $\sigma$ gives $\bar\beta=\bar\alpha^p$.
Since $\sigma$ preserves $w$, $v_w(\beta^n-1)=A_w$. Moreover,
\[
 (\alpha^p)^n-1=(\alpha^n-1)\sum_{i=0}^{p-1}\alpha^{ni}
             \equiv0\pmod{w^{A_w}}.
\]
The two units $\beta$ and $\alpha^p$ therefore have equal residues and
congruent $n$th powers modulo $w^{A_w}$. Lemma~\ref{mass:cofactor} now proves \eqref{eq:lift}.
\end{proof}

\subsection{A short relation shared by all primes in one class}

Fix $n\ge2$. For $s=p\bmod n$, \eqref{eq:order} implies
$s^{f_{\pp}}=1$ in $(\Z/n\Z)^\times$. In particular $s$ belongs to
\[
 \mathcal U_n=\bigcup_{j=1}^d
   \{s\in(\Z/n\Z)^\times:s^j=1\}.
\]
We will sum over this set before summing over primes. Thus both the
number of classes and the size of the exponents assigned to a class
matter.

\begin{lemma}[Classes and short relations]\label{mass:short}
One has
\begin{equation}\label{eq:classes-count}
 |\mathcal U_n|\le 2\sum_{j=1}^d j^{\omega(n)}
 \le 2d^{1+\omega(n)}=n^{o_d(1)}.
\end{equation}
For every $s\in\mathcal U_n$ there are integers $u,v$ depending
only on $s$ and $n$ such that
\[
 (u,v)\ne(0,0),\qquad |u|,|v|\le\lceil\sqrt n\rceil,\qquad
 u+sv\equiv0\pmod n.
\]
For any such choice, every primitive ideal with $p\bmod n=s$
satisfies, with the corresponding $w$ and $\beta$,
\begin{equation}\label{short}
 \alpha^u\beta^v\equiv\alpha^{u+pv}
     =(\alpha^n)^{(u+pv)/n}\equiv 1\pmod{w^{A_w}}.
\end{equation}
\end{lemma}
\begin{proof}
For fixed $j$, a cyclic group of order $a$ has $\gcd(j,a)\le j$
solutions to $x^j=1$. This applies to the units modulo each odd prime
power. The unit group modulo $2^a$ is cyclic for $a\le2$, and for
$a\ge3$ it is the product of cyclic groups of orders $2$ and $2^{a-2}$.
Thus the factor at two contributes at most $2j$ solutions. By the
Chinese remainder theorem, for fixed $j$ there are at most
$2j^{\omega(n)}$ classes. Summing over $j$ and using
$\omega(n)\ll\log n/\log\log n$ from the proof of Lemma~\ref{lem:mass}
gives \eqref{eq:classes-count}, since $d$ is fixed.

The $(\lceil\sqrt n\rceil+1)^2>n$ pairs of integers
$0\le i,j\le\lceil\sqrt n\rceil$ give at most $n$ different values of
$i+sj\bmod n$. Subtract two distinct pairs with equal values to
obtain the claimed $u,v$. Now $n\mid u+pv$ for every prime in the
class. Substitution of $\beta\equiv\alpha^p\bmod w^{A_w}$ from
\eqref{eq:lift} proves the first congruence in \eqref{short},
and $\alpha^n\equiv1\bmod w^{A_w}$ proves the last one. Inversion
in the local unit group permits negative exponents in both steps.
\end{proof}

Fix one such pair $(u,v)$ for each $s\in\mathcal U_n$.
We can now estimate the weight of an entire group of primes by
the height of a single element.

\begin{prop}[A simultaneous estimate]\label{aggregate}
The weight of the ideals for which $\alpha^u\beta^v\ne1$ is
$O_d(n^{1/2+o_d(1)}H)$.
\end{prop}
\begin{proof}
Group the ideals by the pair $(s,\beta)$. In a group
$\mathcal G_{s,\beta}$ the element $z=\alpha^u\beta^v-1$ is fixed.
When $z\ne0$, \eqref{short} gives $v_w(z)\ge A_w$ for every ideal
in this group. The primes $w$ in the sum below are all distinct,
because they restrict to distinct $\pp$. Hence
\begin{align*}
 d\,\wt_n(\mathcal G_{s,\beta})
 &\le\sum_{\pp\in\mathcal G_{s,\beta}}v_w(z)\log\N w\\
 &\le [E:\Q]h(z)\\
 &\le d!\bigl((|u|+|v|)H+\log 2\bigr)
 \le d!\bigl(2\lceil\sqrt n\rceil H+\log 2\bigr).
\end{align*}
The first inequality uses $A_w\ge a_{\pp}$ and $\N w\ge\N\pp$.
The second follows from \eqref{eq:height}. For each $s$ there are at
most $d$ conjugates $\beta$. Summing and dividing by $d$ bounds the
total weight by
\[
 d!\,|\mathcal U_n|\bigl(2\lceil\sqrt n\rceil H+\log 2\bigr)
 \ll_d n^{1/2+o_d(1)}H
\]
by \eqref{eq:classes-count} and \eqref{eq:height-floor}. After division
by $\ph(n)H$ the bound is $n^{-1/2+o_d(1)}$ by
\eqref{eq:elementary-counts}.
\end{proof}

\subsection{The exceptional multiplicative relations}

We now analyze the remaining ideals. Their relation
$\alpha^u\beta^v=1$ allows us to replace the varying pair $(u,v)$
by a single power of the base. This power must account for every
conjugate that may arise as a Frobenius image.

For each number field $F$ let $\mu(F)$ denote its group of roots of
unity, and let $\ord(\xi)$ be the multiplicative order of
$\xi\in\mu(E)$. Define
\begin{align}
 \mathcal T_\alpha
 &=\{\beta\alpha^i:\ \beta\text{ a conjugate of }\alpha,\
                          i\in\{1,-1\}\}\cap\mu(E),\notag\\
 T&=\op{lcm}_{\xi\in\mathcal T_\alpha}\ord(\xi),\qquad
 \gamma=\alpha^T,\qquad M=\Q(\gamma),\qquad m=[M:\Q].
 \label{eq:torsion-power}
\end{align}
This least common multiple is well defined since $\mathcal T_\alpha$
is finite and includes $1$.

\begin{lemma}[A common power of minimal degree]\label{mass:torsion}
Let $T_d=\op{lcm}(1,\ldots,2d^4)$. Then $T\mid T_d$ and
\[
 M\subseteq\Q(\alpha^j)\quad(j\ge1),\qquad
 m=\min_{j\ge1}[\Q(\alpha^j):\Q].
\]
If $\alpha^u\beta^v=1$ for a conjugate $\beta$ of $\alpha$ and the pair selected above, then
$|u|=|v|>0$ and $\beta=\zeta\alpha^\varsigma$ for some
$\zeta\in\mathcal T_\alpha$ and $\varsigma=-u/v\in\{1,-1\}$.
In particular $\beta^T=\gamma^\varsigma$.
\end{lemma}
\begin{proof}
If $\xi=\beta\alpha^i\in\mathcal T_\alpha$ has order $t$, then
$\Q(\xi)\subseteq\Q(\alpha,\beta)$ and
$\ph(t)=[\Q(\xi):\Q]\le d^2$. For every prime power $\ell^a$,
$\ph(\ell^a)^2/\ell^a=\ell^{a-2}(\ell-1)^2$ is at least one,
except for $\ell^a=2$, where it is $1/2$. Multiplication gives
$\ph(t)^2\ge t/2$, hence $t\le 2d^4$. Taking the least common
multiple gives $T\mid T_d$ and $T\ll_d1$.

To identify the field, suppose that
$\rho\in\Gal(E/\Q)$ fixes $\alpha^j$ for some $j\ge1$. Then the quotient
$\rho(\alpha)/\alpha$ lies in $\mathcal T_\alpha$. It follows that
$\rho$ fixes $\gamma$. The Galois correspondence gives
$\Q(\gamma)\subseteq\Q(\alpha^j)$ for every $j\ge1$. Equality for
$j=T$ proves
\[
 m=\min_{j\ge1}[\Q(\alpha^j):\Q].
\]

Finally, applying Lemma~\ref{mass:heights} to
$\alpha^u=\beta^{-v}$ gives $|u|H=|v|H$. Since $H>0$ and
$(u,v)\ne(0,0)$, we have $|u|=|v|>0$. With $\varsigma=-u/v$,
the identity becomes $(\beta\alpha^{-\varsigma})^v=1$.
Thus $\zeta=\beta\alpha^{-\varsigma}$ belongs to $\mathcal T_\alpha$.
Its order divides $T$, so raising $\beta=\zeta\alpha^\varsigma$
to the power $T$ gives the final assertion.
\end{proof}

\subsection{Descent to a prime of degree one or two}

In $M$ the two alternatives for $\beta$ become exact identities for
$\sigma(\gamma)$. To use a local bound in this smaller field we must
identify the residue degree there and compare the two valuations.
Write $\qq=\pp|_M$, $f'=f(\qq/p)$ and $(n,T)=\gcd(n,T)$.

\begin{prop}[Reduction to two residue degrees]\label{prop:reduction}
There is a set of primitive ideals of total weight
$O_d(n^{1/2+o_d(1)}H)$ outside which $\qq$ is unramified and has
residue degree $f'=1$ or $2$. Set $\varsigma=1$ when $f'=1$ and
$\varsigma=-1$ when $f'=2$. Then
\begin{equation}\label{class}
 \sigma(\gamma)=\gamma^\varsigma,\qquad
 \frac n{(n,T)}\mid p-\varsigma .
\end{equation}
Also $a_{\pp}\le v_{\qq}(\gamma^n-1)$.
\end{prop}
\begin{proof}
Remove the ideals of Lemma~\ref{ram} and Proposition~\ref{aggregate}.
The sum of their weights is $O_d(H)+O_d(n^{1/2+o_d(1)}H)$.
For each remaining $\pp$, first take the sign $\varsigma=-u/v$
from Lemma~\ref{mass:torsion}. We will identify it with the sign
specified by $f'$ in the statement. The lemma gives
$\sigma(\gamma)=\sigma(\alpha)^T=\beta^T=\gamma^\varsigma$. The residue
of $\gamma$ at $w$ has order $n/(n,T)$ since the residue of $\alpha$
has order $n$. Reducing the identity gives
$\bar\gamma^p=\bar\gamma^\varsigma$, proving the divisibility.

The tower formula
$1=e(\pp/p)=e(\pp/\qq)e(\qq/p)$ gives
$e(\pp/\qq)=e(\qq/p)=1$. Moreover,
$\sigma(M)=\Q(\gamma^\varsigma)=M$ and $\sigma(w)=w$, so the
restriction of $\sigma$ to $M$ preserves $\qq$. It extends to an
automorphism of the completion $M_\qq$ over $\Q_p$ with the same
order, by density of $M$ in $M_\qq$. This completion is unramified.
For an unramified extension of local fields the reduction map on
automorphisms is an isomorphism onto the residue Galois group. The
image of our automorphism is $x\mapsto x^p$, of order $f'$ on the
field of $p^{f'}$ elements. Thus $f'$ equals the order of $\sigma|_M$,
even if $M/\Q$ is nonnormal. This order is one if $\varsigma=1$ and
two if $\varsigma=-1$, since $\gamma$ generates $M$ and has infinite
multiplicative order. In the second case write $\tau=\sigma|_M$.
It is the unique involution of $M$ sending $\gamma$ to $\gamma^{-1}$.

Finally,
$\gamma^n-1=(\alpha^n-1)\sum_{j=0}^{T-1}\alpha^{nj}$, with the sum
integral at $\pp$. Using $e(\pp/\qq)=1$ yields
\begin{equation}\label{compare}
 a_{\pp}\le v_{\pp}(\gamma^n-1)=v_{\qq}(\gamma^n-1),\qquad
 h(\gamma)=TH .
\end{equation}
Here the height identity follows from $\gamma=\alpha^T$ and $T>0$.
\end{proof}

The next consequences distinguish a restriction on the base from a
restriction on the prime. We use them to prove Theorem~\ref{thm:degree}.

\begin{cor}[Parity and a lower bound for the prime]\label{mass:parity}
If $\alpha\beta$ is a root of unity for some conjugate $\beta$,
then $2\mid m\mid d$. For each ideal retained in
Proposition~\ref{prop:reduction} one has $p\ge n/T-1$. In the
negative case $f_{\pp}$ is even and, for sufficiently large $n$
depending only on $d$,
\[
 \N\pp\ge p^2\ge(n/T-1)^2>X_m(n).
\]
\end{cor}
\begin{proof}
If $\alpha\beta$ is torsion, choose $\rho\in\Gal(E/\Q)$ with
$\rho(\alpha)=\beta$. Since $(\alpha\beta)^T=1$,
$\rho(\gamma)=\gamma^{-1}$. Thus $\rho$ induces an automorphism of
$M$ of order two. Its fixed field has index two in $M$ by the
fixed-field theorem. Since $M\subseteq K$, it follows that
$2\mid m\mid d$. This excludes the negative sign in odd degree.

For either sign $p-\varsigma$ is positive. Equation~\eqref{class}
gives $p-\varsigma\ge n/(n,T)\ge n/T$. When $\varsigma=-1$,
$f_{\pp}=f(\pp/\qq)f'$ is even by the residue degree formula.
For $n\ge2T_d$ the quantity $n/T-1$ is at least $n/(2T_d)>0$.
Its square exceeds $X_m(n)$ for all large $n$ since
$X_m(n)=n^{1+o_d(1)}$ by \eqref{eq:cut} uniformly for
$1\le m\le d$.
\end{proof}

To bound the weight below a cutoff on $p$ itself we still need an upper bound
for $v_{\qq}(\gamma^n-1)$ in both residue degrees. We derive it next
from a local estimate for logarithmic forms.

\section{The local logarithmic estimate}\label{sec:log}

Proposition~\ref{prop:reduction} reduces the problem to estimating
$v_{\qq}(\gamma^n-1)$ at an unramified prime of $M$ of norm $p$ or $p^2$.
A bound proportional to $p^2$ in the second case would cost a
full extra factor of $p$ in the summation. The logarithmic form
estimate below has a residue subgroup index in the denominator.
We first determine the saving when this index reduces the leading
factor to order $p$. Rational primes then supply the auxiliary
numbers for the positive sign with a degree-dependent saving.
Section~\ref{sec:aux} constructs the inputs for both signs in a
fixed field.

\subsection{The local inequality and its index}

We state the specialization of Yu's theorem \cite{Yu} proved by
Stewart \cite[Lemma~3.1, pp.~300--301]{St}. We retain the factor
$7\ee(p-1)/(p-2)$ because the bound raises it to the power $k$.
Using the uniform majorant $(28/3)\ee$ of \cite[Section~3]{BGH}
at this point would change the leading coefficient in our exponent.
Recall that $x_1,\ldots,x_k$ are multiplicatively independent if
$\prod_{i=1}^k x_i^{t_i}=1$ with $t_i\in\Z$ forces every $t_i=0$.

\begin{theorem}[Yu's inequality in Stewart's form]\label{loc:yu-stewart}

Let $k\ge10$ be an integer, let $x_1,\ldots,x_k$ be nonzero algebraic numbers, and set
\[
 M'=\Q(x_1,\ldots,x_k),\qquad m'=[M':\Q].
\]
Suppose that $\qq'$ is a prime of $M'$ unramified over a rational
prime $p\ge5$. Write $\kappa=\OO_{M'}/\qq'$ for the residue field,
$f=[\kappa:\F_p]$ and $U=|\kappa|=p^f$. Assume that
$x_1,\ldots,x_k$ are multiplicatively independent and
$v_{\qq'}(x_i)=0$ for $1\le i\le k$.
For every $\qq'$-unit $x$, denote its residue by $\bar x$.
Let $\mu(M')$ be the group of roots of unity in $M'$, and choose
$x_0$ generating its subgroup of elements of $2$-power order.
With
\[
 G_{\qq'}=\langle\bar x_0,\bar x_1,\ldots,\bar x_k\rangle
       \subseteq\kappa^\times,\qquad
 J_{\rm sq}=[M'(\sqrt{x_0},\ldots,\sqrt{x_k}):M'],
\]
put
\[
 \delta_*=
 \begin{cases}
    (U-1)/|G_{\qq'}|,& J_{\rm sq}=2^{k+1},\\
    1,&J_{\rm sq}<2^{k+1}.
 \end{cases}
\]
For integers $b_1,\ldots,b_k$ with at least one nonzero entry define
\[
 B=\max\{2,|b_1|,\ldots,|b_k|\},\qquad
 \Lambda=x_1^{b_1}\cdots x_k^{b_k}-1 .
\]
Independence gives $\Lambda\ne0$. For $1\le\delta\le\delta_*$ set
\begin{align*}
 D_{m',k,B}
   &=376\sqrt{k+1}\,(m')^2(\ls m')\log(\ee^4(k+1)m')\\
   &\hspace{9mm}\cdot\max\{\log B,(k+1)(5.4k+\log m')\},\\
 \Omega_1&=\frac{U}{\delta}\left(\frac{k}{\log U}\right)^k,\qquad
 \Omega_2=\ee^k\log U,\qquad
 \Omega=\max\{\Omega_1,\Omega_2\}.
\end{align*}
Then
\begin{equation}\label{yu}
 v_{\qq'}(\Lambda)
 \le D_{m',k,B}\left(7\ee\,\frac{p-1}{p-2}\,m'\right)^k
    \left(\prod_{i=1}^{k}h(x_i)\right)\Omega .
\end{equation}
\end{theorem}

\begin{proof}[Deduction from Stewart's lemma]
In \cite[Lemma~3.1]{St} take the number of inputs to be $k$, the
field degree to be $m'$ and the residue degree to be $f$. Since
$\qq'$ is unramified, Stewart's integer valuation agrees with ours.
Substituting $p^f=U$ and $f\log p=\log U$ and splitting
$(m')^{k+2}$ into $(m')^2(m')^k$ gives \eqref{yu} at
$\delta=\delta_*$. Decreasing $\delta$ increases $\Omega_1$ and
leaves $\Omega_2$ fixed. In particular $\delta=1$ is always permitted.
\end{proof}

Two features of the statement will matter. The exponents need only
be nonzero as a vector. We take $(b_1,\ldots,b_k)=(B,0,\ldots,0)$
with $B\ge2$, hence $\Lambda=x_1^B-1$. The entire list still enters
the hypotheses, the height product and the residue subgroup. Also,
$x_0$ enters both index tests, even though the product of heights
starts at $i=1$.

We shall verify the degree condition \cite[(3.1)]{St} over the field
generated by the inputs. The following elementary criterion will also
measure the loss of square classes when the field is enlarged in
Section~\ref{sec:common}.

\begin{lemma}[Degree of a multiquadratic extension]\label{loc:multiquad}
Let $F$ be a number field and $a_1,\ldots,a_r\in F^\times$.
Write $F^{\times2}=\{x^2:x\in F^\times\}$. If the images of
$a_1,\ldots,a_r$ in $F^\times/F^{\times2}$ are independent over
$\F_2$, then $[F(\sqrt{a_1},\ldots,\sqrt{a_r}):F]=2^r$.
\end{lemma}
\begin{proof}
For $r=0$ the assertion is immediate. For $r=1$ independence
means that $a_1$ is a nonsquare, giving degree two.
For $r\ge2$ assume by induction that adjoining the
first $r-1$ square roots gives an extension of degree $2^{r-1}$.
It is a splitting field, so the injection of its Galois group into the
group of $2^{r-1}$ sign patterns is bijective. The products
\[
 \prod_{i\in I}\sqrt{a_i}\qquad (I\subseteq\{1,\ldots,r-1\})
\]
span the extension over $F$ and their number equals its degree.
Each product has a different character under the sign changes.
If $\sqrt{a_r}$ belonged to the extension, every automorphism would
send it to $\pm\sqrt{a_r}$. Its expansion in this basis would have only
one nonzero coefficient. Squaring would give
$a_r=c^2\prod_{i\in I}a_i$ with $c\in F^\times$, contrary to
independence. Thus each step doubles the degree.
\end{proof}

\subsection{The number of auxiliaries}

Suppose for the moment that $U/\delta$ has size $p$ and that the
mean of the auxiliary heights, after multiplication by $m'Z/\log U$,
has leading term $\log Z$, where $Z$ is a positive parameter of size $\log p$. In the
$\Omega_1$ term of \eqref{yu}, choosing $k$ of size $tZ/\log Z$
then leads to the exponent
\[
 \frac{Z}{\log Z}\,t\log(7\ee t).
\]
For $t>0$ the derivative of $t\log(7\ee t)$ is $\log(7\ee t)+1$
and its second derivative is $1/t$. The minimum occurs at
$t=\laa=1/(7\ee^2)$ and has value $-\laa$. The next term depends
on the constant in the mean height.

For $Z>\ee$ put $V=\log Z$ and recall $A_0=1-\log\laa$.
Define
\begin{equation}\label{eq:save}
 \mathcal D(Z)=\frac{\laa Z}{V}
       \left(1+\frac{A_0}{V}+\frac{A_0^2}{3V^2}\right).
\end{equation}
The last term provides a margin after the first two terms cancel in
the proof of Lemma~\ref{lem:sum}.

\begin{lemma}[A local estimate with a second term]\label{lem:local}
Assume the hypotheses of Theorem~\ref{loc:yu-stewart}, with $m'$
bounded. Suppose
$p\to\infty$, $\log p\asymp\log n$, $U/\delta\asymp p$ and
$Z\asymp\log p$. Take $k=\lfloor\laa Z/V\rfloor$. If
\begin{align}
 h(x_1)(1+\log B)&\ll H\log n,\notag\\
 \frac{m'Z}{\log U}\frac{1}{k-1}\sum_{i=2}^k h(x_i)
     &\le V-A_0+o(1/V),\label{eq:mean}
\end{align}
then $v_{\qq'}(\Lambda)\ll pH\exp(-\mathcal D(Z))$.
With $V+O(1)$ in place of the right side of \eqref{eq:mean} one has
$v_{\qq'}(\Lambda)\ll pH\exp((-\laa+o(1))Z/V)$.
Both estimates are uniform whenever the hypotheses are uniform.
\end{lemma}

\begin{proof}
Since $1\le f\le m'$ and $m'$ is bounded, $\log U\asymp Z$.
In particular $k\to\infty$ and $k/\log U\asymp 1/V$. Hence
\begin{align*}
 \log\Omega_1
 &=\log p+O(1)+k\log(k/\log U)
   =\log p+O(Z\log V/V),\\
 \log\Omega_2&=k+\log\log U=O(Z/V+V).
\end{align*}
The errors are $o(\log p)$, so eventually $\Omega=\Omega_1$.

Let $W$ denote the upper bound in \eqref{eq:mean}, in either version
of the lemma. The arithmetic--geometric mean inequality yields
\[
 \prod_{i=2}^k h(x_i)
 \le\left(\frac{1}{k-1}\sum_{i=2}^k h(x_i)\right)^{k-1}
 \le\left(\frac{\log U}{m' Z}\,W\right)^{k-1}.
\]
The last base is of order $V$ and eventually exceeds one, so the same
upper bound holds with exponent $k$. Also,
\begin{align*}
 D_{m',k,B}\,h(x_1)
 &\ll \sqrt{k+1}\log(2k)\,(k+1)^2(1+\log B)\,h(x_1)\\
 &\ll (k+1)^4 H\log n .
\end{align*}
After dividing \eqref{yu} by $pH$ the factors $m'$ and $\log U$
inside the $k$th powers cancel, giving
\begin{equation}\label{eq:localproduct}
 \frac{v_{\qq'}(\Lambda)}{pH}
 \ll (k+1)^4\log n
    \left(7\ee\frac{p-1}{p-2}\,\frac{kW}{Z}\right)^k .
\end{equation}
The logarithm of the prefactor is $O(V)$ because $\log n\asymp Z$.

In the sharper case $W/V=1-A_0/V+o(V^{-2})$. Since
$7\ee\laa=\ee^{-1}$, $k/Z\le\laa/V$ and $p^{-1}=o(V^{-2})$, we get
\begin{align*}
 \log\left(7\ee\frac{p-1}{p-2}\frac{kW}{Z}\right)
 &\le -1+O(p^{-1})+\log\big(1-A_0/V+o(V^{-2})\big)\\
 &=-1-\frac{A_0}{V}-\frac{A_0^2}{2V^2}+o(V^{-2}).
\end{align*}
Multiplying this upper bound by $k=\laa Z/V+O(1)$ costs $O(1)$
from the floor. The logarithm of the upper bound in
\eqref{eq:localproduct} is therefore at most
\[
 -\frac{\laa Z}{V}\left(1+\frac{A_0}{V}
                   +\frac{A_0^2}{2V^2}\right)
   +o(Z/V^3)+O(V).
\]
As $V^4/Z\to0$, the two errors together are eventually smaller in
absolute value than $\laa A_0^2 Z/(6V^3)$. This proves the bound
with \eqref{eq:save}. In the weaker case $W/V=1+O(1/V)$, so the
logarithm of the base in \eqref{eq:localproduct} is at most
$-1+O(1/V)$. The resulting exponent is
$-\laa Z/V+O(Z/V^2+V)$, as asserted.
\end{proof}

\subsection{The mean logarithmic norm of small prime ideals}

To verify \eqref{eq:mean}, we need an estimate stable under the
deletion of one auxiliary. The deletion will allow us to insert a
prescribed element without any restrictions on the primes dividing it.

\begin{lemma}[Mean logarithm of the small norms]\label{lem:primes}
Fix a number field $F$. List its unramified prime ideals of residue
degree one in nondecreasing order of norm, allowing any fixed finite
set of exclusions. Write $\ell_j$ for the norm of the $j$th ideal,
retaining ties. With $V=\log Z$ and $k=\lfloor\laa Z/V\rfloor$,
one has $\ell_k\le Z$ for all sufficiently large $Z$. Uniformly in
$1\le i\le k$,
\[
 \frac{1}{k-1}\sum_{\substack{1\le j\le k\\ j\ne i}}\log\ell_j
 \le V-A_0+o_F(1/V).
\]
The implicit dependence on $F$ includes the fixed exclusions.
\end{lemma}

\begin{proof}
Let $\pi_{F,1}(x)$ count the entries of the list of norm at most $x$.
For $F\ne\Q$, the unconditional prime ideal theorem of Lagarias
and Odlyzko \cite{LO} in the form of \cite[Theorem~1.1, (1.6)]{HM} gives the count of
all prime ideals of norm at most $x$, for fixed $F$ and $x$ large, as
\[
 \int_2^x\frac{dt}{\log t}+O_F(x\exp(-c_F\sqrt{\log x}))
\]
for some $c_F>0$. Indeed a possible exceptional zero $\beta_F<1$
is fixed and its term is $O_F(x^{\beta_F})$ for large $x$. For
$F=\Q$ use \cite[Corollary~1.3]{JY}. The constant shift between
the two conventions for the logarithmic integral is absorbed in
the error term. In both cases decreasing $c_F$ absorbs any fixed
power of $\log x$ multiplying the exponential error.
Prime ideals of residue degree at least two lie over rational primes
at most $\sqrt{x}$, so at most $[F:\Q]\sqrt{x}$ entries are lost.
The ramified primes and the fixed exclusions cost $O_F(1)$ more.
Two integrations by parts now give
\[
 \pi_{F,1}(x)=\frac{x}{\log x}+\frac{x}{(\log x)^2}
                    +O_F\!\left(\frac{x}{(\log x)^3}\right).
\]
For the integral remainder, split $\int_2^x dt/(\log t)^3$ at
$\sqrt{x}$ and bound the two pieces by $O(\sqrt{x})$ and
$O(x/(\log x)^3)$, respectively.

In particular $\pi_{F,1}(x)\ge x/\log x$ for all sufficiently
large $x$. Since $\laa<1$, applying this at $Z$ gives $\ell_k\le Z$.
For each sufficiently large $j\le k$ we then have
\[
 \frac{\ell_j-1}{V}\le \frac{\ell_j-1}{\log(\ell_j-1)}
 \le\pi_{F,1}(\ell_j-1)<j .
\]
The strict inequality holds even with ties. Thus $\ell_j\le1+jV$.
The finitely many initial $j$ also satisfy this inequality once $V$
is large. Summing $\log(1+jV)\le\log V+\log j+1/(jV)$ and using
Stirling's formula gives
\begin{align*}
 \frac{1}{k}\sum_{j=1}^k\log\ell_j
 &\le\log V+\frac{\log(k!)}{k}+O\!\left(\frac{1+\log k}{kV}\right)\\
 &=\log(kV)-1+O\!\left(\frac{1+\log k}{k}\right)\\
 &\le V+\log\laa-1+O(V/k).
\end{align*}
Each summand lies in $[0,V]$. Removing any one increases the mean by
at most $V/(k-1)=o(1/V)$. Since $\log\laa-1=-A_0$, this proves the lemma.
\end{proof}

\subsection{Rational auxiliaries in the positive case}

For $f'=1$ we may already apply the local estimate with rational
primes. Their heights introduce the degree $m$ in the choice of $Z$,
but the construction works uniformly as $M$ varies.

\begin{cor}[Rational auxiliaries]\label{cor:rational}
In the positive case of Proposition~\ref{prop:reduction}, for fixed
$d$ and $\log p\asymp\log n$,
\[
 a_{\pp}\ll_d pH\exp\big(-\mathcal D((\log p)/m)\big).
\]
\end{cor}

\begin{proof}
Take $M'=M$, $\qq'=\qq$, $U=p$, $\delta=1$, $Z=(\log p)/m$
and $k=\lfloor\laa Z/\log Z\rfloor$. Choose the first $k$ rational
primes of Lemma~\ref{lem:primes} with $F=\Q$. They are at most
$Z<p$, so they are $\qq$-units.

Write $\mu(M)$ for the roots of unity of $M$. The quotient
$M^\times/\mu(M)$ is torsion-free, so it embeds into its tensor
product with $\Q$ over $\Z$. In this vector space the images of the
primes are independent. Indeed, after clearing denominators, a relation
would make
a product of rational primes with integral exponents a root of unity.
That product is a positive rational number and hence equals one,
so unique factorization forces every exponent to vanish.
The image of $\gamma$ is nonzero since it has infinite order modulo
torsion. If this image lies in the span of the primes, remove a
prime whose coefficient in its expansion is nonzero. The span of
the others then excludes $\gamma$. If the image already lies outside
the span, remove any prime. In either case the list formed by
$x_1=\gamma$ and the remaining $k-1$ primes is multiplicatively
independent. It generates $M=\Q(\gamma)$.

For the exponents $(n,0,\ldots,0)$ we have $B=n$ for $n\ge2$,
and $h(x_1)=TH\ll_d H$ by \eqref{compare}. As $mZ/\log U=1$
and $h(\ell_j)=\log\ell_j$, Lemma~\ref{lem:primes} gives
\eqref{eq:mean}. Apply Lemma~\ref{lem:local} and use
$a_{\pp}\le v_{\qq}(\gamma^n-1)$ from \eqref{compare}.
\end{proof}

\section{Small auxiliary numbers in a fixed field}\label{sec:aux}

The rational auxiliaries of Corollary~\ref{cor:rational} give
$Z=(\log p)/m$. We now aim for $Z=\log\N\qq$.
For $f'=1$ we will construct elements of height exactly
$(\log\ell)/m$ from prime ideals of norm $\ell$ in $M$.
For $f'=2$ the larger parameter $Z=2\log p$ allows a bounded
additive error in the heights, provided we can also produce a
residue index of order $p$.

Suppose $\alpha$ varies in a fixed number field $K_0$. Every possible
$M$ lies inside $K_0$, and the normal closure of $K_0$ has a finite
Galois group. Thus only finitely many fields $M$ and involutions of
these fields can occur. All constants below may be taken uniformly
over this finite collection. At the prime $\qq$ of
Proposition~\ref{prop:reduction} we put
\[
 U=p^{f'},\qquad Z=\log U,\qquad V=\log Z,\qquad
 k=\left\lfloor\frac{\laa Z}{V}\right\rfloor.
\]
We construct the inputs in $M$ and prove that they generate $M$
before applying Theorem~\ref{loc:yu-stewart}. Throughout this section
$p$ is sufficiently large, so $k\ge10$.

\subsection{Extracting powers of two from the prescribed element}

To gain the residue index in \eqref{yu}, we must include an element
representing the original power in a list of independent square
classes. The class of $\gamma$ in $M^\times/(\mu(M)M^{\times2})$ may vanish.
We first replace it by a nonzero class, keeping track of the cost
of the corresponding change of exponent.

\begin{lemma}[Extraction modulo torsion]\label{loc:extract}
Put $u_0=|\mu(M)|$. There exists a largest integer $j_\chi\ge0$
for which
\begin{equation}\label{power}
 \gamma=\xi\chi^{2^{j_\chi}},\qquad \xi\in\mu(M),\quad \chi\in M^\times .
\end{equation}
With this choice $\chi$ is a $\qq$-unit and
$\chi\notin\mu(M)M^{\times2}$. If $f'=2$, the involution $\tau$ of
Proposition~\ref{prop:reduction} satisfies $\chi\tau(\chi)\in\mu(M)$.
For either sign set $B=2^{j_\chi} u_0 n$. For $n\ge2$ we have
\begin{align}
 v_{\qq}(\gamma^n-1)
 &\le v_{\qq}(\gamma^{u_0 n}-1)
   =v_{\qq}(\chi^B-1),\label{powers}\\
 h(\chi)(1+\log B)
 &=2^{-j_\chi}TH(1+j_\chi\log 2+\log u_0+\log n)
   \ll_d H\ls n .\label{heightuniform}
\end{align}
\end{lemma}

\begin{proof}
The choice $j_\chi=0$, $\xi=1$, $\chi=\gamma$ is possible. In any
representation \eqref{power} we have $h(\chi)=2^{-j_\chi}TH>0$.
Since $[\Q(\chi):\Q]\le m$, the lower bound in
\cite[Lemma~4.2]{BGH} gives
\[
 2^{j_\chi}\le 4m(\ls m)^3 TH .
\]
This proves existence of a maximum for each $\gamma$. If
$\chi=\xi_1 t^2$ for $\xi_1\in\mu(M)$ and $t\in M^\times$, then
$\gamma=\xi\xi_1^{2^{j_\chi}}t^{2^{j_\chi+1}}$, contradicting
maximality. Taking valuations in \eqref{power} gives $v_\qq(\chi)=0$
because $v_\qq(\gamma)=0$. For $f'=2$ we also have
\[
 1=\gamma\tau(\gamma)
  =\xi\tau(\xi)\big(\chi\tau(\chi)\big)^{2^{j_\chi}},
 \qquad \big(\chi\tau(\chi)\big)^{2^{j_\chi}u_0}=1.
\]

The factorization
$\gamma^{u_0 n}-1=(\gamma^n-1)\sum_{i=0}^{u_0-1}\gamma^{in}$
in the local ring and the identity $\xi^{u_0}=1$ give \eqref{powers}.
For \eqref{heightuniform} substitute the height of $\chi$ and use
$j_\chi 2^{-j_\chi}\le1$, $T\ll_d1$ and $\ph(u_0)\le m\le d$,
which implies $u_0\ll_d1$. In particular the bound is uniform in
$j_\chi$ even when the height $H$ varies.
\end{proof}

\subsection{A small element in each prime ideal}

The construction starts with an integral element that may have
additional prime ideal factors. We first bound their total norm and
then use that bound separately in the two residue degrees.

\begin{lemma}[Small representatives]\label{loc:lattice}
Write $\Delta_M$ for the discriminant of $M$ and set
$C_M=2|\Delta_M|^{1/(2m)}$. For each unramified degree-one prime
ideal $\llp$ of $M$ above $\ell$, there is a nonzero $z\in\llp$
satisfying
\begin{equation}\label{box}
 |\rho z|\le C_M\ell^{1/m}
 \quad(\rho:M\hookrightarrow\mathbb C),\qquad
 (z)=\llp\mathfrak b,\quad \N\mathfrak b\le C_M^m
\end{equation}
for an integral ideal $\mathfrak b$. At each embedding one also has
\begin{equation}\label{eq:lower-arch}
 |\rho z|\ge C_M^{1-m}\ell^{1/m}.
\end{equation}
\end{lemma}
\begin{proof}
Write $r_1$ for the number of real embeddings and $r_2$ for the
number of conjugate pairs of complex embeddings of $M$. In
$\mathbb R^{r_1}\times\mathbb C^{r_2}$ the lattice of $\OO_M$ has
covolume $2^{-r_2}|\Delta_M|^{1/2}$. Passing to its sublattice
$\llp$ multiplies this by the index $\ell$. Let
$R=C_M\ell^{1/m}$ and take the product of $r_1$ intervals $[-R,R]$
and $r_2$ closed discs of radius $R$ about zero. This body is convex
and centrally symmetric. Since $r_1+2r_2=m$, its volume is
\[
 2^{r_1}\pi^{r_2}R^m
 =2^{r_1}\pi^{r_2}2^m|\Delta_M|^{1/2}\ell
 >2^m\,2^{-r_2}|\Delta_M|^{1/2}\ell.
\]
Minkowski's convex body theorem \cite[Lecture~14]{Mink} gives a nonzero lattice
point $z$. The containment $(z)\subseteq\llp$ makes
$\mathfrak b=(z)\llp^{-1}$ integral, and
\[
 1\le\N\mathfrak b
 =\frac{|\N_{M/\Q}z|}{\ell}
 =\frac{1}{\ell}\prod_{\rho:M\hookrightarrow\mathbb C}|\rho z|
 \le C_M^m .
\]
The product is at least $\ell$. Bounding the $m-1$ factors
other than $|\rho z|$ from above gives
$|\rho z|\ge\ell/(C_M\ell^{1/m})^{m-1}$, which is
\eqref{eq:lower-arch}.
\end{proof}

\subsection{Auxiliaries for the two residue degrees}

For $f'=1$ the additive constant in a bound of the form
$mh(y)\le\log\ell+O_M(1)$ would affect the coefficient of $1/V$
in the saving. For $f'=2$ we need a quotient of relative norm one.
Both constructions will allow us to prescribe the positive valuations
at the selected ideals.

\begin{lemma}[Choice of auxiliaries]\label{loc:construct}
There exist $k$ distinct unramified degree-one prime ideals $\llp_i$
of $M$ with $C_M^m<\ell_i=\N\llp_i\le Z$ and $\qq$-units
$y_{\llp_i}\in M^\times$ satisfying the following conditions.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $f'=1$, take the first $k$ ideals from Lemma~\ref{lem:primes}
after fixed exclusions depending only on $M$. Then
$mh(y_{\llp_i})=\log\ell_i$.
\item If $f'=2$, take one ideal from each of $k$ distinct
$\tau$-orbits. Then
\[
 y_{\llp_i}\tau(y_{\llp_i})=1,\qquad
 mh(y_{\llp_i})\le\log\ell_i+m\log C_M .
\]
\end{enumerate}
In both cases $v_{\llp_i}(y_{\llp_i})=1$, and $\llp_i$ is the only
prime over $\ell_i$ with positive valuation on $y_{\llp_i}$.
The valuation at every other selected ideal is zero.
\end{lemma}

\begin{proof}
For each candidate $\llp$ of norm $\ell$, take $z$ and
$\mathfrak b$ as in Lemma~\ref{loc:lattice}.

\emph{Residue degree one.}
We remove the contribution of $\mathfrak b$ to the positive finite
valuations. Put $c_{\mathfrak b}=\N\mathfrak b$.
This positive integer annihilates the additive group
$\OO_M/\mathfrak b$, so $(c_{\mathfrak b})=\mathfrak b\mathfrak a_{\mathfrak b}$
for an integral ideal $\mathfrak a_{\mathfrak b}$. Hence
\[
 y_{\llp}=\frac{z}{c_{\mathfrak b}},\qquad
 (y_{\llp})=\frac{\llp}{\mathfrak a_{\mathfrak b}} .
\]
Omit a fixed initial interval of rational primes so that every
remaining $\ell$ exceeds $C_M^m$ and
$C_M^{1-m}\ell^{1/m}>C_M^m$. Then $\ell$ divides none of the
integers $c_{\mathfrak b}$, and \eqref{eq:lower-arch} implies
$|\rho y_{\llp}|>1$ at every embedding. Consequently the only
positive finite valuation of $y_{\llp}$ is one at $\llp$, and all
archimedean terms in the height formula for $y_{\llp}^{-1}$ vanish.
We obtain the identity
\begin{equation}\label{eq:exactheight}
 m h(y_{\llp})=m h(y_{\llp}^{-1})
 =\sum_w\max(0,v_w(y_{\llp}))\log\N w=\log\ell .
\end{equation}
Use the first $k$ prime ideals of Lemma~\ref{lem:primes} for $F=M$
after these omissions. They have norms at most $Z$ for large $p$.
Distinct ideals above the same rational prime are allowed.

\emph{Residue degree two.}
For $f'=2$ the residue index will depend on the action of $\tau$.
This involution has no fixed point among unramified degree-one prime
ideals of $M$. Indeed, fixing such an ideal $\llp$ would extend
$\tau$ to an automorphism of $M_{\llp}=\Q_\ell$ fixing $\Q_\ell$,
forcing $\tau$ to be the identity on $M$. Each orbit therefore
consists of two ideals of equal norm. After omitting $\ell\le C_M^m$,
the number of orbits of norm at most $Z$ is
$(1/2+o_M(1))Z/\log Z$ by the count in Lemma~\ref{lem:primes}.
As $\laa<1/2$, we may choose $k$ representatives in distinct orbits.

For each representative take $z$ as in \eqref{box} and set
\[
 y_{\llp}=\frac{z}{\tau(z)},\qquad
 y_{\llp}\tau(y_{\llp})=1,\qquad
 (y_{\llp})=\frac{\llp\,\mathfrak b}{\tau(\llp)\,\tau(\mathfrak b)} .
\]
Applying \eqref{eq:height-quotient} to the two integral coordinates
keeps the coefficient of $\log\ell$ equal to one. Indeed,
\begin{align*}
 m h(y_{\llp})
 &=\sum_{\rho:M\hookrightarrow\mathbb C}
       \log\max\{|\rho z|,|\rho\tau(z)|\}\\
 &\quad-\sum_w\min\{v_w(z),v_w(\tau(z))\}\log\N w\\
 &\le m\log(C_M\ell^{1/m})=\log\ell+m\log C_M .
\end{align*}
Both coordinates are integral, so the finite sum is subtracted with
nonnegative summands. The archimedean bound follows from \eqref{box}
because composition with $\tau$ permutes the embeddings.

\emph{Valuations in both constructions.}
Write $\llp_1,\ldots,\llp_k$ for the selected ideals in either
construction. All rational primes supporting the extra numerator
or denominator factors have size at most $C_M^m$. The selected ideals
lie over larger primes, all at most $Z\le2\log p<p$ for large $p$.
In particular the $y_{\llp_i}$ are $\qq$-units. The ideal
factorizations give the valuation matrix
\[
 v_{\llp_i}(y_{\llp_j})=
 \begin{cases}
  1,& i=j,\\
  0,& i\ne j .
 \end{cases}
\]
For $f'=2$ the negative valuation at $\tau(\llp_j)$ contributes no
matrix entry because only one ideal per orbit was selected.
The factorizations also show that $\llp_i$ is the only prime above
$\ell_i$ with positive valuation on $y_{\llp_i}$, as required.
\end{proof}

\subsection{Independence and generation of the field}

We must check that the field of the input list in
Theorem~\ref{loc:yu-stewart} agrees with the field where the
valuations and residue action have been computed. Put
$\mathcal V_M=M^\times/(\mu(M)M^{\times2})$, viewed as a vector
space over $\F_2$.

\begin{lemma}[Independence and field generation]\label{loc:generate}
The $k$ elements of Lemma~\ref{loc:construct} have independent
classes in $\mathcal V_M$. Each one generates $M$ over $\Q$.
\end{lemma}
\begin{proof}
Every root of unity has zero valuation, and a square has even
valuation. Reducing the valuation matrix of Lemma~\ref{loc:construct}
modulo two therefore proves independence in $\mathcal V_M$.

Each individual $y=y_{\llp}$ generates $M$ over $\Q$. To prove this,
set $F=\Q(y)$ and $\mathfrak r=\llp|_F$. Both ramification index and
residue degree at $\llp$ over $\ell$ equal one. By the tower law the
same holds over $\mathfrak r$. The local degree formula gives
\[
 [M:F]=\sum_{\mathfrak s\mid\mathfrak r}
            e(\mathfrak s/\mathfrak r) f(\mathfrak s/\mathfrak r).
\]
The term at $\llp$ is one. If $[M:F]>1$, a second prime
$\mathfrak s$ over $\mathfrak r$ must occur. Since $y\in F$,
\[
 v_{\mathfrak r}(y)=v_{\llp}(y)=1,\qquad
 v_{\mathfrak s}(y)=e(\mathfrak s/\mathfrak r)v_{\mathfrak r}(y)>0 .
\]
This contradicts the fact that $\llp$ is the only prime over $\ell$
with positive valuation in either factorization.
\end{proof}

\subsection{The square classes and the residue index}

The last step before applying the local inequality is to insert
$\chi$ into the list while preserving square-class independence.
This exchanges one auxiliary, as allowed in Lemma~\ref{lem:primes}.

\begin{lemma}[Inserting the prescribed element]\label{loc:exchange}
Take $\chi$ from Lemma~\ref{loc:extract}. One can choose $k-1$
of the auxiliary numbers of Lemma~\ref{loc:construct} so that
together with $x_1=\chi$ they satisfy the input hypotheses of
Theorem~\ref{loc:yu-stewart} with $M'=M$, $\qq'=\qq$ and
$J_{\rm sq}=2^{k+1}$. The allowed choices of $\delta$ include
\[
 \delta=1\quad(f'=1),\qquad
 \delta=\lfloor (p-1)/u_0\rfloor\quad(f'=2).
\]
For these choices $U/\delta\asymp_{K_0}p$.
\end{lemma}
\begin{proof}
The class of $\chi$ in $\mathcal V_M$ is nonzero by
Lemma~\ref{loc:extract}. If the class
belongs to the span of the $k$ selected classes, remove one with
coefficient one in its unique expansion. If it lies outside the
span, remove any one. In both cases, label the retained elements
$x_2,\ldots,x_k$ and put $x_1=\chi$. The retained classes are independent
by Lemma~\ref{loc:generate}. Their span excludes the class of
$\chi$ by the choice of deletion, so all $k$ classes are independent.
Each of $x_2,\ldots,x_k$ generates $M$ by the same lemma, proving
$M'=M$. All entries are $\qq$-units by construction.

For multiplicative independence, suppose $\prod_{i=1}^k x_i^{a_i}=1$
with integers $a_i$ not all zero. Write $a_i=2^j a_i'$ with a common
$j\ge0$ chosen so that at least one $a_i'$ is odd.
Then $(\prod_i x_i^{a_i'})^{2^j}=1$, so the product lies in $\mu(M)$.
This contradicts independence in $\mathcal V_M$.
Choose $x_0$ of maximal $2$-power order in $\mu(M)$. It cannot be a
square in $M$, as a square root would have twice its order.
A square relation on $x_0,\ldots,x_k$ projects to a relation in
$\mathcal V_M$, forcing the exponents of $x_1,\ldots,x_k$ to be
even. The remaining exponent of $x_0$ is then even as well.
Lemma~\ref{loc:multiquad} gives $J_{\rm sq}=2^{k+1}$.

For $f'=1$ choose $\delta=1$. For $f'=2$ the residue action of
$\tau$ at $\qq$ is $p$th powering. The norm homomorphism
\[
 \mathcal N:\F_{p^2}^{\times}\longrightarrow\F_p^{\times},\qquad
 t\longmapsto t^{p+1}
\]
has kernel of order $p+1$, since $\F_{p^2}^\times$ is cyclic of order
$(p-1)(p+1)$. For a $\qq$-unit $x$ we have
$\mathcal N(\bar x)=\overline{x\tau(x)}$. Each $x_i$ for $i\ge2$ has product
$x_i\tau(x_i)=1$, while the products for $\chi$ and $x_0$ belong to
$\mu(M)$. Hence $\mathcal N(G_{\qq})$ lies in the reduction of $\mu(M)$
and has size at most $u_0$. It follows that
\[
 |G_{\qq}|=|G_{\qq}\cap\ker\mathcal N|\,|\mathcal N(G_{\qq})|
   \le(p+1)u_0,\qquad
 \delta_*=\frac{p^2-1}{|G_{\qq}|}\ge\frac{p-1}{u_0}.
\]
Taking $\delta=\lfloor(p-1)/u_0\rfloor$ for sufficiently large $p$
gives $U/\delta\asymp_{K_0}p$ also in this case, since $u_0\ll_d1$
and $U=p^2$.
\end{proof}

\subsection{The two local savings}

The residue index has reduced the leading factor to order $p$ in
both cases. The remaining difference lies in the scale $Z=\log U$
and the precision available for the mean height.

\begin{prop}[Local estimates in a fixed field]\label{prop:fieldlocal}
In a fixed ambient field $K_0$, uniformly for $\log p\asymp\log n$ on
the ideals of Proposition~\ref{prop:reduction}, one has
\[
 a_{\pp}\ll_{K_0} pH
 \begin{cases}
 \exp(-\mathcal D(\log p)),&f'=1,\\
 \exp\big((-2\laa+o_{K_0}(1))L_p\big),&f'=2.
 \end{cases}
\]
\end{prop}

\begin{proof}
Use Lemma~\ref{loc:exchange} with the exponent vector
$(B,0,\ldots,0)$ from Lemma~\ref{loc:extract}.
By \eqref{compare}, \eqref{powers} and \eqref{heightuniform},
\[
 a_{\pp}\le v_{\qq}(\gamma^n-1)\le v_{\qq}(\chi^B-1),\qquad
 h(\chi)(1+\log B)\ll_{K_0}H\log n .
\]
Here $m'=m$ and $m'Z/\log U=m$. For $f'=1$, let $i$ index the
deleted ideal and $\ell_j=\N\llp_j$. By \eqref{eq:exactheight}
and Lemma~\ref{lem:primes},
\[
 \frac{m}{k-1}\sum_{j=2}^k h(x_j)
 =\frac{1}{k-1}\sum_{\substack{1\le j\le k\\ j\ne i}}\log\ell_j
 \le V-A_0+o_{K_0}(1/V).
\]
Lemma~\ref{lem:local} applies with $Z=\log p$. For $f'=2$, each
retained element satisfies $mh(x_j)\le\log Z+m\log C_M$ for $j\ge2$,
which gives the weaker mean bound. In this case
\[
 \frac{Z}{\log Z}
 =\frac{2\log p}{\log\log p+\log 2}
 =(2+o(1))L_p .
\]
The weaker estimate of Lemma~\ref{lem:local} gives the second line.
Uniformity follows from the finiteness of the fields and involutions
fixed at the start of the section.
\end{proof}

The degree-two estimate has twice the leading saving required for
the fixed-field cutoff. The degree-one estimate therefore determines
the precision needed when summing over the two classes in \eqref{class}.

\section{Summing the local estimates}\label{sec:sum}

We now combine the restriction on the possible rational primes from
Section~\ref{sec:lift} with the valuation estimates of
Sections~\ref{sec:log} and~\ref{sec:aux}. Two factors of the cutoff
enter the calculation. One comes from counting candidates in two
residue classes and the other from the factor $p$ in the valuation
bound. This explains the factor $1/2$ in \eqref{eq:cut}. To retain
the second term there, we must evaluate the local saving at the upper
end of the summation range.

\subsection{The endpoint calculation}
For a set $\mathcal S\subseteq\pcal_n$ write
$\mathcal S(X)=\{\pp\in\mathcal S:p\le X\}$.
The next lemma applies to either sign in \eqref{class} and also to
their union. Throughout the lemma, the parameter $b$ is the one
in the definition of $X_b$.

\begin{lemma}[Summation at the cutoff]\label{lem:sum}
Fix $b\ge1$ and the degree $d$. Suppose that the primes below
$\mathcal S\subseteq\pcal_n$ satisfy the congruences in \eqref{class}
with a common $T\ll_d1$. Suppose further that, uniformly for
$\pp\in\mathcal S(X_b(n))$,
\[
 a_{\pp}\ll pH\exp\big(-\mathcal D((\log p)/b)\big),
\]
where $\mathcal D$ is given by \eqref{eq:save}. Put $z=z_b(n)$
and $V=\log z$. There exists $\kappa_b>0$ such that
\[
 \frac{\wt_n(\mathcal S(X_b(n)))}{\ph(n)H}
 \ll \exp\big(-\kappa_b z/V^3\big).
\]
The implied constant may depend on $b,d$ and the constants in the
hypotheses.
\end{lemma}

\begin{proof}
Set $X=X_b(n)$ and $n_T=n/\gcd(n,T)$. Since a rational prime is
greater than one, a prime congruent to $1$ or $-1$ modulo $n_T$
is at least $n_T-1$. Moreover, the number of candidates is bounded by
\begin{equation}\label{eq:count-candidates}
 \#\{p\le X:p\equiv\pm1\bmod n_T\}
 \le 2\left(1+\frac{X}{n_T}\right)
 \le 4T\frac{X}{n},
\end{equation}
using $X\ge n$. In particular, all the primes in the sum tend to
infinity uniformly, since $n_T-1\ge n/T-1$.

To bound each summand, define $F_b(x)=x\exp(-\mathcal D((\log x)/b))$
for sufficiently large $x$. For any integer $j\ge1$,
\[
 \frac{d}{du}\frac{u}{(\log u)^j}
 =\frac{1}{(\log u)^j}\left(1-\frac{j}{\log u}\right).
\]
For $j=1,2,3$ these derivatives are positive for $u>\ee^3$.
All three coefficients in \eqref{eq:save} are positive, so
$0<\mathcal D'(u)\ll1/\log u$ for $u>\ee^3$. Thus
\[
 \frac{x F_b'(x)}{F_b(x)}
 =1-\frac1b\mathcal D'((\log x)/b)
 =1+O_b(1/\log\log x)>0
\]
eventually. We may replace $F_b(p)$ by $F_b(X)$ in an upper bound.
For each rational prime the degree formula gives
\[
 \sum_{\pp\mid p}\log\N\pp
 =(\log p)\sum_{\pp\mid p}f_{\pp}
 \le(\log p)\sum_{\pp\mid p}e(\pp/p)f_{\pp}=d\log p.
\]
Grouping the ideals by $p$ and using \eqref{eq:count-candidates},
we obtain
\begin{align}
 \frac{\wt_n(\mathcal S(X))}{\ph(n)H}
 &\ll\frac{1}{d\ph(n)H}\frac{X}{n}\,
       H F_b(X)\,d\log X\notag\\
 &=\frac{n}{\ph(n)}\log X\,
 \exp\big(2\log(X/n)-\mathcal D((\log X)/b)\big).
 \label{eq:sum}
\end{align}

We compute the difference of the two exponents. Put
$r=\laa/(2b)$, $z'=(\log X)/b$ and $V'=\log z'$.
By \eqref{eq:cut},
\begin{align*}
 2\log(X/n)&=\frac{\laa z}{V}\left(1+\frac{A_0+r}{V}\right),\\
 \frac{z'}{z}&=1+\frac rV+\frac{r(A_0+r)}{V^2}.
\end{align*}
For $u=r/V+r(A_0+r)/V^2$ we have $u=O_b(1/V)$.
Expanding $\log(1+u)=u-u^2/2+O(u^3)$ gives
\[
 V'=V+\frac rV+\frac{rA_0+r^2/2}{V^2}+O_b(V^{-3}).
\]
Inverting $V'/V=1+r/V^2+O_b(V^{-3})$ yields
\[
 \frac{V}{V'}=1-\frac r{V^2}+O_b(V^{-3}),\qquad
 \frac1{V'}=\frac1V+O_b(V^{-3}).
\]
Consequently
\begin{align*}
 \frac{\mathcal D(z')}{\laa z/V}
 &=\frac{z'}z\frac V{V'}
      \left(1+\frac{A_0}{V'}+\frac{A_0^2}{3(V')^2}\right)\\
 &=\left(1+\frac rV+\frac{r(A_0+r)-r}{V^2}\right)
   \left(1+\frac{A_0}{V}+\frac{A_0^2}{3V^2}\right)
   +O_b(V^{-3})\\
 &=1+\frac{A_0+r}{V}
    +\frac{A_0^2/3+r(2A_0+r-1)}{V^2}+O_b(V^{-3}).
\end{align*}
The coefficient $J_b=A_0^2/3+r(2A_0+r-1)$ is positive since
$A_0>1$ and $r>0$. The first two terms cancel exactly, leaving
\begin{equation}\label{eq:cutoff-margin}
 2\log(X/n)-\mathcal D(z')
 =-\laa J_b\frac z{V^3}+O_b\left(\frac z{V^4}\right).
\end{equation}
Finally, $n/\ph(n)\ll\log n$ by \eqref{eq:elementary-counts},
and $\log X\sim\log n=bz$. The logarithm of the prefactor in
\eqref{eq:sum} is therefore $O_b(V)=o(z/V^3)$.
For example, $\kappa_b=\laa J_b/2$ is admissible for all
sufficiently large $n$.
\end{proof}

\subsection{The fixed-field and fixed-degree conclusions}
Write $\mathcal S_+$ and $\mathcal S_-$ for the sets retained in
Proposition~\ref{prop:reduction} with signs $+1$ and $-1$,
respectively. Their complement $\mathcal R_n$ in $\pcal_n$ satisfies
\begin{equation}\label{eq:residual-ratio}
 \frac{\wt_n(\mathcal R_n)}{\ph(n)H}
 \ll_d\frac{n^{1/2+o_d(1)}}{\ph(n)}
 =n^{-1/2+o_d(1)}.
\end{equation}
This error is uniform over the base. The choice of local estimate for
the two remaining sets determines the uniformity of the conclusion.

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
Take $X=X_1(n)$. By Corollary~\ref{mass:parity}, $p\ge n/T-1$
on the two sets retained by Proposition~\ref{prop:reduction}.
Since $T\ll_d1$, on both sets we have
\[
 \log n-O_d(1)\le\log p\le\log X
 =\log n+O(L_n)
 \qquad (p\le X).
\]
Thus $\log p\sim\log n$ uniformly. Proposition~\ref{prop:fieldlocal}
gives the hypothesis of Lemma~\ref{lem:sum} with $b=1$ on
$\mathcal S_+$. On $\mathcal S_-$ its estimate has exponent
$(-2\laa+o_{K_0}(1))L_p$. Since
$\mathcal D(\log p)/L_p=\laa+O(1/\log\log p)$, we have
\[
 (-2\laa+o_{K_0}(1))L_p
 \le -\tfrac32\laa L_p\le-\mathcal D(\log p)
\]
for all sufficiently large $n$. We can therefore apply the lemma to
the union. Adding \eqref{eq:residual-ratio} gives
\[
 \frac{\wt_n(p\le X)}{\ph(n)H}
 \ll_{K_0}n^{-1/2+o_{K_0}(1)}
   +\exp\left(-\kappa_1\frac{\log n}{(\log\log n)^3}\right)=o_{K_0}(1).
\]
All bounds are uniform because the degrees are bounded by $[K_0:\Q]$
and only finitely many subfields of $K_0$ can occur. Subtracting
from the total in Lemma~\ref{lem:mass} gives
$\wt_n(p>X)=(1+o_{K_0}(1))\ph(n)H$. This quantity is positive for
all large $n$, proving the existence assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:degree}]
Take $M=\Q(\alpha^T)$ and $m=[M:\Q]$ as in Lemma~\ref{mass:torsion}.
Use the two sets from Proposition~\ref{prop:reduction}.
We first work at the cutoff $X=X_m(n)$. For $\mathcal S_+(X)$
the same bounds on $\log p$ hold uniformly because $1\le m\le d$.
Corollary~\ref{cor:rational} and Lemma~\ref{lem:sum} with $b=m$ give
\[
 \wt_n(\mathcal S_+(X))
 \ll_d \ph(n)H\exp\left(-\kappa_m\frac{z_m(n)}{V_m(n)^3}\right)
 =o_d(\ph(n)H).
\]
Any positive-sign ideal with $\N\pp\le X$ belongs to this set,
since $p\le\N\pp$. For $\mathcal S_-$, the residue degree of
$\qq=\pp|_M$ is two, so $f_{\pp}=2f(\pp/\qq)\ge2$. Hence
\[
 \N\pp\ge p^2\ge(n/T-1)^2>X_m(n)
\]
for large $n$. The last inequality follows from $T\ll_d1$ and
$X_m(n)=n^{1+o_d(1)}$. Adding the error in \eqref{eq:residual-ratio}
proves the norm bound. If no conjugate $\beta$ has $\alpha\beta$
torsion, the negative sign cannot occur, and the same calculation
gives the bound for $p$. Corollary~\ref{mass:parity} shows that
this hypothesis is automatic for odd $d$.

Finally, for $m<d$ formula \eqref{eq:cut} gives
\[
 \log\frac{X_m(n)}{X_d(n)}
 =\left(\frac{\laa}{2}\left(\frac1m-\frac1d\right)
       +O_d(1/\log\log n)\right)L_n>0
\]
eventually. For $m=d$ the cutoffs agree. Monotonicity of the mass
in the cutoff proves the assertions with $X_d(n)$ as well.
\end{proof}

The estimates for the two signs have different ranges of uniformity.
We isolate the bounds used to study the effect of changing the field.

\begin{cor}[Separate bounds for the two signs]\label{sum:signs}
Uniformly for admissible bases of a fixed degree $d$ one has
$\wt_n(\mathcal S_+(X_d(n)))=o_d(\ph(n)H)$. In a fixed number field
$K_0$, for each fixed $0<c<\laa$ and $X=n\exp(cL_n)$ one also has
$\wt_n(\mathcal S_-(X))=o_{K_0,c}(\ph(n)H)$ uniformly for the
admissible bases in $K_0$.
\end{cor}
\begin{proof}
The positive-sign estimate in the proof of Theorem~\ref{thm:degree}
preceded the use of the conjugate condition. For the negative sign,
$n/T-1\le p\le X$ implies $\log p/\log n=1+O_{d,c}(1/\log\log n)$
and hence $L_p/L_n=1+o_{d,c}(1)$. By
Proposition~\ref{prop:fieldlocal},
\[
 a_{\pp}\ll_{K_0,c}XH\exp\big((-2\laa+o_{K_0,c}(1))L_n\big).
\]
There are $O_d(X/n)$ candidates by \eqref{eq:count-candidates}, and
the sum of the logarithms of the ideal norms over each $p$ is at
most $d\log X$. Since $X^2/n=n\exp(2cL_n)$, we obtain
\[
 \frac{\wt_n(\mathcal S_-(X))}{\ph(n)H}
 \ll_{K_0,c}
 \frac n{\ph(n)}\log X\,
 \exp\big((2c-2\laa+o_{K_0,c}(1))L_n\big)=o_{K_0,c}(1).
\]
Here $\log((n/\ph(n))\log X)=O(\log\log n)=o(L_n)$ and
$2c-2\laa<0$.
\end{proof}

To bound this same set when $M$ varies we must control the supply
and heights of the auxiliary elements uniformly in $M$.

\section{Rational primes in fields of growing discriminant}\label{sec:disc}

Corollary~\ref{sum:signs} separates the two signs when the ambient
field varies. We can still treat both at every sufficiently large index when
the discriminant grows at a controlled rate. The relevant field is
$M=\Q(\alpha^T)$, on which the lifted Frobenius acts by the identity
or inversion. We first bound the sizes of the prime ideals needed
for the construction in $M$. The cost in the auxiliary heights will
then determine how many auxiliary elements to use.

\begin{theorem}[A bound with varying discriminant]\label{thm:disc}
Fix a degree $d\ge1$. For an admissible $\alpha$ of degree $d$ let
$T$ be as in Section~\ref{sec:lift}, and let $\Delta_M$ be the
discriminant of $M=\Q(\alpha^T)$. There is a constant $C_d>0$ with
the following property. Set
\[
 D_M=2|\Delta_M|,\qquad R_n=\log\log n+C_d\log D_M .
\]
Fix $0<c<\laa/2$ and a positive function $\eta(n)\to0$.
Uniformly over the admissible $\alpha$ of degree $d$ for which
$\log D_M\le\eta(n)\log n/\log\log n$, we have
\[
 \wt_n\big(p\le n\exp(c\log n/R_n)\big)=o\big(\ph(n)H\big).
\]
\end{theorem}

\subsection{A uniform supply of prime ideals}
The count must be uniform over all fields of bounded degree. In
particular, we retain the dependence on the discriminant in the
contribution of a possible exceptional zero.

\begin{lemma}[A uniform lower bound for the prime ideal count]\label{sum:supply}
Fix $d\ge1$. For a number field $M$ of degree $m\le d$ write
$D_M=2|\Delta_M|$ and let $\pi_M(x)$ count the nonzero prime ideals
of $M$ of absolute norm at most $x$. There is an $a=a(d)\ge2$ such that
\begin{equation}\label{eq:prime-supply}
 \pi_M(x)\gg_d \frac{x}{D_M^a\log x}
 \qquad(x\ge D_M^a).
\end{equation}
\end{lemma}

\begin{proof}
For $m=1$ we have $D_M=2$ and can use the prime number theorem,
enlarging $a$ if necessary. For $m>1$ put
\[
 Q_M=|\Delta_M|m^m,\qquad
 \Li(x)=\int_2^x\frac{dt}{\log t}\quad (x\ge2).
\]
We apply the Chebotarev theorem of Thorner and Zaman
\cite[Theorem~1.1]{TZ} with both the top and the bottom field equal
to $M$. The extension is Galois, the top field differs from $\Q$,
all prime ideals are unramified in the identity extension, and the
unique conjugacy class has relative size one. The resulting estimate,
for absolute constants $c_2,c_3>0$ and $x\ge Q_M^{c_2}$, is
\begin{align*}
 \pi_M(x)&=\mathcal L_M(x)\bigl(1+E_M(x)\bigr),\\
 |E_M(x)|&\ll
 \exp\left(-\frac{c_3\log x}{\log Q_M}\right)
 +\exp\left(-\sqrt{\frac{c_3\log x}{m}}\right).
\end{align*}
Here $\mathcal L_M(x)=\Li(x)$ in the absence of an exceptional real
zero of the Dedekind zeta function of $M$. If such a zero $\beta_{\rm exc}$
exists, then $\mathcal L_M(x)=\Li(x)-\theta_{\rm exc}\Li(x^{\beta_{\rm exc}})$
with $\theta_{\rm exc}\in\{-1,1\}$. In the latter case the uniform lower
bound in \cite[(1-7)]{TZ} gives
\[
 \mathcal L_M(x)\gg
 \frac{\log Q_M}{|\Delta_M|^{1/m}+m^m\log|\Delta_M|}\Li(x)
 \gg_d \frac{\Li(x)}{D_M}.
\]
Indeed $\log Q_M\ge\log4$ and the denominator is at most
$(1+d^d)|\Delta_M|$. The same final bound holds in the absence of
an exceptional zero.

To fix the range, put $B_d=1+d\log d/\log 2$. Then
$\log Q_M\le B_d\log D_M$, so $a\ge c_2 B_d$ ensures
$D_M^a\ge Q_M^{c_2}$. For $x\ge D_M^a$ the error is bounded by
an absolute constant times
\[
 \exp(-c_3a/B_d)+\exp\big(-\sqrt{c_3a\log 2/d}\big).
\]
Choose $a$ sufficiently large in terms of $d$ for this bound to be
at most $1/2$. We obtain
$\pi_M(x)\ge\mathcal L_M(x)/2\gg_d x/(D_M\log x)$, using
$\Li(x)\ge x/(2\log x)$ for $x\ge4$. Weakening $D_M^{-1}$ to
$D_M^{-a}$ proves \eqref{eq:prime-supply}.
\end{proof}

\subsection{Selecting the primes and bounding their heights}
First fix $a$ from Lemma~\ref{sum:supply} and choose the constant
in Theorem~\ref{thm:disc} by
\[
 b_0=2a+4,\qquad C_d=b_0+1 .
\]
Fix $c$ and $\eta$ as in that theorem. In the two lemmas below and
in the proof of the theorem we work under the following assumptions,
with $m=[M:\Q]$,
\[
 \log D_M\le\frac{\eta(n)\log n}{\log\log n},\qquad
 X=n\exp(c\log n/R_n),\qquad \pp\in\mathcal S_+(X)\cup\mathcal S_-(X).
\]
At this ideal write $\qq=\pp|_M$, $f'=f(\qq/p)\in\{1,2\}$ and
$U=\N\qq=p^{f'}$. Set
\begin{equation}\label{eq:disc-parameters}
 Y=\log p,\quad V_p=\log Y,\quad x=D_M^{b_0}YV_p,\quad
 k=\left\lfloor\frac{\laa f'Y}{R_n}\right\rfloor .
\end{equation}
Here $x$ bounds the auxiliary primes. All limits below are uniform
over these choices for fixed $d,c,\eta$.

\begin{lemma}[Selection of degree-one primes]\label{sum:selection}
For sufficiently large $n$ we have $x<p$, $k/V_p\to\infty$ and
$k\ll Y/V_p$. There exist $k$ unramified degree-one prime ideals
$\llp_\ell$ in $M$ over distinct rational primes $\ell$ with
\[
 2^{d+1}\sqrt{D_M}<\ell\le x .
\]
\end{lemma}

\begin{proof}
Since $n/T-1\le p\le X$,
\[
 Y=\log n+O_{d,c}(\log n/R_n+1),\qquad V_p=\log\log n+o(1).
\]
The bound on $\log D_M$ therefore gives, uniformly,
\[
 \frac{R_n V_p}{Y}
 =O_{d,c}\left(\frac{(\log\log n)^2}{\log n}+\eta(n)\right)=o(1).
\]
In particular $k/V_p\to\infty$, $k\ll Y/V_p$ and
$\log x=b_0\log D_M+V_p+\log V_p=o(Y)$, so $x<p$ eventually.

Since $x\ge D_M^a$ for large $n$, we may compare
\eqref{eq:prime-supply} with $\sqrt x$ and with $Y/V_p$.
Substituting $b_0=2a+4$ gives
\begin{align*}
 \frac{\pi_M(x)}{\sqrt x}
 &\gg_d\frac{D_M^2\sqrt{YV_p}}{\log x}
 \gg_d\sqrt{\frac{Y}{V_p}},\\
 \frac{\pi_M(x)}{Y/V_p}
 &\gg_d\frac{D_M^{a+4}V_p^2}{\log x}
 \gg_d V_p.
\end{align*}
For both final inequalities use $\log x\ll_d V_p+\log D_M\ll_d D_M V_p$.
All ideals of norm at most $x$ and residue degree at least two lie
over rational primes at most $\sqrt x$, so there are at most
$d\sqrt x$ of them. Rational primes ramifying in $M$ divide
$\Delta_M$ and therefore account for $O_d(\log D_M)$ ideals. The
lower cutoff removes $O_d(\sqrt{D_M})$ more. These deletions cost
$O_d(\sqrt x)=o(\pi_M(x))$. Retaining just one ideal per remaining
rational prime costs a factor of at most $d$. The second estimate
above and $k\ll Y/V_p$ now give at least $k$ choices.
\end{proof}

We next convert the selected prime ideals into independent elements.
Define the common height bound
\[
 R_{n,p}^*=R_n+1+\log V_p+d\log 2.
\]

\begin{lemma}[Auxiliaries with controlled heights]\label{sum:aux}
For each $\ell$ selected in Lemma~\ref{sum:selection} one can choose
a $\qq$-unit $y_\ell\in M$ generating $M$ over $\Q$ with
$m h(y_\ell)\le R_{n,p}^*$. These elements satisfy
$v_{\llp_\ell}(y_{\ell'})=1$ if $\ell=\ell'$ and zero otherwise.
When $f'=2$ and $\tau$ is the involution of
Proposition~\ref{prop:reduction}, they also satisfy
$y_\ell\tau(y_\ell)=1$.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{loc:lattice}, with radius
$2D_M^{1/(2m)}\ell^{1/m}$, gives $0\ne z_\ell\in\llp_\ell$ with
\begin{align}
 |\rho z_\ell|&\le 2D_M^{1/(2m)}\ell^{1/m}
       \qquad(\rho:M\hookrightarrow\mathbb C),\notag\\
 (z_\ell)&=\llp_\ell\mathfrak b_\ell,\qquad
 \N\mathfrak b_\ell
 =\frac{|\N_{M/\Q}(z_\ell)|}{\ell}\le 2^m\sqrt{D_M}.
 \label{eq:disc-box}
\end{align}
The norm inequality follows by multiplying the first bound over the
$m$ embeddings. Each $\mathfrak b_\ell$ is an integral ideal and
its norm is smaller than every chosen rational prime and than $p$.
Thus none of these primes divides any of the residual ideal norms.

Define
\[
 y_\ell=
 \begin{cases}
 z_\ell,&f'=1,\\
 z_\ell/\tau(z_\ell),&f'=2 .
 \end{cases}
\]
In the second case $\tau\llp_\ell\ne\llp_\ell$, since an automorphism
fixing $\llp_\ell$ acts on the completion $M_{\llp_\ell}=\Q_\ell$
over $\Q_\ell$ and would be the identity. By \eqref{eq:disc-box},
all $y_\ell$ are $\qq$-units and, for any two chosen primes,
\[
 v_{\llp_\ell}(y_{\ell'})=
 \begin{cases}1,&\ell'=\ell,\\0,&\ell'\ne\ell.\end{cases}
\]
Also $\llp_\ell$ is the only ideal above $\ell$ at which $y_\ell$
has positive valuation. It follows that $\Q(y_\ell)=M$. Indeed,
if $F=\Q(y_\ell)$ were a proper subfield, the prime below
$\llp_\ell$ in $F$ would have an extension of local degree one at
$\llp_\ell$. The sum of local degrees is $[M:F]>1$, so there would
be a second extension, also giving a positive valuation on $y_\ell$.

For the height use integral coordinates $[z_\ell:1]$ or
$[z_\ell:\tau(z_\ell)]$, respectively. The finite contribution
in \eqref{eq:height-quotient} is nonpositive. At
each embedding both coordinates are bounded in modulus by the
first line of \eqref{eq:disc-box}. Consequently
\begin{align}
 m h(y_\ell)
 &\le \log x+\tfrac12\log D_M+m\log 2 \notag\\
 &=V_p+\log V_p+(b_0+\tfrac12)\log D_M+m\log 2\notag\\
 &\le R_{n,p}^*=R_n+o(R_n).
 \label{eq:disc-height}
\end{align}
Indeed $V_p\le\log\log n+1$ for large $n$ and
$b_0+\tfrac12<C_d$. Also $\log V_p=o(R_n)$ since $V_p\sim\log\log n$
and $R_n\ge\log\log n$. When $f'=2$, applying $\tau$ to the quotient
defining $y_\ell$ gives its inverse.
\end{proof}

\subsection{The local saving and the final sum}
We now insert \eqref{eq:disc-height} into the logarithmic estimate.
The parameter $R_n$ can be much larger than $\log\log p$, so we
use the value of $k$ in \eqref{eq:disc-parameters} directly.

\begin{proof}[Proof of Theorem~\ref{thm:disc}]
Let $\gamma=\alpha^T$ and put $u_0=|\mu(M)|$. Since $\mu(M)$ is
cyclic, $M$ contains a primitive $u_0$th root of unity, so
$\ph(u_0)\le m\le d$ and $u_0\ll_d1$. Choose $\chi$ and $j_\chi$
by Lemma~\ref{loc:extract} and set
$B=2^{j_\chi}u_0 n$. That construction works in each $M$, since the
positive lower bound for heights of elements of degree at most $d$
ensures that the extraction terminates. Its estimates are uniform
here. Indeed,
\[
 h(\chi)(1+\log B)
 =TH\,2^{-j_\chi}(1+j_\chi\log 2+\log u_0+\log n)
 \ll_d H\log n
\]
by $T\ll_d1$ and $j_\chi2^{-j_\chi}\le1$. In conjunction with
\eqref{compare} and \eqref{powers} this yields
\begin{equation}\label{eq:disc-first}
 a_{\pp}\le v_\qq(\chi^B-1),\qquad
 h(\chi)(1+\log B)\ll_d H\log n .
\end{equation}

The identity valuation matrix in Lemma~\ref{sum:aux} gives $k$
independent classes of $y_\ell$ modulo torsion and squares. The class of $\chi$ is nonzero,
so the exchange argument in the proof of Lemma~\ref{loc:exchange} supplies a list
$x_1=\chi,x_2,\ldots,x_k$ containing $k-1$ of the $y_\ell$.
It is multiplicatively independent and generates $M$, since $k\ge2$
eventually and each $y_\ell$ generates $M$. As in that section, the
additional class of a root of unity $x_0$ of maximal $2$-power order
is independent of the list in $M^\times/M^{\times2}$. For $f'=2$,
the residues of $x_0,\ldots,x_k$ have norms in the reduction of
$\mu(M)$, because $y_\ell\tau(y_\ell)=1$ and
$\chi\tau(\chi)\in\mu(M)$. The subgroup they generate therefore
has size at most $u_0(p+1)$. Thus in \eqref{yu} we may take
\[
 \delta=
 \begin{cases}
 1,& f'=1,\\
 \lfloor(p-1)/u_0\rfloor,& f'=2,
 \end{cases}
 \qquad \frac{U}{\delta}\asymp_d p .
\]

Apply \eqref{yu} with $M'=M$, $\qq'=\qq$ and exponent vector
$(B,0,\ldots,0)$. To identify the larger term of $\Omega$, recall
that $\log U=f'Y$ and $k/Y\to0$.
The two logarithms are
\begin{align*}
 \log\Omega_1
 &=Y+O_d(1)+k\log\left(\frac{k}{f'Y}\right)
   =Y+o(Y),\\
 \log\Omega_2&=k+\log(f'Y)=o(Y).
\end{align*}
The first estimate uses $t\log t\to0$ as $t=k/(f'Y)\to0$. Hence
the first term dominates. By \eqref{eq:disc-first}, the prefactor
in \eqref{yu} satisfies $D_{m,k,B}h(\chi)\ll_d(k+1)^4 H\log n$.
Since $R_{n,p}^*\ge1$ for large $n$, \eqref{eq:disc-height} gives
\[
 m^k\prod_{i=1}^k h(x_i)
 \le m h(\chi)(R_{n,p}^*)^{k-1}\le m h(\chi)(R_{n,p}^*)^k.
\]
Together these estimates yield
\[
 \frac{a_{\pp}}{pH}
 \ll_d (k+1)^4\log n
 \left(7\ee\frac{p-1}{p-2}\frac{k R_{n,p}^*}{f'Y}\right)^k .
\]
The expression in parentheses is at most
$7\ee\laa(1+o(1))=\ee^{-1}(1+o(1))$, by the choice of $k$.
The logarithm of the factor outside the power is $O_d(V_p)=o(k)$.
By Lemma~\ref{sum:selection}, $k\to\infty$, so the floor in
\eqref{eq:disc-parameters} gives
$k=(f'\laa+o(1))\log n/R_n$ using $Y\sim\log n$. It follows that
\[
 a_{\pp}\ll_d pH
 \exp\left((-f'\laa+o(1))\frac{\log n}{R_n}\right).
\]
All errors here are uniform under the stated restriction on $D_M$.

For the sum, replace $f'$ by its lower bound one and $p$ by its
upper bound $X$. Equation~\eqref{eq:count-candidates} gives
$O_d(X/n)$ candidates, and the sum of $\log\N\pp$ over each
rational prime is at most $d\log X$. Hence
\begin{align*}
 \frac{\wt_n(\mathcal S_+(X)\cup\mathcal S_-(X))}{\ph(n)H}
 &\ll_d \frac{X^2\log X}{n\ph(n)}
     \exp\left((-\laa+o(1))\frac{\log n}{R_n}\right)\\
 &=\frac{n\log X}{\ph(n)}
     \exp\left((2c-\laa+o(1))\frac{\log n}{R_n}\right).
\end{align*}
The logarithm of the prefactor is $O(\log\log n)=o(\log n/R_n)$.
Since $2c<\laa$, the last expression tends to zero. Adding
\eqref{eq:residual-ratio} completes the proof.
\end{proof}

Two special cases express the conclusion on the scale $L_n$.

\begin{cor}[Two ranges for the discriminant]\label{sum:disc-cases}
Fix $d\ge1$ and retain the notation of Theorem~\ref{thm:disc}.
For each fixed $A>0$, uniformly over $D_M\le(\log n)^A$ one has
\[
 \wt_n(p\le n\exp(c'L_n))=o(\ph(n)H)
 \qquad\left(0<c'<\frac{\laa}{2(1+C_d A)}\right).
\]
On any family satisfying $\log D_M=o(\log\log n)$ uniformly,
the estimate holds for every fixed $0<c'<\laa/2$.
\end{cor}
\begin{proof}
Both hypotheses give $\log D_M=o(\log n/\log\log n)$ uniformly,
so one can choose a common positive majorant $\eta(n)\to0$ for
$(\log D_M)\log\log n/\log n$ in each family. In the first case
$R_n\le(1+C_d A)\log\log n$. Fix $c$ strictly between
$c'(1+C_d A)$ and $\laa/2$. Then $c'L_n\le c\log n/R_n$.
In the second case $R_n/\log\log n\to1$ uniformly, so the same
comparison holds eventually for each $c$ strictly between $c'$ and
$\laa/2$. Apply Theorem~\ref{thm:disc} and use the monotonicity of
the mass in the cutoff.
\end{proof}

To treat arbitrary
discriminants, the next section constructs auxiliary numbers in
quadratic fields chosen independently of $M$ and bounds the set of
indices for which this construction may fail.

\section{An exceptional set common to all fields}\label{sec:common}

Fix an integer $d\ge1$ and a real number $\eta>1/2$. To prove
Theorem~\ref{thm:common}, we must choose the exceptional indices in
$[N,2N]$ before choosing the algebraic base. The positive sign in
\eqref{class} is already covered by Corollary~\ref{cor:rational}.
Our task is to obtain the same local estimate with parameter
$Z=(\log p)/d$ for the negative sign, uniformly over the fields
$M=\Q(\gamma)$ of Proposition~\ref{prop:reduction}.

For this sign, $M$ may have arbitrarily large discriminant, but
its completion at $\qq=\pp|_M$ is always the unramified quadratic
extension of $\Q_p$. We can therefore adjoin a quadratic field $F$
in which $p$ is inert without enlarging that completion. The first
use of a quadratic large sieve supplies many fields $F$ with enough
small split primes to construct auxiliary numbers of low height.
A second use bounds the number of primes $p$ that split in every
one of those fields. The divisibility $n\mid T(p+1)$ then transfers
the exceptional primes to indices. Only after this step will we
choose the auxiliary numbers for an individual base.

\subsection{Quadratic fields with many small split primes}

The range of the radicands must be wide enough for the second sieve
and narrow enough to keep the auxiliary heights small. Choose
$\nu$ and $\theta$, depending only on $\eta$, with
\[
 \max(1,1/\eta)<\nu<2,\qquad \nu/2<\theta<1.
\]
Such a choice exists because $1/\eta<2$.
For large $N$ define the parameters for this section by
\begin{equation}\label{sieve:parameters}
 \begin{gathered}
 X=\log N,\quad Z_0=X/d,\quad W=\log Z_0,\quad Y=2\laa Z_0,\\
 E_X=X/(\log X)^5,\qquad
 P=\left\lceil\max_{\substack{N\le j\le 2N\\j\in\Z}}X_d(j)\right\rceil .
 \end{gathered}
\end{equation}
By \eqref{eq:cut}, $\log P=X+O_d(X/W)$ and hence
$P=N^{1+o_d(1)}$. Let $\mathcal L$ consist of the primes $\ell$
in $[X^\nu,2X^\nu]$ and $\mathcal Q$ of the primes $q$ in
$[X^\theta,Y]$. Since $\theta<1<\nu$ and $Y\asymp_d X$,
the two sets are disjoint and contain only odd primes for large $N$.

Write $(r/s)$ for the Jacobi symbol at a positive odd denominator
$s$, including the value zero when $\gcd(r,s)>1$. For prime $s$
this is the Legendre symbol. The two applications of the quadratic
large sieve sum over opposite variables. We record both forms
before fixing the coefficients.

\begin{lemma}[The quadratic large sieve in both variables]\label{sieve:dual}
Let $R,S\ge2$ and $\eps>0$. A star restricts a sum to positive
odd squarefree integers. For arbitrary complex coefficients $c_r$,
one has
\begin{equation}\label{eq:hbcommon}
 \sum_{s\le S}^{*}\left|\sum_{r\le R}^{*}c_r
       \left(\frac{r}{s}\right)\right|^2
 \ll_{\eps}(RS)^\eps(R+S)\sum_{r\le R}^{*}|c_r|^2 .
\end{equation}
For arbitrary complex coefficients $b_s$ one also has
\[
 \sum_{r\le R}^{*}\left|\sum_{s\le S}^{*}b_s
       \left(\frac{r}{s}\right)\right|^2
 \ll_{\eps}(RS)^\eps(R+S)\sum_{s\le S}^{*}|b_s|^2 .
\]
\end{lemma}
\begin{proof}
Equation~\eqref{eq:hbcommon} is Heath-Brown's quadratic large sieve
\cite[Theorem~1]{HB}, with real endpoints replaced by their integer
parts. Let $A$ denote the matrix with entry $(r/s)$ in row $s$
and column $r$ of the restricted index sets. Write $\|\cdot\|_2$
for the Euclidean norm and $\langle\cdot,\cdot\rangle$ for the
Hermitian inner product. Since $A$ is real, its adjoint is its
transpose. For any vector $b=(b_s)$,
\[
 \|A^{\mathsf T} b\|_2
 =\sup_{\|c\|_2=1}|\langle b,Ac\rangle|
 \le \|b\|_2\sup_{\|c\|_2=1}\|Ac\|_2 .
\]
Squaring and applying \eqref{eq:hbcommon} gives the second bound.
\end{proof}

We first take the outer sum over candidate radicands. The two
choices of weights below control the number and the mean size of
the split primes at the same time.

\begin{lemma}[Split primes and their mean logarithm]\label{sieve:split}
For fixed $d,\eta,\nu,\theta$ as above and $N$ sufficiently large,
there is a set $\mathcal G\subseteq\mathcal L$ with
$|\mathcal G|\sim X^\nu/(\nu\log X)$ as $N\to\infty$. For each
$\ell\in\mathcal G$ let
\[
 \mathcal Q_\ell=\{q\in\mathcal Q:(\ell/q)=1\},\qquad
 t_\ell=|\mathcal Q_\ell|.
\]
Uniformly for these $\ell$ one has
\begin{align}
 t_\ell&=\frac{\laa Z_0}{W}
 \left(1+\frac{1-\log(2\laa)}{W}+O_{d,\eta}(W^{-2})\right),
 \label{eq:qcountcommon}\\
 \frac1{t_\ell}\sum_{q\in\mathcal Q_\ell}\log(q/2)
 &=W-A_0-\frac1W+O_{d,\eta}(W^{-2}).\label{eq:qmeancommon}
\end{align}
\end{lemma}

\begin{proof}
Use the second bound of Lemma~\ref{sieve:dual} with $R=2X^\nu$, $S=Y$, retaining
$r=\ell\in\mathcal L$ and taking coefficients supported on
$s=q\in\mathcal Q$. We use both $c_q=1$ and $c_q=\log(q/2)$.
The prime number theorem \cite[Corollaries~1.2--1.3]{JY} gives
$\sum_{q\in\mathcal Q}|c_q|^2\ll_d X\log X$ for either choice, since there are
$O_d(X/\log X)$ terms of absolute value $O_d(\log X)$.
Consequently
\[
 \sum_{\ell\in\mathcal L}
 \left|\sum_{q\in\mathcal Q}c_q\left(\frac{\ell}{q}\right)\right|^2
 \ll_{d,\eta,\eps}X^{\nu+1+\eps},
\]
where we applied \eqref{eq:hbcommon} with exponent $\eps/(2(\nu+1))$
and absorbed $\log X$ in $X^{\eps/2}$. Include $\ell\in\mathcal L$ in
$\mathcal G$ if the absolute values of both inner sums are at most
$E_X$. With $\eps=1/4$ we have
\[
 |\mathcal L\setminus\mathcal G|
 \ll_{d,\eta}X^{\nu+1+1/4}E_X^{-2}
 =X^{\nu-3/4}(\log X)^{10}\ll X^{\nu-1/2}.
\]
Since $|\mathcal L|\sim X^\nu/(\nu\log X)$ by the prime number
theorem, $|\mathcal G|\sim X^\nu/(\nu\log X)$ as well.

For $\ell\in\mathcal G$ and $q\in\mathcal Q$ one has $q\nmid2\ell$.
Hence the polynomial $t^2-\ell$ has distinct roots modulo $q$ exactly when
$(\ell/q)=1$. This identifies $\mathcal Q_\ell$ with the primes
in $\mathcal Q$ splitting in $\Q(\sqrt\ell)$. For each choice of weights,
the splitting indicator gives
\[
 \sum_{q\in\mathcal Q_\ell}c_q
 =\frac12\sum_{q\in\mathcal Q}c_q+
   \frac12\sum_{q\in\mathcal Q}c_q\left(\frac{\ell}{q}\right)
 =\frac12\sum_{q\in\mathcal Q}c_q+O(E_X).
\]
For the two sums over all primes up to $Y$, the classical
prime number theorem with remainder, as in the proof of
Lemma~\ref{lem:primes} for $\Q$, gives
\[
 \sum_{\substack{q\le Y\\q\ \mathrm{prime}}}1=\Li(Y)+O\big(Y/(\log Y)^5\big),\qquad
 \sum_{\substack{q\le Y\\q\ \mathrm{prime}}}\log q=Y+O\big(Y/(\log Y)^5\big).
\]
For the weighted sum, this follows by partial summation from the
first estimate with remainder $O(Y/(\log Y)^6)$, since the contribution
of the logarithmic integral is $\int_2^Y(\log t)\,dt/\log t=Y-2$.
The terms with $q<X^\theta$ cost $O(X^\theta\log X)=o(E_X)$.
It follows uniformly over $\mathcal G$ that
\begin{align}
 t_\ell&=\tfrac12\Li(Y)+O_{d,\eta}(E_X),\label{eq:countsplit}\\
 \sum_{q\in\mathcal Q_\ell}\log(q/2)
 &=\tfrac12Y-(\log 2)t_\ell+O_{d,\eta}(E_X).\label{eq:weightsplit}
\end{align}

We need the first correction both to the count and to the mean
logarithm. Write $V_Y=\log Y=W+\log(2\laa)$. Repeated integration by
parts in $\Li(Y)=\int_2^Y dt/\log t$ yields
\[
 \Li(Y)=\frac{Y}{V_Y}
 \left(1+\frac1{V_Y}+\frac{2}{V_Y^2}+O(V_Y^{-3})\right).
\]
Indeed, after three integrations the remaining integral is a constant
times $\int_2^Y dt/(\log t)^4=O(Y/V_Y^4)$, as follows by splitting
at $\sqrt Y$. Inserting the expansion in \eqref{eq:countsplit} and
using $E_X=O_d(Y/V_Y^5)$ gives
\[
 t_\ell=\frac{\laa Z_0}{W}
 \left(1-\frac{\log(2\laa)}{W}+O(W^{-2})\right)
 \left(1+\frac1W+O_{d,\eta}(W^{-2})\right),
\]
which proves \eqref{eq:qcountcommon}. To compute the mean, use
$(1+u+2u^2+O(u^3))^{-1}=1-u-u^2+O(u^3)$ with $u=1/V_Y$.
Since $E_X/t_\ell\ll_{d,\eta}V_Y^{-4}$, \eqref{eq:weightsplit} gives
\begin{align*}
 \frac1{t_\ell}\sum_{q\in\mathcal Q_\ell}\log(q/2)
 &=\frac{Y}{2t_\ell}-\log 2+O_{d,\eta}(V_Y^{-4})\\
 &=V_Y-1-\frac1{V_Y}-\log 2+O_{d,\eta}(V_Y^{-2}).
\end{align*}
Now $V_Y=W+\log(2\laa)$ and $\log(2\laa)-\log 2=\log\laa$.
This proves \eqref{eq:qmeancommon}.
\end{proof}

The factor two in $Y$ compensates for the density of split primes.
It disappears from the mean because the height bound in
Lemma~\ref{sieve:candidates} uses $q/2$.

\subsection{The exceptional primes and indices}

We next exclude the primes that split in all the selected fields.
The bound $T\le T_d$ following \eqref{eq:torsion-power} permits us
to make this exclusion independently of the base.

\begin{lemma}[A common set of indices]\label{sieve:indices}
Take the parameters of \eqref{sieve:parameters} and any set
$\mathcal G$ supplied by Lemma~\ref{sieve:split}. For all sufficiently
large $N$ there exists a set $\mathcal E_N\subseteq[N,2N]\cap\Z$
with $|\mathcal E_N|\ll_{d,\eta}N^\eta$ having the following property.
If $n\in[N,2N]\cap\Z$ lies outside $\mathcal E_N$ and a prime
$p\le X_d(n)$ satisfies $n\mid t(p+1)$ for some integer
$1\le t\le T_d$, then $p\ge N/T_d-1$ and $(\ell/p)=-1$ for some
$\ell\in\mathcal G$.
\end{lemma}

\begin{proof}
Let $\mathcal X_P$ be the set of primes $2X^\nu<p\le P$ such that
$(\ell/p)=1$ for every $\ell\in\mathcal G$. Throughout this range
$p\nmid2\ell$, so outside $\mathcal X_P$ at least one symbol is $-1$.
Write $s_0=|\mathcal G|$.

To count $\mathcal X_P$, put
\[
 j=\left\lfloor\frac{\log P}{\log(2X^\nu)}\right\rfloor,\qquad
 \mathcal B=\left\{\prod_{\ell\in I}\ell:
                I\subseteq\mathcal G,\ |I|=j\right\}.
\]
All members of $\mathcal B$ are odd squarefree integers at most
$(2X^\nu)^j\le P$. By unique factorization
$|\mathcal B|=\binom{s_0}{j}$. We have $j\sim X/(\nu\log X)$ and
$s_0/j\sim X^{\nu-1}$, so $j<s_0$ for large $N$. In particular,
\[
 \binom{s_0}{j}=\prod_{i=0}^{j-1}\frac{s_0-i}{j-i}
 \ge(s_0/j)^j,\qquad
 j\log(s_0/j)=(1-1/\nu+o(1))\log P .
\]
For $p\in\mathcal X_P$, multiplicativity gives $(r/p)=1$ for every
$r\in\mathcal B$. Apply \eqref{eq:hbcommon} with $R=S=P$ and
$c_r=\mathbf 1_{\mathcal B}(r)$, the indicator of $\mathcal B$. Retaining the terms indexed by
$\mathcal X_P$ in the outer sum gives
\[
 |\mathcal X_P|\,|\mathcal B|^2
 \le \sum_{s\le P}^{*}\left|\sum_{r\in\mathcal B}
                \left(\frac{r}{s}\right)\right|^2
 \ll_{\eps} P^{1+2\eps}|\mathcal B|.
\]
Dividing by $|\mathcal B|^2$ proves
$|\mathcal X_P|\ll_{\eps}P^{1/\nu+2\eps+o(1)}$.

Since $n\mid t(p+1)$ implies $p\ge N/T_d-1>2X^\nu$ for large $N$,
define
\[
 \mathcal E_N=
 \bigcup_{p\in\mathcal X_P}\ \bigcup_{t=1}^{T_d}
 \{n\in[N,2N]\cap\Z:n\mid t(p+1)\}.
\]
The union over $t$ ensures that this set is independent of $\alpha$.

For an integer $u\ge1$ let $d_2(u)$ denote its number of positive
divisors. For positive integers $u,v$ we use
\begin{equation}\label{eq:divisorcommon}
 d_2(uv)\le d_2(u)d_2(v),\qquad d_2(u)\ll_{\xi}u^\xi
 \quad(\xi>0).
\end{equation}
The first bound follows prime by prime from $i+j+1\le(i+1)(j+1)$.
For the second, $i+1\le 2^i\le q^{\xi i}$ at every prime
$q\ge2^{1/\xi}$. At each of the finitely many smaller primes the
supremum of $(i+1)q^{-\xi i}$ over integers $i\ge0$ is finite.
Multiplication gives the bound. It follows that
\[
 |\mathcal E_N|
 \le\sum_{p\in\mathcal X_P}d_2(p+1)\sum_{t=1}^{T_d}d_2(t)
 \ll_{d,\eta,\eps,\xi}P^{1/\nu+2\eps+\xi+o(1)} .
\]
Choose $\eps,\xi>0$ so that $1/\nu+2\eps+\xi<\eta$.
Since $P=N^{1+o_d(1)}$, we obtain
$|\mathcal E_N|\ll_{d,\eta} N^\eta$.
For an index outside this union every prime in the statement is in
the range $(2X^\nu,P]$ and outside $\mathcal X_P$. Thus $(\ell/p)=-1$ for some
$\ell\in\mathcal G$, so the polynomial $t^2-\ell$ is irreducible
modulo $p$. As $p\nmid 2\ell$, this means that $p$ is inert in
$\Q(\sqrt\ell)$.
\end{proof}

\subsection{Independent auxiliary numbers}

The candidate list must survive two changes. Some square classes
can become trivial in a larger field, and the prescribed base must
occupy one place in the final list. We reserve
$\lfloor\log d/\log 2\rfloor+1$ extra entries for the first change
and prove a height estimate valid after any admissible deletion.

\begin{lemma}[Independent elements of a quadratic field]\label{sieve:candidates}
For sufficiently large $N$, let $n$ be an integer in $[N,2N]$ and
$p$ a prime in
$[N/T_d-1,X_d(n)]$. Suppose $\ell\in\mathcal G$ from
Lemma~\ref{sieve:split} satisfies $(\ell/p)=-1$. Set $F=\Q(\sqrt\ell)$,
let $\iota$ be its nonidentity automorphism and put
\[
 Z=\frac{\log p}{d},\quad
 k=\left\lfloor\frac{\laa Z}{\log Z}\right\rfloor,\quad
 r_d=\left\lfloor\frac{\log d}{\log 2}\right\rfloor,\quad
 K_*=k+r_d+1.
\]
One can choose a subset $\mathcal Q_\ell^{*}\subseteq\mathcal Q_\ell$ of size
$K_*$ and elements $y_q\in F^\times$ for $q\in\mathcal Q_\ell^{*}$ with the
following properties. Each $y_q$ generates $F$ over $\Q$, is a unit at the
prime above $p$, and satisfies $y_q\iota(y_q)=1$. The classes of
these elements are independent in $F^\times/F^{\times2}$.
Every subset $\mathcal Q_\ell^{\rm ret}\subseteq\mathcal Q_\ell^{*}$ of size $k-1$ satisfies
\begin{equation}\label{eq:commonmean}
 \frac1{k-1}\sum_{q\in\mathcal Q_\ell^{\rm ret}}h(y_q)
 \le W-A_0-\frac1W+o_{d,\eta}(1/W)
 \le\log Z-A_0+o_{d,\eta}(1/\log Z).
\end{equation}
All errors are uniform over the indicated choices.
\end{lemma}

\begin{proof}
Since $N/T_d-1\le p\le X_d(n)$ and $z_d(n)=Z_0+O_d(1)$,
\eqref{eq:cut} gives
\[
 Z_0-O_d(1)\le Z\le
 Z_0\left(1+\frac{\laa}{2dW}+O_d(W^{-2})\right).
\]
In particular $\log Z\ge W-O_d(1/Z_0)$, and hence
\[
 k\le\frac{\laa Z_0}{W}
        \left(1+\frac{\laa}{2dW}+O_d(W^{-2})\right).
\]
Comparing with \eqref{eq:qcountcommon}, we find
\[
 t_\ell-k\ge\frac{\laa Z_0}{W^2}
 \left(1-\log(2\laa)-\frac{\laa}{2d}+O_{d,\eta}(W^{-1})\right).
\]
The constant in parentheses is positive since $2\laa<1$ and
$\laa/(2d)<1$. Thus $t_\ell-k\to\infty$ uniformly, and we may
take $\mathcal Q_\ell^{*}$ to consist of the smallest $K_*$ primes of $\mathcal Q_\ell$.

For each $q\in\mathcal Q_\ell^{*}$, select an integer $u_q$ with
$|u_q|\le q/2$ and $u_q^2\equiv\ell\pmod q$. Put
\[
 z_q=u_q+\sqrt\ell,\qquad y_q=z_q/\iota(z_q),\qquad
 D_q=|\N_{F/\Q}(z_q)|=|u_q^2-\ell|.
\]
Here $D_q>0$ since $\ell$ is prime. Also $q\mid D_q$ and
\[
 D_q\le q^2/4+2X^\nu<q^2,
\]
because $q\ge X^\theta$ and $\nu<2\theta$. Thus $q$ divides $D_q$
exactly once. Both primes above $q$ have residue degree one,
so exactly one, denoted $\llp_q$, divides $(z_q)$ and it does so
with exponent one. Conjugation interchanges the two primes, giving
\[
 v_{\llp_q}(y_q)=1,\qquad v_{\iota(\llp_q)}(y_q)=-1,\qquad
 y_q\iota(y_q)=1.
\]
The unequal valuations also show that $y_q\notin\Q$, hence
$\Q(y_q)=F$. If $q'<q$ is another chosen prime, then
$D_{q'}=q'h'$ with $1\le h'<q'$. Consequently $q\nmid D_{q'}$
and $v_{\llp_q}(y_{q'})=0$. In a relation
$\prod_q y_q^{b_q}\in F^{\times2}$, reduce the exponents modulo two.
If any exponent remains nonzero, the largest such $q$ gives valuation
one at $\llp_q$, a contradiction. This proves independence in
$F^\times/F^{\times2}$. Finally $p\ge N/T_d-1>Y^2>D_q$ for large $N$,
so every candidate is a unit at the prime of $F$ above $p$.

We now bound the heights uniformly over all retained subsets.
The coordinates $[z_q:\iota(z_q)]$ are integral, so their finite
contribution in \eqref{eq:height-quotient} is nonpositive. At both real embeddings their
largest absolute value is at most $q/2+\sqrt\ell$. Hence
\[
 h(y_q)\le\log(q/2+\sqrt\ell)
 \le\log(q/2)+\frac{2\sqrt\ell}{q}
 \le\log(q/2)+O(X^{\nu/2-\theta}).
\]
The last error is $o(1/W)$ since $\theta>\nu/2$. Let $\mathcal Q_\ell^{\rm ret}$ be any $k-1$ of the $K_*$
chosen primes. Since $\log(q/2)$ is positive and increasing on
$\mathcal Q_\ell$, we have
\[
 \frac1{k-1}\sum_{q\in\mathcal Q_\ell^{\rm ret}}\log(q/2)
 \le\frac{K_*}{k-1}\frac1{t_\ell}
                 \sum_{q\in\mathcal Q_\ell}\log(q/2).
\]
Indeed the mean over the $K_*$ smallest primes is at most the full
mean, and deletion only decreases the sum. The factor $K_* /(k-1)$
equals $1+O_d(1/k)$ and $W/k\ll_d W^2/Z_0=o(1/W)$.
Using \eqref{eq:qmeancommon} and $\log Z=W+O_d(1/W)$, we obtain
\[
 \frac1{k-1}\sum_{q\in\mathcal Q_\ell^{\rm ret}}h(y_q)
 \le W-A_0-\frac1W+
 O_{d,\eta}\!\left(W^{-2}+\frac{W}{k}+X^{\nu/2-\theta}\right).
\]
The error is $o(1/W)$, and $W-\log Z\le O_d(1/Z_0)=o(1/W)$.
These bounds give both inequalities of \eqref{eq:commonmean}.
\end{proof}

\subsection{Passage to the compositum}

We now work with an ideal in the negative case of
Proposition~\ref{prop:reduction}. We control square classes in the
compositum first, since the field generated by the selected inputs
is known only after the selection. The following lemma also keeps
track of the prime and the residue degree throughout this change
of fields.

\begin{lemma}[Local estimate in the negative case]\label{sieve:local}
Let $\alpha$ be admissible of degree $d$ and $\pp\in\pcal_n$ an ideal
in the negative case of Proposition~\ref{prop:reduction}, with
$p\le X_d(n)$, $N\le n\le2N$ and $N$ sufficiently large. Assume
$(\ell/p)=-1$ for some $\ell\in\mathcal G$ of
Lemma~\ref{sieve:split}. Then, uniformly in the base and the ideal,
\begin{equation}\label{eq:commontarget}
 a_{\pp}\ll_{d,\eta}pH\exp\big(-\mathcal D((\log p)/d)\big).
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{class} we have $n\mid T(p+1)$ with $T\le T_d$, so
$p\ge N/T_d-1$. Use Lemma~\ref{sieve:candidates} with the given
$p,\ell$ and retain its notation $F,\iota,Z,k,r_d,K_*,\mathcal Q_\ell^{*}$
and $y_q$. Write $M=\Q(\gamma)$, $\gamma=\alpha^T$,
$\qq=\pp|_M$ and $L=MF$.

\smallskip
\noindent\emph{Step 1. The local fields and the prescribed input.}
Choose a prime $\mathfrak P$ of $L$ above $\qq$ and let
$\mathfrak f=\mathfrak P|_F$. Under the embedding in an algebraic
closure of $\Q_p$ determined by $\mathfrak P$, both $M_\qq$ and
$F_{\mathfrak f}$ are unramified quadratic extensions of $\Q_p$.
The first assertion follows from Proposition~\ref{prop:reduction}
and the second from inertness. Uniqueness of the unramified extension
of a prescribed degree inside that closure gives
\[
 L_{\mathfrak P}=M_\qq F_{\mathfrak f}=M_\qq=F_{\mathfrak f}.
\]
The arithmetic Frobenius of this field restricts to the involution
$\tau$ of $M$ sending $\gamma$ to $\gamma^{-1}$, and to $\iota$ on
$F$. It therefore preserves $L$ and defines an involution $\rho$ of $L$
fixing $\mathfrak P$. In detail, the restriction to $M_\qq$
equals the continuous extension of $\tau$, since both act on residues
by $p$th powering and $M_\qq/\Q_p$ is unramified. The same argument
applies to $\iota$ at $\mathfrak f$. These restrictions agree on
the intersection because they come from one local automorphism.

Write $u_0=|\mu(L)|$, where $\mu(L)$ is the group of roots of unity
in $L$. Since $\ph(u_0)\le[L:\Q]\le 2d$, we have $u_0\ll_d1$.
Choose the largest integer $j_\chi\ge0$ for which
\[
 \gamma=\zeta\chi^{2^{j_\chi}},\qquad \zeta\in\mu(L),\quad\chi\in L^\times.
\]
The choice $j_\chi=0$ is available, and $h(\chi)=2^{-j_\chi}TH$ is bounded
below by \eqref{eq:height-floor} applied in degree at most $2d$. Thus a largest $j_\chi$ exists for each base. Maximality implies
$\chi\notin\mu(L)L^{\times2}$, since representing $\chi$ as a root of
unity times a square would allow $j_\chi+1$. The equality for $\gamma$
shows that $\chi$ is a $\mathfrak P$-unit. Applying $\rho$ and using
$\gamma\rho(\gamma)=1$, we obtain
\[
 \big(\chi\rho(\chi)\big)^{2^{j_\chi}}
       =\big(\zeta\rho(\zeta)\big)^{-1}\in\mu(L),\qquad
 \chi\rho(\chi)\in\mu(L).
\]

\smallskip
\noindent\emph{Step 2. Independence in the generated field.}
Consider the two natural maps
\[
 F^\times/F^{\times2}
 \longrightarrow L^\times/L^{\times2}
 \longrightarrow L^\times/(\mu(L)L^{\times2}).
\]
The kernel of the first map has dimension at most
$r_d$ over $\F_2$. Indeed, $r$ independent classes in the kernel
would yield a subextension of $L/F$ of degree $2^r$ on adjoining
their square roots, by Lemma~\ref{loc:multiquad}. As $[L:F]\le d$, this forces $r\le r_d$.
The kernel of the second map is the image of the cyclic group
$\mu(L)$, so its dimension over $\F_2$ is at most one. Since Lemma~\ref{sieve:candidates} gives independence over
$F$, the $K_*$ candidates thus span
a space of dimension at least $K_*-r_d-1=k$ in
$L^\times/(\mu(L)L^{\times2})$.

Choose $k$ independent candidate classes. If the class of $\chi$
belongs to their span, its expansion has a coefficient equal to one
because the class is nonzero. Remove the corresponding candidate.
The remaining span then excludes the class of $\chi$ by uniqueness of
the expansion. If the class was outside the span, remove any candidate.
This gives $x_1=\chi$ and $k-1$ elements $x_2,\ldots,x_k$ among the
$y_q$, indexed by a set $\mathcal Q_\ell^{\rm ret}\subseteq\mathcal Q_\ell^{*}$ and independent together in $L^\times/(\mu(L)L^{\times2})$.

Put
\[
 M'=\Q(x_1,\ldots,x_k)=\Q(\chi,F),\qquad
 m'=[M':\Q]\le2d,\qquad \qq'=\mathfrak P|_{M'} .
\]
Here $k\ge10$ for large $N$, and a single retained $y_q$ generates
$F$. The inclusions $F\subseteq M'\subseteq L$ imply
$M'_{\qq'}=L_{\mathfrak P}$, so $\qq'$ is unramified and
$U=\N\qq'=p^2$. Any relation modulo torsion and squares in $M'$
would also hold in $L$. Thus the classes remain independent in
$(M')^\times/(\mu(M')(M')^{\times2})$. They are multiplicatively
independent as well. In a nontrivial integral relation, dividing
the exponents by their greatest common power of two would give a
product that is torsion, with at least one odd exponent. This would
contradict the independence of the classes.

Take $x_0\in\mu(M')$ of maximal $2$-power order. A square root in
$M'$ would be a root of unity of twice that order. Hence $x_0$
is a nonsquare in $M'$. In a square relation among $x_0,\ldots,x_k$,
projection modulo torsion and squares forces all exponents on
$x_1,\ldots,x_k$ to be even, and then the exponent on $x_0$ must
also be even. Thus $J_{\rm sq}=2^{k+1}$ in the notation of Section~\ref{sec:log}.

\smallskip
\noindent\emph{Step 3. The residue index.}
Let $G_{\qq'}$ be the subgroup of $\F_{p^2}^\times$ generated by the
reductions $\bar x_i$ for $0\le i\le k$. For each $i$ the norm
$\mathcal N:\F_{p^2}^\times\to\F_p^\times$ satisfies
\[
 \mathcal N(\bar x_i)=\bar x_i^{p+1}
     =\overline{x_i\rho(x_i)}\in\overline{\mu(L)}.
\]
For $i=0$ the product is torsion, for $i=1$ this was proved above,
and for $i\ge2$ the product equals one. All these computations take
place in $L_{\mathfrak P}$, so they hold even if $\rho$ acts outside
$M'$. The norm kernel has order $p+1$. Thus
\[
 |G_{\qq'}|=|G_{\qq'}\cap\ker\mathcal N|\,|\mathcal N(G_{\qq'})|\le(p+1)u_0,\qquad
 [\F_{p^2}^\times:G_{\qq'}]\ge\frac{p-1}{u_0}.
\]
We can therefore use $\delta=\lfloor(p-1)/u_0\rfloor$ in \eqref{yu}.
As $u_0\ll_d1$, we have $\delta\asymp_d p$ and $U/\delta\asymp_d p$.

\smallskip
\noindent\emph{Step 4. The valuation.}
Put $B=u_0 2^{j_\chi} n$. Since $\gamma^n$ is a local unit and
$\zeta^{u_0}=1$, formula \eqref{compare} gives
\begin{align*}
 a_{\pp}
 &\le v_\qq(\gamma^n-1)
   =v_{\mathfrak P}(\gamma^n-1)\\
 &\le v_{\mathfrak P}(\gamma^{u_0 n}-1)
   =v_{\mathfrak P}(\chi^B-1)=v_{\qq'}(\chi^B-1).
\end{align*}
The change of valuations uses equality of the completions. The middle
inequality follows by factoring the difference of $u_0$th powers.
For the first input of Lemma~\ref{lem:local},
\[
 h(\chi)(1+\log B)
 =2^{-j_\chi}TH(1+\log u_0+j_\chi\log 2+\log n)
 \ll_d H\log n,
\]
since $j_\chi\,2^{-j_\chi}\le1$ and $T,u_0\ll_d1$. For the auxiliary inputs, $U=p^2$ and $m'\le2d$ give
\begin{align*}
 \frac{m'Z}{\log U}\frac{1}{k-1}\sum_{i=2}^k h(x_i)
 &=\frac{m'}{2d}\frac{1}{k-1}\sum_{q\in\mathcal Q_\ell^{\rm ret}} h(y_q)\\
 &\le\log Z-A_0+o_{d,\eta}(1/\log Z)
\end{align*}
by the uniform estimate \eqref{eq:commonmean}. This is \eqref{eq:mean}. We also have
$\log p\sim\log n$ and $Z=(\log p)/d$. Applying Lemma~\ref{lem:local}
to $(B,0,\ldots,0)$ now proves \eqref{eq:commontarget}.
\end{proof}

\subsection{Summation outside the common exceptional set}

The construction of $\mathcal E_N$ used only the radicands,
the integer bound $T_d$ and the interval of indices. We can therefore
use a different auxiliary field at each prime while keeping a single
exceptional set for the theorem.

\begin{proof}[Proof of Theorem~\ref{thm:common}]
Fix $\mathcal G$ as in Lemma~\ref{sieve:split} and $\mathcal E_N$ as
in Lemma~\ref{sieve:indices}. Let $n$ be any integer of $[N,2N]$
outside $\mathcal E_N$, and choose any admissible $\alpha$ of degree
$d$. Remove the ideals of total weight $O_d(n^{1/2+o_d(1)}H)$ in
Proposition~\ref{prop:reduction}. All remaining ideals satisfy
\eqref{class} with the same $T$ for the chosen base.

Consider one of these ideals with $p\le X_d(n)$. By \eqref{class},
$p\ge N/T_d-1$, so $\log p\sim\log n$ uniformly. For the negative
sign we have $n\mid T(p+1)$. Lemma~\ref{sieve:indices} gives a
radicand $\ell\in\mathcal G$ with $(\ell/p)=-1$, and
Lemma~\ref{sieve:local} proves \eqref{eq:commontarget}. For the
positive sign, $m=[M:\Q]\le d$ and $\mathcal D$ is eventually
increasing by the derivative calculation in Lemma~\ref{lem:sum}.
Thus Corollary~\ref{cor:rational} gives
\[
 a_{\pp}\ll_d pH\exp\big(-\mathcal D((\log p)/m)\big)
 \le pH\exp\big(-\mathcal D((\log p)/d)\big).
\]
Apply Lemma~\ref{lem:sum} with $b=d$ to the union of these two
classes and add back the removed weight. For $z=z_d(n)$ this yields
\[
 \frac{\wt_n(p\le X_d(n))}{\ph(n)H}
 \ll_{d,\eta}
 \frac{n^{1/2+o_d(1)}}{\ph(n)}+
 \exp\!\left(-\frac{\kappa_d z}{(\log z)^3}\right).
\]
The first term tends to zero since $\ph(n)=n^{1-o(1)}$, and the
second does so since $z\ge Z_0\to\infty$. Both bounds are independent
of $\alpha$ and uniform over the remaining indices. Taking the
supremum over $\alpha$ and using
$|\mathcal E_N|\ll_{d,\eta}N^\eta$ proves the theorem.
\end{proof}

\section{A mean bound for the underlying primes}\label{sec:average}

Theorem~\ref{thm:common} chooses a single set of exceptional indices
for all admissible bases of a given degree. We now fix an admissible
$\alpha$ of degree $d$ and let its order vary with the prime ideal.
Each ideal then occurs at most once in the sum over orders in
Theorem~\ref{thm:mean}. For each integer $Y\ge2$, on the interval $Y<p\le2Y$ we bound the
sum of $\log\N\pp$ over the ideals at which the valuation exceeds
a prescribed threshold, with constants depending only on $d$.

We start from Lemma~\ref{lift} and adapt the interpolation
determinant of \cite[Section~5, especially Remark~5.4]{Jaswal}.
For a given Frobenius conjugate $\beta$ of $\alpha$, we use
$\alpha^x\beta$ in the rows indexed by negative integers $x$ and
$\alpha^x$ in the other rows. Translation by $p$ pairs the rows at
$x-p$ and $x$ for $0\le x<p$. The lifted congruence makes their
specializations agree to high order, regardless of the residue degree.
The same minor works at all selected primes with this conjugate.

\subsection{Two bounds for an individual valuation}
To pass from a counting estimate to a bound for the mass we will
integrate over the possible sizes of the valuation. We first determine
where this integral can stop, both with and without an upper bound on
the order.

Set $\mathcal I=\bigcup_{n\ge2}\pcal_n$. For $\pp\in\mathcal I$ the
order $n_{\pp}$ of $\alpha$ in the residue field is unique. Put
\[
 \rho_{\pp}=\frac{a_{\pp}}H
   =\frac{v_{\pp}(\alpha^{n_{\pp}}-1)}H.
\]
An order bound is useful for one of the two estimates in
Theorem~\ref{thm:mean}. The following identity shows exactly how
it restricts the sum over ideals.

\begin{lemma}[Summation by order]\label{det:switch}
For real $N,y\ge2$ one has
\begin{equation}\label{eq:mean-index-switch}
 \sum_{2\le n\le N}\wt_n(p\le y)
  =\frac{H}{d}
   \sum_{\substack{\pp\in\mathcal I,\ p\le y\\n_{\pp}\le N}}
      \rho_{\pp}\log\N\pp .
\end{equation}
The identity remains true on dropping $n\le N$ on the left and
$n_{\pp}\le N$ on the right.
\end{lemma}
\begin{proof}
Expand each summand on the left using \eqref{eq:intro-weight}.
An ideal in $\mathcal I$ over $p\le y$ contributes precisely at
$n=n_{\pp}$, with contribution $H\rho_{\pp}\log\N\pp/d$.
It is counted if and only if $n_{\pp}\le N$. This proves the
identity without duplication. For fixed $y$ there are at most $d$
ideals above each of the finitely many primes $p\le y$. Thus the
right side stabilizes as $N$ increases, proving the unrestricted
identity as well.
\end{proof}

We now bound the individual summands in Lemma~\ref{det:switch}.
Let $E$ be the normal closure of $K$ and put $d_E=[E:\Q]\le d!$.
Choose a prime $w=w(\pp)$ of $E$ above each $\pp\in\mathcal I$.
In the decomposition group at $w$ choose a lift $\sigma_w$ of
the $p$th power map on the residue field and set
$\beta_{\pp}=\sigma_w(\alpha)$. There are at most $d$ possible
values of $\beta_{\pp}$, and different ideals $\pp$ give different
$w$ by contraction to $K$. Both $\alpha$ and $\beta_{\pp}$ are
units at $w$.

\begin{lemma}[Bounds in terms of the prime and the order]\label{det:depth}
Every $\pp\in\mathcal I$ satisfies
\begin{equation}\label{eq:depth-p}
 \rho_{\pp}\log p\le d_E\big(p+1+(\log2)/H\big)\ll_d p .
\end{equation}
If $2\le n_{\pp}\le N$ and $N$ is sufficiently large in terms of $d$,
then also
\begin{equation}\label{eq:depth-n}
 \rho_{\pp}\le
 \frac{dN}{\log(N+1)}+\frac{d\log2}{H\log 3}
 \le \frac{3dN}{\log N}.
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lift}, including its ramified case,
\begin{equation}\label{eq:twist-lift}
 v_w(\beta_{\pp}-\alpha^p)
      \ge e(w/\pp)a_{\pp}\ge a_{\pp}.
\end{equation}
The difference is nonzero because
$h(\beta_{\pp})=H$ and $h(\alpha^p)=pH>H$. Since
$\log\N w\ge\log p$, the height bound \eqref{eq:height} gives
\[
 a_{\pp}\log p
 \le v_w(\beta_{\pp}-\alpha^p)\log\N w
 \le d_E\big((p+1)H+\log2\big).
\]
Division by $H$ gives \eqref{eq:depth-p}, since $d_E\le d!$
and $H^{-1}\ll_d1$ by \eqref{eq:height-floor}.

For the second bound apply \eqref{eq:height} in $K$ to
$\alpha^{n_{\pp}}-1$. As $n_{\pp}\mid \N\pp-1$,
\[
 a_{\pp}\log(n_{\pp}+1)
 \le a_{\pp}\log\N\pp
 \le d\big(n_{\pp}H+\log 2\big).
\]
The function $x/\log(x+1)$ increases for $x>0$, since
$\log(1+x)=\int_0^x(1+t)^{-1}\,dt>x/(1+x)$. Thus
\[
 \rho_{\pp}
 \le\frac{dn_{\pp}}{\log(n_{\pp}+1)}
       +\frac{d\log2}{H\log(n_{\pp}+1)}
 \le\frac{dN}{\log(N+1)}+\frac{d\log2}{H\log3}.
\]
The last summand is bounded in terms of $d$ by
\eqref{eq:height-floor}. For all sufficiently large $N$ it is at
most $2dN/\log N$, giving \eqref{eq:depth-n}.
\end{proof}

\subsection{A determinant for a fixed conjugate}
Lemma~\ref{det:depth} bounds each $\rho_{\pp}$ separately. To bound
the number of large values, group the ideals by $\beta_{\pp}$.
Within one group the integer $S$ below prescribes a common lower
bound for $a_{\pp}$. A second parameter $B_1$ will balance the two
main contributions to the height.

\begin{lemma}[A simultaneous interpolation minor]\label{det:minor}
Let $\beta$ be a conjugate of $\alpha$. Let $Y,S,B_1$ be positive
integers with $2\le B_1\le Y/8$, and put
\[
 B_2=\left\lceil\frac{2S(2Y-B_1+1)}{B_1}\right\rceil,
 \qquad R=B_1B_2.
\]
There is a nonzero $\delta_\beta\in E$ with
\begin{equation}\label{eq:twist-height}
 h(\delta_\beta)\le R\big(\log R+(4Y+1)B_1H+B_2\log(4Y)\big)
\end{equation}
such that $v_{w(\pp)}(\delta_\beta)\ge YS^2/4$ for every
$\pp\in\mathcal I$ satisfying $Y<p\le2Y$, $\beta_{\pp}=\beta$
and $a_{\pp}\ge S$.
\end{lemma}

\begin{proof}
\emph{Step 1. Choice of the matrix.}
We use $B_1$ powers in the first variable and $B_2$ in the second.
The definition of $B_2$ gives
\begin{align}
 {B_1}({B_2}-1)&<2S(2Y-{B_1}+1)\le R,\label{eq:det-rank-size}\\
 R&\le 2S(2Y-{B_1}+1)+{B_1}-1\le 4SY,\qquad
 0\le4SY-R<2S{B_1}. \label{eq:det-rows}
\end{align}
Indeed $R$ is the least multiple of $B_1$ at least
$2S(2Y-B_1+1)$, so the excess is an integer in $[0,B_1-1]$.
In particular $4SY-R$ lies between $(2S-1)(B_1-1)$ and
$2S(B_1-1)$.
The strict inequality in \eqref{eq:det-rank-size} will prove
independence of the columns. The last inequality in
\eqref{eq:det-rows} limits the number of rows lost in taking a
square minor.

For integers $-2Y\le x<2Y$ set $b_x=\beta$ if $x<0$ and $b_x=1$
if $x\ge0$. For nonnegative integers $j,k$ let
$c_{j,k}(x)$ be the coefficient of $Z^j$ in $(x+Z)^k$, so that
\[
 c_{j,k}(x)=
 \begin{cases}
 \binom{k}{j}x^{k-j},&j\le k,\\
 0,&j>k .
 \end{cases}
\]
Here $x^0=1$ also for $x=0$. Define a $4SY$ by $R$ matrix
$\mathsf A$ over $E$ by
\begin{equation}\label{eq:det-entries}
 \mathsf A_{(x,j),(i,k)}
  =(\alpha^x b_x)^i c_{j,k}(x),
 \quad 0\le j<S,\quad 0\le i<{B_1},\quad 0\le k<{B_2} .
\end{equation}
The $S$ rows at $x$ record the first $S$ Taylor coefficients of
a polynomial in one variable after the other variable has been
specialized to $\alpha^x b_x$. The two choices of $b_x$ will allow
us to compare these coefficients at $x$ and $x-p$.

\smallskip
\noindent\emph{Step 2. Full column rank.}
Suppose a nonzero vector $(q_{i,k})$ over $E$ belongs to the kernel
of $\mathsf A$. Define
$P_i(X)=\sum_{k=0}^{{B_2}-1}q_{i,k}X^k$ for $0\le i<{B_1}$.
At a fixed site $x$ the kernel equations say that the coefficients
of $Z^0,\ldots,Z^{S-1}$ in
$\sum_i(\alpha^x b_x)^i P_i(x+Z)$ vanish. Equivalently,
\begin{equation}\label{eq:det-rank-div}
 (X-x)^S\ \mid\ \sum_{i=0}^{{B_1}-1}(\alpha^x b_x)^i P_i(X)
    \qquad(-2Y\le x<2Y).
\end{equation}
Let $I=\{i:P_i\ne0\}$, ordered increasingly, and $r=|I|$.
We have $1\le r\le {B_1}$. Consider the polynomial
\[
 \Psi(X)=
    \det\big((\alpha^i)^\nu P_i(X+\nu)\big)_{0\le\nu<r,\ i\in I}.
\]
If $t_i$ and $q_i$ are the degree and leading coefficient of
$P_i$ for $i\in I$, the coefficient of $X^{\sum_{i\in I}t_i}$
in $\Psi$ is
\[
 \left(\prod_{i\in I}q_i\right)
 \det\big((\alpha^i)^\nu\big)_{0\le\nu<r,\ i\in I}
 =
 \left(\prod_{i\in I}q_i\right)
 \prod_{\substack{i,i'\in I\\i<i'}}(\alpha^{i'}-\alpha^i).
\]
Indeed, the translation by $\nu$ leaves each leading coefficient
unchanged, and a term of maximal possible degree must use the
leading term in every column. The product is nonzero because
$\alpha$ has infinite multiplicative order.

Choose a starting point $x$ for which $x,\ldots,x+r-1$ lie entirely
in $[-2Y,-1]$ or entirely in $[0,2Y-1]$. Multiply column $i$ of
the determinant by $(\alpha^x b_x)^i$, then replace the first
column by the sum of all columns. These operations multiply
$\Psi$ by a nonzero constant. In row $\nu$ the resulting
first entry is
\[
 \sum_{i\in I}(\alpha^{x+\nu}b_{x+\nu})^i P_i(X+\nu),
\]
since $b_{x+\nu}=b_x$ throughout the block. By
\eqref{eq:det-rank-div} at $x+\nu$ with variable $X+\nu$, this
entry is divisible by $((X+\nu)-(x+\nu))^S=(X-x)^S$.
Expansion along the first column gives the same divisibility for
$\Psi(X)$. Each of the two intervals gives $2Y-r+1$
distinct starting points. Their linear factors are pairwise coprime
in $E[X]$, whence
\[
 2S(2Y-r+1)\le\deg\Psi
 \le r({B_2}-1)\le {B_1}({B_2}-1)
 <2S(2Y-{B_1}+1)\le 2S(2Y-r+1)
\]
by \eqref{eq:det-rank-size}. This contradiction proves full column
rank. Fix a nonzero $R$ by $R$ minor $\delta_\beta$ of $\mathsf A$.
Its row set can be chosen using only $\alpha,\beta,Y,S,B_1$,
before any prime is selected.

\smallskip
\noindent\emph{Step 3. Height of the minor.}
For every entry in \eqref{eq:det-entries},
$|c_{j,k}(x)|\le 2^k(2Y)^k\le(4Y)^{B_2}$.
The determinant expansion expresses $\delta_\beta$ as a sum of at most
$R!$ terms of the form $c\alpha^a\beta^b$ with
\[
 c\in\Z,\qquad |c|\le(4Y)^{{B_2}R},\qquad
 |a|\le 2Y{B_1}R,\qquad 0\le b\le {B_1}R .
\]
For an embedding $\iota:E\hookrightarrow\mathbb C$ this gives
\begin{align*}
 \log^+|\iota(\delta_\beta)|
 &\le \log(R!)+{B_2}R\log(4Y)
      +2Y{B_1}R\,\big|\log|\iota(\alpha)|\big|
      +{B_1}R\log^+|\iota(\beta)|.
\end{align*}
At any finite prime $w'$ of $E$, all the coefficients $c$ are
integral. The ultrametric inequality yields
\[
 \max(0,-v_{w'}(\delta_\beta))
 \le 2Y{B_1}R\,|v_{w'}(\alpha)|
      +{B_1}R\max(0,-v_{w'}(\beta)).
\]
Sum the latter bounds with weights $\log\N w'$ and add the
archimedean bounds. After division by $d_E$, the absolute
logarithm and valuation terms for $\alpha$ contribute
$2YB_1R(h(\alpha)+h(\alpha^{-1}))=4YB_1RH$ by
\eqref{eq:height-both}. The terms for $\beta$ contribute
$B_1Rh(\beta)=B_1RH$. Hence
\[
 h(\delta_\beta)\le\log(R!)+B_2R\log(4Y)+4YB_1RH+B_1RH,
\]
including all contributions from denominators. The estimate
$\log(R!)\le R\log R$ now gives \eqref{eq:twist-height}.

\smallskip
\noindent\emph{Step 4. Divisibility at the selected primes.}
Fix $\pp\in\mathcal I$ with $Y<p\le2Y$, $\beta_{\pp}=\beta$
and $a_{\pp}\ge S$. Put $w=w(\pp)$. Let
$\OO_{E,w}=\{x\in E:v_w(x)\ge0\}$ and let
$\mathfrak m_w=\{x\in E:v_w(x)>0\}$ be its maximal ideal.
All entries of $\mathsf A$ are in that ring, and
\eqref{eq:twist-lift} gives $\alpha^p\equiv\beta\bmod\mathfrak m_w^S$.
Write $U_{x,j}$ for the row of $\mathsf A$ at $(x,j)$.
If $0\le x<p$, then $x<2Y$ and $-2Y\le x-p<0$.
Hence $b_x=1$ and $b_{x-p}=\beta$, so for each $i$,
\[
 (\alpha^x b_x)^i\equiv
      (\alpha^{x-p}b_{x-p})^i\pmod{\mathfrak m_w^S}.
\]
The translation identity
\[
 (x+Z)^k=((x-p)+(p+Z))^k
        =\sum_{\ell=0}^k c_{\ell,k}(x-p)(p+Z)^\ell
\]
gives, on taking the coefficient of $Z^j$,
\[
 c_{j,k}(x)=\sum_{\ell=j}^k
        \binom{\ell}{j}p^{\ell-j}c_{\ell,k}(x-p).
\]
For $0\le j<S$, every term with $\ell\ge S$ has valuation at least
$S-j$ because $v_w(p)\ge1$. Terms with $\ell>k$ vanish, so
we can sum the remaining terms from $j$ to $S-1$ for every $k$.
Replacing $(\alpha^x b_x)^i$ by the congruent factor above changes
each entry by an element of $\mathfrak m_w^S\subseteq
\mathfrak m_w^{S-j}$. Thus, entry by entry,
\begin{equation}\label{eq:det-row-lift}
 U_{x,j}-\sum_{\ell=j}^{S-1}
    \binom{\ell}{j}p^{\ell-j}U_{x-p,\ell}
 \ \in\ \big(\mathfrak m_w^{S-j}\big)^R
 \qquad (0\le x<p).
\end{equation}
All subtractions use rows with negative first index, which are
themselves unchanged. They are therefore reversible over $\OO_{E,w}$.
Denote the resulting matrix by $\mathsf A'$ and write
$\mathsf A=\mathsf U\mathsf A'$ with $\mathsf U$ invertible over
$\OO_{E,w}$.

Let $\mathcal L_0$ be the set of rows defining $\delta_\beta$. Write
$\mathsf A'_{\mathcal F}$ for the square submatrix of $\mathsf A'$ on a set
$\mathcal F$ of $R$ rows. Cauchy--Binet gives
\[
 \delta_\beta=\sum_{|\mathcal F|=R}\det(\mathsf U_{\mathcal L_0,\mathcal F})\det(\mathsf A'_{\mathcal F}),
 \qquad \det(\mathsf U_{\mathcal L_0,\mathcal F})\in\OO_{E,w}.
\]
Each row of $\mathsf A'_{\mathcal F}$ coming from \eqref{eq:det-row-lift}
contributes at least $S-j$ to the valuation of its determinant,
since every product in the determinant expansion uses one entry
from that row and all other rows are integral.
The total of these lower bounds over all transformed rows is
$p\sum_{j=0}^{S-1}(S-j)=pS(S+1)/2$. Passing to $\mathcal F$ omits
$4SY-R$ rows, each costing at most $S$. Thus every summand,
and hence the original minor, satisfies
\begin{align}
 v_w(\delta_\beta)
 &\ge \frac{pS(S+1)}2-S(4SY-R) \notag\\
 &\ge \frac{YS^2}{2}-2S^2{B_1}
 \ge \frac{YS^2}{4}. \label{eq:det-minor-order}
\end{align}
Here we used \eqref{eq:det-rows}, $p>Y$ and ${B_1}\le Y/8$.
Although the row operations depend on $p$, the single minor $\delta_\beta$ fixed
in Step~2 satisfies \eqref{eq:det-minor-order} at every selected $w$.
\end{proof}

\subsection{Counting ideals above a valuation threshold}
We can now choose the two free parameters. For a prescribed lower
bound $u$ on $\rho_{\pp}$, the condition on the integral valuation
is $a_{\pp}\ge S$ with $S=\lceil uH\rceil$. After division by the
valuation bound, the terms involving $B_1$ and $B_2$ in the height
will cost at most constant multiples of $YB_1/u$ and
$Y\log(4Y)/B_1$. Equating these quantities suggests
$B_1^2=u\log(4Y)$.

\begin{lemma}[A tail estimate]\label{lem:twist-tail}
For every integer $Y\ge2$ and real $u\ge1$ one has
\[
 \sum_{\substack{\pp\in\mathcal I,\ Y<p\le2Y\\\rho_{\pp}\ge u}}
       \log\N\pp
 \ll_d Y\sqrt{\frac{\log(4Y)}{u}}.
\]
\end{lemma}

\begin{proof}
Fix a conjugate $\beta$ of $\alpha$ and write
\[
 \mathcal S_\beta=\{\pp\in\mathcal I:
       Y<p\le2Y,\ \rho_{\pp}\ge u,\ \beta_{\pp}=\beta\}.
\]
Assume this set is nonempty. By \eqref{eq:depth-p} and
$\log(4Y)\le3\log Y$ we then have $u\ll_d Y/\log(4Y)$.
For $Y$ bounded in terms of $d$ this also bounds $u$. The assertion
in that range follows by counting at most $d$ ideals per rational
prime and using $\log\N\pp\le d\log(2Y)$. We may thus take $Y$
sufficiently large in terms of $d$.

Choose
\[
 S=\lceil uH\rceil,\qquad B_1=\left\lceil\sqrt{u\log(4Y)}\right\rceil .
\]
Then $a_{\pp}\ge S$ for every $\pp\in\mathcal S_\beta$, since
$a_{\pp}$ is an integer. As $u\ge1$ and $u\log(4Y)\ll_d Y$,
we have $2\le B_1\ll_d\sqrt Y$ and thus $B_1\le Y/8$ for all
sufficiently large $Y$. Take $B_2,R$ and $\delta_\beta$ from
Lemma~\ref{det:minor}.
The chosen $w$ are distinct and $\N w\ge\N\pp$. Using
\eqref{eq:det-minor-order}, \eqref{eq:height} and
\eqref{eq:twist-height} in succession gives
\begin{align*}
 \sum_{\pp\in\mathcal S_\beta}\log\N\pp
 &\le \frac{4}{YS^2}
       \sum_{\pp\in\mathcal S_\beta}v_{w(\pp)}(\delta_\beta)\log\N w(\pp)\\
 &\le \frac{4d_E}{YS^2}h(\delta_\beta)\\
 &\ll_d \frac{\log(4SY)}{S}+\frac{Y{B_1}H}{S}
                   +\frac{Y\log(4Y)}{{B_1}},
\end{align*}
where $R\le4SY$ and ${B_2}=R/{B_1}$. Since $S\ge1$ and ${B_1}\le Y/8$,
\[
 \frac{\log(4SY)}S\le\log(4Y)+1
      \ll \frac{Y\log(4Y)}{B_1}.
\]
Also $H/S\le1/u$ and
$\sqrt{u\log(4Y)}\le {B_1}\le 2\sqrt{u\log(4Y)}$.
This choice balances the two remaining terms, giving
\[
 \frac{Y{B_1}H}{S}+\frac{Y\log(4Y)}{{B_1}}
 \le Y\left(\frac{{B_1}}{u}+\frac{\log(4Y)}{B_1}\right)
 \le 3Y\sqrt{\frac{\log(4Y)}u}.
\]
Summing over the at most $d$ conjugates proves the lemma.
\end{proof}

\subsection{Integration over the valuation}
Lemma~\ref{lem:twist-tail} counts each selected ideal once with
weight $\log\N\pp$. Integrating its contribution up to $\rho_{\pp}$
restores the multiplicity in \eqref{eq:mean-index-switch}.
The two estimates in Theorem~\ref{thm:mean} result from the two
bounds for the endpoint of integration.

\begin{proof}[Proof of Theorem~\ref{thm:mean}]
Fix $Y\ge2$ a power of two. Let $\mathcal I_Y$ consist of the
$\pp\in\mathcal I$ with $Y<p\le2Y$ and impose $n_{\pp}\le N$
as well for the truncated sum. Define
\[
 F_Y(u)=\sum_{\substack{\pp\in\mathcal I_Y\\\rho_{\pp}\ge u}}
                   \log\N\pp\qquad(u\ge0).
\]
For each rational prime $p$ the identity
$\sum_{\pp\mid p}e(\pp/p)f_{\pp}=d$ implies
$\sum_{\pp\mid p}\log\N\pp\le d\log p$.
Every prime in $(Y,2Y]$ divides $\binom{2Y}{Y}$, so
\[
 F_Y(0)\le d\sum_{Y<p\le2Y}\log p
 \le d\log\binom{2Y}{Y}\le 2dY\log 2.
\]
For $u\ge1$ Lemma~\ref{lem:twist-tail} gives
$F_Y(u)\ll_d Y\sqrt{\log(4Y)/u}$. If $U_Y$ bounds all
$\rho_{\pp}$ in $\mathcal I_Y$ from above, each such ideal
contributes its weight for a set of $u$ of length $\rho_{\pp}$.
Use $F_Y(0)$ on $[0,\min(1,U_Y)]$ and the tail bound on the
remaining interval, extending the latter integral down to zero.
This gives
\begin{align}
 \sum_{\pp\in\mathcal I_Y}\rho_{\pp}\log\N\pp
 &=\int_0^{U_Y} F_Y(u)\,du \notag\\
 &\ll_d Y+Y\sqrt{\log(4Y)}\int_0^{U_Y} u^{-1/2}\,du
 \ll_d Y\big(1+\sqrt{U_Y\log(4Y)}\big).
 \label{eq:det-integrated}
\end{align}
For all orders take $U_Y=C^{\rm av}_dY/\log(4Y)$ with a sufficiently
large constant $C^{\rm av}_d$ from \eqref{eq:depth-p}. This gives
$O_d(Y^{3/2})$. For $n_{\pp}\le N$ and $N$ sufficiently large
in terms of $d$, we may take
\[
 U_Y=\min\left\{\frac{C^{\rm av}_dY}{\log(4Y)},\frac{3dN}{\log N}\right\}
\]
by \eqref{eq:depth-n}. As long as $Y<y\le N^2$, we have
$\log(4Y)\le4\log N$, and \eqref{eq:det-integrated} is
$O_d(Y\sqrt N)$.

The prime $2$ contributes $O_d(1)$ to the sum of the normalized
weights by \eqref{eq:depth-p}. Cover $2<p\le y$ by the intervals
above with $Y<y$, retaining a possible excess in the last interval
by nonnegativity. For $\nu=1$ or $3/2$,
$\sum_{j\ge1,\ 2^j<y}2^{j\nu}\le y^\nu/(1-2^{-\nu})$.
Multiplying by $H/d$ as in \eqref{eq:mean-index-switch} now gives
\[
 \sum_{n\ge2}\wt_n(p\le y)\ll_d H y^{3/2},\qquad
 \sum_{2\le n\le N}\wt_n(p\le y)\ll_d H y\sqrt N
                  \quad (2\le y\le N^2).
\]
If $N$ is bounded in terms of $d$, the first estimate implies the
second because $\sqrt y\le N\ll_d\sqrt N$.
\end{proof}

\subsection{Exceptional indices and density one}
We first give a count for a fixed power saving. For a cutoff
arbitrarily close to $n^{3/2}$, the pointwise lower bound for
$\ph(n)$ in that count would introduce a factor $\log\log n$.
We remove it by averaging the reciprocal totient.

\begin{cor}[Exceptional indices]\label{cor:average-exceptions}
Let $0<\eps<1/2$, $0<\eta\le1$ and $X\ge3$. The number of integers
$2\le n\le X$ for which
\[
 \wt_n(p\le n^{3/2-\eps})>\eta\ph(n)H
\]
is $O_d(\eta^{-1}X^{1-\eps}\log\log(3X))$. Among prime indices
the bound is $O_d(\eta^{-1}X^{1-\eps})$. The same two estimates
with $\eta=1/2$ bound the numbers of indices for which there is
no primitive ideal above a prime $p>n^{3/2-\eps}$.
\end{cor}

\begin{proof}
For $N\ge2$ let $\mathcal B_N$ consist of the integers $n\ge2$
in $(N/2,N]$ satisfying the displayed strict inequality.
Since $n^{3/2-\eps}\le N^{3/2-\eps}\le N^2$ and $N^{3/2-\eps}\ge2$,
Theorem~\ref{thm:mean} gives
\[
 \eta H\sum_{n\in\mathcal B_N}\ph(n)
 \le\sum_{2\le n\le N}\wt_n(p\le N^{3/2-\eps})
 \ll_d HN^{2-\eps}.
\]
For $n\in\mathcal B_N$ we have
$\ph(n)\gg N/\log\log(3N)$ by \cite{RS}, and for prime $n$ we have
$\ph(n)=n-1\ge n/2>N/4$. Dividing by the corresponding lower bound
and cancelling $H$ yields
\[
 |\mathcal B_N|\ll_d\eta^{-1}N^{1-\eps}\log\log(3N),
 \qquad
 |\{n\in\mathcal B_N:n\ \text{prime}\}|
      \ll_d\eta^{-1}N^{1-\eps}.
\]
Sum over $N=X/2^j\ge2$ for integers $j\ge0$. The ratio
$2^{-(1-\eps)}$ of the geometric majorant is at most $2^{-1/2}$.
Finally, if no primitive ideal lies above the cutoff, the mass below
or at it equals $\wt_n(\pcal_n)$. By Lemma~\ref{lem:mass} this
exceeds $\ph(n)H/2$ for all sufficiently large $n$ in terms of $d$.
The finitely many smaller indices are absorbed into the bounds.
\end{proof}

\begin{cor}[A density-one threshold]\label{cor:average-density}
Let $g$ be a positive function on the positive integers with
$g(n)\to\infty$. For each admissible $\alpha$ there is a set of
indices of natural density one on which
\[
 \wt_n\big(p>n^{3/2}/g(n)\big)=(1+o(1))\ph(n)H.
\]
For fixed $g$ and each $t>0$, the proportion of indices $2\le n\le X$
with
\[
 \left|\frac{\wt_n(p>n^{3/2}/g(n))}{\ph(n)H}-1\right|>t
\]
tends to zero as $X\to\infty$, uniformly over admissible $\alpha$
of degree $d$. The set of density one may depend on both $\alpha$
and $g$.
\end{cor}

\begin{proof}
For $n\ge2$ and $N\ge2$ set
\[
 r_n=\frac{\wt_n(p\le n^{3/2}/g(n))}{\ph(n)H},
 \qquad G_N=\inf_{j>N/2}g(j),\qquad
 y_N=\max\{2,N^{3/2}/G_N\},
\]
where $j$ runs over the positive integers. Then $G_N\to\infty$
and $2\le y_N\le N^2$ for large $N$. On $N/2<n\le N$ we have
$n^{3/2}/g(n)\le y_N$ without any monotonicity assumption on $g$.
Using Theorem~\ref{thm:mean} gives
\[
 \sum_{N/2<n\le N} r_n\ph(n)
 \le \frac1H\sum_{2\le n\le N}\wt_n(p\le y_N)
 \ll_d y_N\sqrt N\le 2\sqrt N+\frac{N^2}{G_N}=o(N^2).
\]
Also $0\le r_n\le2$ throughout this interval for large $N$,
uniformly over bases of degree $d$, by Lemma~\ref{lem:mass}.

Write $\mu_{\rm ar}$ for the M\"obius function, so $\mu_{\rm ar}(k)^2$
is the indicator that $k$ is squarefree. Factoring over primes gives
\[
 \frac n{\ph(n)}
 =\prod_{\ell\mid n,\ \ell\ \mathrm{prime}}
       \left(1+\frac1{\ell-1}\right)
 =\sum_{k\mid n}\frac{\mu_{\rm ar}(k)^2}{\ph(k)}.
\]
Thus, interchanging two finite sums,
\begin{align*}
 \sum_{N/2<n\le N}\frac1{\ph(n)}
 &\le \frac2N\sum_{n\le N}\frac n{\ph(n)}
   =\frac2N\sum_{k\le N}
      \frac{\mu_{\rm ar}(k)^2}{\ph(k)}\left\lfloor\frac Nk\right\rfloor\\
 &\le 2\sum_{k\ge1}\frac{\mu_{\rm ar}(k)^2}{k\ph(k)}
 =2\prod_{\ell\ \mathrm{prime}}\left(1+\frac1{\ell(\ell-1)}\right)
 \ll1.
\end{align*}
The product converges since $\sum_{k\ge2}1/(k(k-1))=1$.
By Cauchy--Schwarz,
\[
 \left(\sum_{N/2<n\le N}r_n\right)^2
 \le\left(\sum_{N/2<n\le N}r_n\ph(n)\right)
    \left(\sum_{N/2<n\le N}\frac{r_n}{\ph(n)}\right)
 \ll_d N^2\left(\frac{1}{G_N}+N^{-3/2}\right).
\]
For every $\eps_0>0$ the sum of the $r_n$ on this interval
is therefore at most $\eps_0 N$ once $N$ is sufficiently large
in terms of $d,g,\eps_0$. Summing over $N=X/2^j$ above this
threshold gives at most $2\eps_0 X$. The remaining initial
segment contributes $O_{d,g,\eps_0}(1)$, since
$a_{\pp}\log\N\pp$ summed over $\pcal_n$ is at most
$d(nH+\log 2)$ by \eqref{eq:height}. This proves
$\sum_{2\le n\le X}r_n=o(X)$ uniformly in the base. For each fixed
$t>0$, the number of $r_n>t$ up to $X$ is bounded by
$t^{-1}\sum_{2\le n\le X}r_n=o(X)$.

For the fixed $\alpha$ and $g$, choose strictly increasing integers
$M_j\to\infty$ such that for all $X\ge M_j$ at most $X/j$ indices
up to $X$ satisfy $r_n>1/j$. Discard from $[M_j,M_{j+1})$ every
index with $r_n>1/j$. If $M_j\le X<M_{j+1}$, each index discarded
up to $X$ satisfies $r_n>1/j$ because earlier thresholds were
larger. Thus the discarded proportion is at most $1/j$.
On the retained indices $r_n\to0$, and the identity
\[
 \frac{\wt_n(p>n^{3/2}/g(n))}{\ph(n)H}
   =\frac{\wt_n(\pcal_n)}{\ph(n)H}-r_n
\]
proves the assertion by Lemma~\ref{lem:mass}. For the uniform
statement, fix $t>0$. The first term on the right differs from $1$
by at most $t/2$ for all $n$ beyond a threshold depending only on
$d,t$. Any exception past that threshold must satisfy $r_n>t/2$.
The preceding counting estimate bounds their number up to $X$
by $o(X)$ uniformly over all the bases under consideration.
\end{proof}

\section{Applications and finite checks}\label{sec:examples}

For a real Lehmer pair the primitive mass has an exact expression in
terms of the rational prime factors of a single integer. We derive
this expression first, so that the bounds of
Theorem~\ref{thm:fixed} and Corollary~\ref{cor:average-density}
can be read directly in the classical setting. We then examine the
three possibilities for a Frobenius conjugate in
Section~\ref{sec:lift}. The examples also test how much of a
congruence survives when a prime occurs with multiplicity.

\subsection{The application to a prescribed Lehmer pair}
A \emph{real Lehmer pair} consists of distinct real numbers $a,b$
such that
\[
 S_0=(a+b)^2,\qquad Q_0=ab
\]
are nonzero coprime integers. The condition $S_0\ne0$ excludes
$a=-b$, so we can order the entries with $|a|>|b|>0$. Since
$|ab|\ge1$, we have $|a|>1$. Put
\[
 F=\Q(a,b),\qquad \alpha=a/b,\qquad h_0=\log|a|.
\]
The quotient $\alpha$ satisfies
$Q_0\alpha^2-(S_0-2Q_0)\alpha+Q_0=0$ and $|\alpha|>1$.
Thus it is admissible and $K=\Q(\alpha)$ has degree at most two.
For integers $n>2$ put $\mathcal C_n=\Phi_n(a,b)$. The next lemma identifies
the primes of $K$ that must be grouped to obtain one term of the
ordinary prime factorization of $\mathcal C_n$.

\begin{lemma}[Reduction of a Lehmer pair]\label{ex:pair}
The entries $a,b$ are algebraic integers with coprime principal ideals
in $F$, and $\mathcal C_n$ is a positive integer. Every embedding of $F$
into $\mathbb C$ preserves the pair up to exchange and simultaneous
negation. If $p\nmid Q_0$, the reductions of $\alpha$ at all primes
of $K$ above $p$ have a common order $o_p$. For $n>2$ one has
\[
 \pcal_n=\bigcup_{\substack{p\nmid Q_0\\o_p=n}}\{\pp:\pp\mid p\}.
\]
\end{lemma}
\begin{proof}
The two entries are algebraic integers,
as the polynomial
\[
 (Z^2-a^2)(Z^2-b^2)=Z^4-(S_0-2Q_0)Z^2+Q_0^2
\]
is monic with integer coefficients. No prime of $F$ divides both
entries, since it would divide $S_0$ and $Q_0$ and therefore also
an integral linear combination equal to $1$.

The homogeneous polynomial from Section~\ref{intro:order} has the factorization
\[
 \Phi_n(X,Y)=Y^{\ph(n)}\Phi_n(X/Y)
     =\prod_{\ord(\xi)=n}(X-\xi Y),\qquad
 \mathcal C_n=\Phi_n(a,b),
\]
where $\xi$ ranges over the complex roots of unity of exact order
$n$. Each pair $\{\xi,\xi^{-1}\}$ consists of two distinct elements
and gives the symmetric factor
\[
 X^2-(\xi+\xi^{-1})XY+Y^2.
\]
Thus $\Phi_n(X,Y)$ is symmetric, is unchanged by simultaneous
negation, and has positive value at $(a,b)$ since each paired factor
there is $|a-\xi b|^2>0$. Every embedding $\iota:F\hookrightarrow
\mathbb C$ sends $a+b$ and $a-b$ to themselves up to signs, since
their squares are $S_0$ and $S_0-4Q_0$, respectively. Recovering
$a,b$ by addition and subtraction shows that $(\iota(a),\iota(b))$
is $(a,b)$ or $(b,a)$ up to a common sign. Hence all embeddings
fix $\mathcal C_n$. As $\Phi_n(X,Y)\in\Z[X,Y]$ and $a,b$ are integral,
this proves $\mathcal C_n\in\Z_{>0}$.

For a rational prime $p\nmid Q_0$ both entries are units at every
prime of $F$ over $p$. In particular $\alpha$ is a unit at every
$\pp\mid p$ in $K=\Q(\alpha)$. We have
\[
 \alpha+\alpha^{-1}=\frac{a^2+b^2}{ab}
          =\frac{S_0-2Q_0}{Q_0}.
\]
After embedding the residue fields in an algebraic closure of $\F_p$,
all reductions of $\alpha$ solve the same quadratic
$Z^2-((S_0-2Q_0)/Q_0)Z+1=0$. Its roots are inverse to each other,
with equality allowed. They have the same multiplicative order,
which we denote by $o_p$. If $p\mid Q_0$, exactly one of $a,b$
is a unit at each prime over $p$ by coprimality. Then $\alpha$ has
nonzero valuation there, and hence also at the prime below in $K$.
Thus for $n>2$ the ideals in $\pcal_n$ are precisely all the ideals
over primes $p\nmid Q_0$ with $o_p=n$.

\end{proof}

It remains to relate the normalization by the field degree in
\eqref{eq:intro-weight} to the exponent of a rational prime. The
following equalities also cover primes ramified in $K$.

\begin{prop}[Weight over a rational prime]\label{ex:group}
For a real Lehmer pair, $H=h_0$. For $n>2$ and $p\nmid Q_0$ with
$o_p=n$ one has
\[
 a_{\pp}=e(\pp/p)v_p(\mathcal C_n)\quad(\pp\mid p),\qquad
 \frac1d\sum_{\pp\mid p}a_{\pp}\log\N\pp=v_p(\mathcal C_n)\log p.
\]
Consequently for every real $y\ge0$,
\begin{equation}\label{eq:lehmer-grouping}
 \sum_{\substack{p>y,\ p\nmid Q_0\\o_p=n}}v_p(\mathcal C_n)\log p
       =\wt_n(p>y)=\wt_n(\pcal_n)-\wt_n(p\le y).
\end{equation}
\end{prop}
\begin{proof}
By Lemma~\ref{ex:pair}, the maximum of the absolute values of
the two entries at every embedding equals $|a|$.
We first compute $H=h(\alpha)$ in $F$. For any finite prime $w$
of $F$, coprimality gives $\min(v_w(a),v_w(b))=0$, so
$\max(0,-v_w(\alpha))=v_w(b)$. For each embedding $\iota$,
\[
 \log^+|\iota(\alpha)|
 =\log\max\{|\iota(a)|,|\iota(b)|\}-\log|\iota(b)|
 =h_0-\log|\iota(b)|.
\]
The product formula for $b$ gives
$\sum_w v_w(b)\log\N w=\sum_\iota\log|\iota(b)|$.
In the height formula the two sums cancel, leaving
\[
 [F:\Q]H=[F:\Q]h_0-\sum_\iota\log|\iota(b)|
                         +\sum_w v_w(b)\log\N w=[F:\Q]h_0.
\]

Next fix $p\nmid Q_0$ with $o_p=n$ and a prime $\pp\mid p$ in $K$.
For every proper divisor $j\mid n$ the element $\alpha^j-1$ is a
unit at $\pp$. Factoring $\alpha^n-1$ into its cyclotomic factors
therefore gives $a_{\pp}=v_{\pp}(\Phi_n(\alpha))$. Choose $w$ of
$F$ over $\pp$. Since $b$ is a unit there, homogeneity and the
tower law for ramification yield
\begin{align*}
 e(w/\pp)a_{\pp}
 &=v_w(\Phi_n(\alpha))
   =v_w(b^{-\ph(n)}\mathcal C_n)=v_w(\mathcal C_n)\\
 &=e(w/p)v_p(\mathcal C_n)
   =e(w/\pp)e(\pp/p)v_p(\mathcal C_n).
\end{align*}
Cancel $e(w/\pp)$ and sum over the primes of $K$ above $p$. With
$d=[K:\Q]$ we obtain
\[
 \frac1d\sum_{\pp\mid p}a_{\pp}\log\N\pp
 =\frac{v_p(\mathcal C_n)\log p}{d}\sum_{\pp\mid p}e(\pp/p)f_{\pp}
 =v_p(\mathcal C_n)\log p.
\]
Summing over $p>y$ in the disjoint union of Lemma~\ref{ex:pair}
proves \eqref{eq:lehmer-grouping}.
\end{proof}

The identity separates the elementary conversion of valuations
from the estimates for large primes. We can now use the same
conversion at two different cutoffs.

\begin{cor}[Large prime factors for real Lehmer pairs]\label{lehmer}
Fix a number field $K_0$. Uniformly over real Lehmer pairs with
$a/b\in K_0$, as $n\to\infty$ one has
\[
 \sum_{\substack{p>X_1(n),\ p\nmid Q_0\\o_p=n}} v_p(\mathcal C_n)\log p
       =(1+o_{K_0}(1))\ph(n)h_0 .
\]
In particular, for every sufficiently large $n$ the integer $\mathcal C_n$
has a prime divisor $p>X_1(n)$ with $o_p=n$. For any fixed pair
and positive function $g(n)\to\infty$, the same asymptotic holds
with cutoff $n^{3/2}/g(n)$ on a set of indices of natural density one.
\end{cor}
\begin{proof}
Use Proposition~\ref{ex:group} throughout.
Take $y=X_1(n)$. Lemma~\ref{lem:mass} gives the main term, uniformly
over the finitely many possible degrees $d\le[K_0:\Q]$, and
Theorem~\ref{thm:fixed} bounds the subtracted mass by
$o_{K_0}(\ph(n)H)$. Substituting $H=h_0>0$ gives the asymptotic
and, by positivity of the sum for large $n$, the asserted prime.
For the second cutoff, apply Corollary~\ref{cor:average-density}
to the fixed base $\alpha=a/b$. On the resulting set of density one,
the middle member of \eqref{eq:lehmer-grouping} equals
$(1+o(1))\ph(n)h_0$ for $y=n^{3/2}/g(n)$, as required.
\end{proof}

Both formulas count the exponent $v_p(\mathcal C_n)$ in full. We next
examine that multiplicity locally, using examples where the
residue characteristic is smaller than the ideal norm.

\subsection{Three Frobenius actions}
We will test the lift of Frobenius by polynomial arithmetic.
The next lemma identifies the ring in which the computation takes
place. It applies even if the power basis is not an integral basis.

\begin{lemma}[Reduction of a power basis]\label{ex:ring}
Let $\theta$ be an algebraic integer generating $K$ over $\Q$ and
let $P\in\Z[X]$ be its monic minimal polynomial. Suppose that $P$
is irreducible modulo a prime $p$ and that $p$ does not divide the
polynomial discriminant $\operatorname{disc}(P)$. Then $p$ is inert,
meaning that $\pp=p\OO_K$ is prime, and for every $j\ge1$,
\begin{equation}\label{eq:inert-ring}
 \OO_K/p^j\OO_K\simeq(\Z/p^j\Z)[X]/(P(X)),\qquad
      \theta\longleftrightarrow X .
\end{equation}
For $\alpha\in\OO_K$ a unit at $\pp$ with residue order $n$,
one has $a_{\pp}\ge j$ exactly when $\alpha^n\equiv1\bmod p^j\OO_K$.
\end{lemma}
\begin{proof}
Write $A=\Z[\theta]$ and let $\Delta_K$ be the discriminant
of $K$. The change from an integral basis to the power basis
multiplies the determinant of the trace pairing by the square
of the index \cite[Lectures~6 and 12]{Mink}. Thus
\[
 \operatorname{disc}(P)=[\OO_K:A]^2\Delta_K .
\]
It follows that multiplication by $p^j$ is bijective on $\OO_K/A$,
a finite abelian group of order prime to $p$. Given $x\in\OO_K$,
choose $y\in\OO_K$ with $x-p^jy\in A$. This proves surjectivity
of $A/p^jA\to\OO_K/p^j\OO_K$. For injectivity, if $p^jy\in A$
with $y\in\OO_K$, the class of $y$ is killed by $p^j$ and must
be zero. Hence $A\cap p^j\OO_K=p^jA$. Substituting
$A\simeq\Z[X]/(P)$ proves \eqref{eq:inert-ring}.
At $j=1$ this quotient is a field. Thus $\pp=p\OO_K$ is prime
and $\pp^j=p^j\OO_K$, proving the valuation criterion.
\end{proof}

In the examples below, take $p\ge5$ satisfying the hypotheses of
Lemma~\ref{ex:ring}. In each case the polynomial specifies the
integral generator $\theta$, and $n$ denotes the order of the
indicated base $\alpha$ modulo $\pp$. We distinguish the cases
by the action of Frobenius on a power of the base.

\begin{example}[A power in the ground field]
Take $P=X^3-2$ and $\alpha=\theta=\sqrt[3]{2}$. A cubic over a
field is irreducible precisely when it has no root. If $p\equiv2
\bmod3$, cubing permutes $\F_p^\times$. If $p\equiv1\bmod3$, its
image consists of the elements $t$ with $t^{(p-1)/3}=1$.
Thus the inert primes here are exactly those with $p\equiv1\bmod3$
and $2^{(p-1)/3}\not\equiv1\bmod p$.
For a unit $z$ modulo $p$ let $\ord_p(z)$ denote its multiplicative
order in $\F_p^\times$. Writing $j=3k+r$ with $0\le r<3$ gives
$\alpha^j=2^k\alpha^r$. The independence of $1,\alpha,\alpha^2$
over $\F_p$ after reduction forces $r=0$ whenever $\alpha^j=1$
in the residue field. Hence
\[
 n=3\ord_p(2),\qquad n/3\mid p-1,\qquad n\nmid p-1.
\]
The last assertion follows from $\alpha^{p-1}=2^{(p-1)/3}\ne1$
in the residue field. Every conjugate of $\alpha$ is a cube root
of unity times $\alpha$, and $\alpha^3=2$ has degree one. Thus
the positive sign in Proposition~\ref{prop:reduction} occurs
after taking a power.

For $p=3511$ one has $p-1=3510$ and
$2^{1170}\equiv2754\bmod p$. Set $t=1755=3^3\cdot5\cdot13$.
For clarity, in the following modular powers start at $r_0=2$
and use $r_{i+1}\equiv r_i^2$ at the indicated modulus. For any
positive exponent $h=\sum_i h_i2^i$ with $h_i\in\{0,1\}$ the
product of the $r_i$ with $h_i=1$ represents $2^h$. This gives
\begin{align*}
 (2^{t/3},2^{t/5},2^{t/13})&\equiv(756,1578,88)\pmod p,\\
 2^t&\equiv1+1781p^2\pmod{p^3}.
\end{align*}
The second congruence shows that $\ord_p(2)$ divides $t$, and
the first excludes every proper divisor of $t$ because each divides
$t/q$ for some prime $q\mid t$. We obtain $n=5265$ and
$a_{\pp}=2$ since $\alpha^n=2^t$ and $p\nmid1781$.
More explicitly, $2^{1170}\equiv11\,332\,751\bmod p^2$.
Its cube is $2^{3510}=(2^t)^2\equiv1\bmod p^2$, and its
reduction is a nontrivial cube root of unity. Since $p\ne3$,
this is the unique lift of that root modulo $p^2$.
Multiplying by $\alpha$ yields the Frobenius conjugate modulo
$p^2$, as $\alpha^p=\alpha\,2^{1170}$.
\end{example}

\begin{example}[Inversion after squaring]
Take $P=X^2-2$, $\theta=\sqrt2$ and $u=\alpha=1+\theta$.
At an inert prime the $p$th power map exchanges the two roots of
$P$, so $u^p\equiv1-\theta=-u^{-1}\bmod\pp$. Consequently
$u^{p+1}\equiv-1\bmod\pp$. Since $p$ is odd, the cyclic group
generated by the reduction of $u$ has even order $n$ and its unique
element of order two is $u^{n/2}$. This gives
\[
 p+1\equiv n/2\pmod n,\qquad n\mid 2(p+1).
\]
The conjugate of $u^2$ is exactly $u^{-2}$, giving the negative
sign after squaring.

For $p=13$, the prime is inert since $2^6\equiv-1\bmod13$.
The congruence $u^{14}\equiv-1\bmod13$ implies $n\mid28$ and
$n\nmid14$, leaving $n=4$ or $28$. As
$u^4=17+12\theta\equiv4+12\theta\not\equiv1\bmod13$, we get
$n=28$. To see the next two powers explicitly, square
$A+B\theta$ by the rule
$(A,B)\mapsto(A^2+2B^2,2AB)$. This gives
\[
 u^7=239+169\theta,\qquad
 u^{14}=114243+80782\theta\equiv-1-3\cdot13^2\theta\pmod{13^3}.
\]
Squaring this congruence, then using
$u^{13}=u^{14}(\theta-1)$ modulo $13^2$, gives
\[
 u^{28}\equiv1+6\cdot13^2\theta\pmod{13^3},\qquad
 u^{13}\equiv1-\theta\pmod{13^2}.
\]
The first congruence gives $a_{\pp}=2$ because $6\theta$ is a unit.
The second displays the lift to this full depth.
\end{example}

\begin{example}[A conjugate outside the two signs]
Let $P=X^3-X-1$ and let $\theta=\alpha$ be its real root.
The rational root test proves irreducibility over $\Q$. The
discriminant is $-23$, so there is a single real root, and it lies
in $(1,2)$ by the signs of $P(1)$ and $P(2)$. The product of the
three roots is $1$, hence the two complex conjugates have modulus
$\alpha^{-1/2}$. This differs from both $\alpha$ and $\alpha^{-1}$,
so neither conjugate equals $\zeta\alpha^{\pm1}$ for a root of unity
$\zeta$.

At an inert prime Frobenius cycles through the three roots. Their
product in the residue field gives
$\alpha^{1+p+p^2}\equiv1\bmod\pp$, so $n\mid p^2+p+1$.
The Frobenius conjugate $\beta$ is one of the two nonreal roots in
characteristic zero. If $\alpha^u\beta^v=1$ for a nonzero pair of
integers $(u,v)$, the height equality $|u|H=|v|H$ would force
$|u|=|v|>0$ and then $\beta=\zeta\alpha^{\pm1}$. Thus the short
relation \eqref{short} gives a congruence whose two sides are distinct
in characteristic zero. These primes contribute to the estimate of
Proposition~\ref{aggregate}.
\end{example}

\subsection{Reproducible finite checks}
The three examples give explicit multiples of the residue order.
We used them to compute the exact order at every inert prime in
Table~\ref{tab:experiments} and then tested the order in
\eqref{eq:inert-ring} with $j=2$. In all three families the lower
limit is $5$. The polynomial discriminants in the order displayed
are $-108$, $8$ and $-23$, so only $23$ in the third family needs
to be excluded on account of the discriminant. A prime may occur
in several families.

\begin{table}[htbp]
\centering\small
\caption{Orders at inert primes. The last column gives every repeated
pair $(p,n)$ in the indicated range.}\label{tab:experiments}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Base & Upper limit & Inert & $p<n$ & $a_{\pp}\ge2$\\
\midrule
$\sqrt[3]{2}$ & $10^6$ & $26\,199$ & $20\,572$ & $(3511,5265)$\\
$1+\sqrt2$    & $10^6$ & $39\,275$ & $29\,456$ & $(13,28)$\\
Root of $X^3-X-1$ & $10^5$ & $3\,199$ & $3\,199$ & none\\
\bottomrule
\end{tabular}
\end{table}

\smallskip
\noindent\emph{Selecting the primes.}
For $X^3-2$ the CUDA implementation tests cubic residuosity by
powering. For $p\equiv1\bmod3$ the CPU implementation tests
$3\nmid(p-1)/\ord_p(2)$, which is equivalent to
$\ord_p(2)\nmid(p-1)/3$. For $X^2-2$ the CUDA criterion
$p\equiv3,5\bmod8$ is the supplementary law for $2$, and the
CPU criterion $2^{(p-1)/2}\equiv-1\bmod p$ is Euler's criterion.

For the last cubic we used two equivalent tests. The first
requires only the discriminant and a power in the quotient ring.
The second tests whether a linear map has full rank.

\begin{lemma}[Two tests for the last cubic]\label{ex:cubic}
Let $p\ge5$ be a prime different from $23$. Write $P=X^3-X-1$,
$R_p=\F_p[X]/(P)$ and $u_p$ for the class of $X^p-X$ in $R_p$.
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item $P$ is irreducible over $\F_p$.
\item $(-23)^{(p-1)/2}=1$ in $\F_p$ and $u_p\ne0$.
\item Multiplication by $u_p$ on $R_p$ has nonzero determinant.
\end{enumerate}
\end{lemma}
\begin{proof}
Since $p\nmid23$, the roots $x_1,x_2,x_3$ in a splitting field
are distinct. Put $\Delta_*=\prod_{i<j}(x_i-x_j)$, so that
$\Delta_*^2=-23$. Permuting the roots multiplies $\Delta_*$ by the
sign of the permutation. In particular the sign of Frobenius is
\[
 \Delta_*^p/\Delta_*=(-23)^{(p-1)/2}.
\]
An even permutation of three letters is either the identity or a
three-cycle. Frobenius fixes every root exactly when $X^p-X$
vanishes at all three roots, equivalently when $u_p=0$ by separability.
Thus (ii) says that Frobenius is a three-cycle. This is equivalent to
having no fixed root, hence no root in $\F_p$, which for a cubic
is precisely (i).

Multiplication by $u_p$ is invertible exactly when $u_p$ is a unit.
Indeed, a preimage of $1$ gives an inverse and conversely a unit
acts invertibly. By B\'ezout's identity the unit condition is
$\gcd(P,X^p-X)=1$. As $X^p-X=\prod_{c\in\F_p}(X-c)$, this is
equivalent to the absence of a root in $\F_p$, proving (iii)
equivalent to (i).
\end{proof}

The CUDA implementation uses Lemma~\ref{ex:cubic}(ii). The CPU
implementation uses (iii) in the basis $1,X,X^2$. Once we have
selected the primes, the two computations recover the order by
different uses of the factorization of an exponent.

\begin{lemma}[Recovering the order]\label{ex:order}
Let $z$ be an element of a finite group and let $b_*$ be a positive
integer with $z^{b_*}=1$. Starting at $t=b_*$, repeatedly replace
$t$ by $t/q$ whenever $q$ is a prime dividing $t$ and $z^{t/q}=1$.
The terminal value is $\ord(z)$. Equivalently, for $q\mid b_*$
prime, set $b_{*,q}=b_*/q^{v_q(b_*)}$. Then
\[
 j_q=\min\{j\ge0:z^{b_{*,q}q^j}=1\},\qquad
 \ord(z)=\prod_{q\mid b_*} q^{j_q}.
\]
\end{lemma}
\begin{proof}
Write $r=\ord(z)$. Every replacement decreases $t$ and preserves
$r\mid t$. If $t/r>1$, any prime $q$ dividing $t/r$ gives
$r\mid t/q$, so a further replacement is possible. This proves the
first assertion. Moreover, a failed test at $t$ cannot succeed later
at a divisor $t'$ of $t$ still divisible by $q$, since $t'/q\mid t/q$.
Thus one pass through the distinct primes, exhausting each in turn,
suffices.

For the second formula, $r\mid b_*$ implies
$r/q^{v_q(r)}\mid b_{*,q}$ while $q\nmid b_{*,q}$. Hence
\[
 z^{b_{*,q}q^j}=1\quad\Longleftrightarrow\quad
 r\mid b_{*,q}q^j\quad\Longleftrightarrow\quad j\ge v_q(r).
\]
The minimum exists and equals $v_q(r)$. Multiplying the prime
powers recovers $r$, including $r=1$ by the empty product convention.
\end{proof}

The CUDA code uses the first part of Lemma~\ref{ex:order} with
$b_*=3(p-1),2(p+1),p^2+p+1$ for the three bases, respectively.
The CPU code uses the second part. In the first family it computes
$\ord_p(2)$ with $b_*=p-1$ and triples the result. In the other
two it starts from the full group orders $p^2-1$ and $p^3-1$.
It also checks the power at the recovered order and at its quotient
by every prime divisor.

\smallskip
\noindent\emph{Testing multiplicity and comparing the records.}
Both programs use the exact order $n$ from the field computation
in the test $\alpha^n\equiv1\bmod p^2\OO_K$.
For the CUDA multiplication of two coefficients modulo $p^2$,
write them as $a_0+pa_1$ and $b_0+pb_1$ with digits in $[0,p-1]$.
The expression to reduce is
\[
 a_0b_0+p(a_0b_1+a_1b_0)<p^2+2p^3<2^{64}
       \qquad(p\le10^6).
\]
Each scalar product is reduced before polynomial reduction. The
relations $X^3=2$, $X^2=2$ and $X^3=X+1$ then give coefficient
sums below $6p^2$. Indeed the unreduced cubic product has at most
$1,2,3,2,1$ terms in degrees zero through four. Reducing the last
two powers gives at most $5,4,3$ terms counted with multiplicity
for $X^3=2$, and $3,5,4$ for $X^3=X+1$. The quadratic product
starts with $1,2,1$ terms and reduces to at most $3,2$. The CPU computation uses arbitrary-precision
integers and tests the two repeated cases also modulo $p^3$,
as detailed above.

The two implementations produce one record for each of the
$78\,496$ primes from $5$ to $10^6$. Each record contains $p$
followed in table order by three pairs consisting of the order
and the indicator of $a_{\pp}\ge2$. An excluded prime, a reducible
polynomial or a prime beyond the family's upper limit gives the
pair $(0,0)$. Encoding the seven entries as little-endian unsigned
$64$-bit integers and concatenating in increasing order of $p$
gave identical SHA-256 digests for the two computations. The
verification script recomputes the table and the digest from the
archived records. These checks concern the finite examples. The
proofs of the asymptotic estimates use the preceding algebraic
and analytic arguments.

\section{Conclusions}

For the norm of a primitive divisor, the congruence
$\N\pp\equiv1\bmod n$ already gives the count needed in
Proposition~\ref{prop:explicit}. For the underlying rational prime the
corresponding count follows from the lifted Frobenius relation.
The lift preserves the whole valuation. A height bound on one
algebraic number accounts for every prime in a group with the same
conjugate and the same residue modulo $n$. This leaves only identity
and inversion on a power of the base, outside a contribution of size
$O_d(n^{1/2+o_d(1)}H)$.

The two remaining actions explain the uniformity in the main theorems.
The identity case admits rational auxiliaries in every degree.
Inversion requires control of a subgroup in a quadratic residue field.
In a fixed number field, quotients of small elements by their conjugates
give that control for every large index. For varying fields,
Section~\ref{sec:common} constructs the quotients in a quadratic
field selected independently of the base. The remaining pointwise problem
is to obtain the rational-prime bound at $X_d(n)$ for \emph{every}
sufficiently large index, uniformly over fields of even degree $d$
with unrestricted discriminant and bases with an inverse conjugate
up to torsion.

The larger cutoff in Corollary~\ref{cor:average-density} uses many
orders for a single base. At a fixed index we must also distinguish the size
of the prime from its multiplicity.
For example $\Phi_5(3)=121=11^2$. Since $3^5\equiv1\bmod 11$
and $3\not\equiv1\bmod11$, the only prime divisor is primitive and
occurs twice. A proof for primes of exponent one would also
need to control the weight of the repeated factors.

For a real Lehmer pair, Stewart \cite[p.~430, (11)]{St77} asks whether
the greatest prime factor of $\Phi_n(a,b)$ exceeds $C\ph(n)^2$ for
all $n>2$, with an effectively computable $C>0$. This question allows
arbitrary multiplicities. The threshold in Corollary~\ref{lehmer}
satisfies $\log X_1(n)/\log n\to1$, whereas
$\log(\ph(n)^2)/\log n\to2$. Closing this gap for every index
remains open. The appendix examines how rapidly the degree may
increase while the contribution from small primes still tends to
zero in relative weight.

\appendix
\section{Uniformity when the degree grows}\label{sec:grow}

When the degree varies, two losses in the fixed-degree argument
require attention. A height estimate in the full normal closure can
introduce a factor as large as $d!$. Also, the count of residue classes
in Section~\ref{sec:lift} involves $d^{\omega(n)}$. We avoid the first
loss by restricting each height calculation to the field generated by
the conjugates that occur in it. For the second we combine a count of
roots modulo prime powers with a short relation among three conjugates.
Rational auxiliary numbers suffice for the local estimate throughout
this appendix.

For the rest of this appendix let $D(n)\ge1$ satisfy
\[
 D(n)=o\left(\frac{\log n}{\log\log n\,\log\log\log n}\right).
\]
Fix $0<c<\laa/2$ and take $n$ sufficiently large. For an admissible
$\alpha$ of degree $1\le d\le D(n)$ put
\[
 s=\log n,\qquad Y=\log s,\qquad z=\frac{s}{d},\qquad
 R=\frac{z}{\log z},\qquad X=n\exp(cR).
\]
The assumption on $D(n)$ ensures $z\ge s/D(n)>\ee$ eventually.
Here $X$ and $R$ depend on $d$ as well as $n$. All asymptotic
estimates below are uniform in $d$ and the base in the indicated
range, with $c$ and the function $D$ fixed.

\begin{theorem}[Uniformity in growing degree]\label{thm:grow}
With $D(n)$ and $X$ as above, uniformly for all admissible $\alpha$
of degree $d\le D(n)$ one has
\[
 \wt_n(\N\pp\le X)=o(\ph(n)H).
\]
If $\alpha\beta$ is never a root of unity as $\beta$ ranges over the
conjugates of $\alpha$, then also
$\wt_n(p\le X)=o(\ph(n)H)$ uniformly over this restricted family.
\end{theorem}

\subsection{Uniform scales and fields for height estimates}

The local saving will have size $\exp((-\laa+o(1))R)$. We first
show that this saving absorbs any fixed power of $\log n$.
For the global estimates we return to the explicit inequalities of
Section~\ref{sec:mass}, since an unspecified constant depending on
$d$ could exceed the saving.

\begin{lemma}[Size of the parameters and total mass]\label{grow:scales}
As $n\to\infty$ one has
\[
 Y=o(R),\qquad R\le s/Y,\qquad s\le\log X\le 2s
\]
for all sufficiently large $n$, and
\[
 \left|\frac{\wt_n(\pcal_n)}{\ph(n)H}-1\right|
 \ll \frac{d^5s^2 2^{\omega(n)}}{n}=n^{-1+o(1)} .
\]
\end{lemma}

\begin{proof}
The degree assumption implies
$z/(Y\log Y)\ge s/(D(n)Y\log Y)\to\infty$. For each fixed $C>0$
we eventually have $s\ge z\ge CY\log Y>\ee$. Monotonicity of
$u/\log u$ on $(\ee,\infty)$ gives
\[
 \frac{s}{Y}\ge R,\qquad
 \frac RY\ge
 \frac{C\log Y}{\log C+\log Y+\log\log Y}=C+o(1).
\]
Taking $C$ arbitrarily large shows $Y=o(R)$. The estimate
$\log X=s+cR\le 2s$ follows from $R\le s/Y$.

Since $d=o(s)$, we have $n\ge2^{d+1}$ eventually, so
\eqref{eq:mass-error} applies. Use $H^{-1}\le4d^4$ from
\eqref{eq:height-floor} and $n/\ph(n)\le1+\omega(n)\le2s$ from
\eqref{eq:elementary-counts} to obtain
\begin{align*}
 \left|\frac{\wt_n(\pcal_n)}{\ph(n)H}-1\right|
 &\le \frac{2s}{n}
    \left(2^{\omega(n)}\bigl(2s/H+10^{14}d^5s\bigr)+s/H\right)\\
 &\ll \frac{d^5s^2 2^{\omega(n)}}{n}.
\end{align*}
The final estimate follows from $d\le s$ and
$\omega(n)=O(s/Y)$, as proved after \eqref{eq:elementary-counts}.
\end{proof}

In particular, $s^A=\exp(AY)=\exp(o(R))$ for every fixed $A>0$.
The next lemma allows us to keep the factors arising from heights
polynomial in $s$ even though the normal closure may have degree $d!$.

Let $E$ denote the normal closure of $K=\Q(\alpha)$, and for every
$\pp\in\pcal_n$ choose one prime $w=w(\pp)$ of $E$ above it.
Recall that $A_w=v_w(\alpha^n-1)=e(w/\pp)a_{\pp}$.

\begin{lemma}[Contraction and ramified primes]\label{grow:contract}
Let $K\subseteq F\subseteq E$ and $\mathcal S\subseteq\pcal_n$.
Suppose a single $u\in F^\times$ satisfies $v_{w(\pp)}(u)\ge A_{w(\pp)}$
for every $\pp\in\mathcal S$. Then
\begin{equation}\label{eq:grow-contract}
 \wt_n(\mathcal S)\le\frac{[F:\Q]}{d}\,h(u).
\end{equation}
In particular the total weight of the ramified primitive ideals satisfies
\begin{equation}\label{eq:grow-ram}
 \wt_n(e(\pp/p)>1)\le (d-1)d(2H+\log 2)
       \ll d^6H=o(\ph(n)H).
\end{equation}
\end{lemma}

\begin{proof}
For each $\pp\in\mathcal S$ put $w_F=w|_F$. By the tower law,
\[
 e(w/w_F)v_{w_F}(u)=v_w(u)
 \ge e(w/w_F)e(w_F/\pp)a_{\pp}.
\]
Cancellation gives $v_{w_F}(u)\ge e(w_F/\pp)a_{\pp}\ge a_{\pp}$,
irrespective of ramification in $E/F$ or $F/K$.
Distinct $\pp$ have distinct $w_F$ because $w_F|_K=\pp$.
Since $\N w_F=(\N\pp)^{f(w_F/\pp)}\ge\N\pp$, we find
\[
 d\,\wt_n(\mathcal S)\le
 \sum_{\pp\in\mathcal S}v_{w_F}(u)\log\N w_F
 \le [F:\Q]h(u)
\]
by \eqref{eq:height} in $F$. This proves \eqref{eq:grow-contract}.

For every ramified $\pp\in\pcal_n$, the inertia calculation in the proof
of Lemma~\ref{ram} supplies a conjugate $\beta\ne\alpha$ satisfying
$v_w(\beta-\alpha)\ge A_w$. Group these ideals by $\beta$. In each
group take $u=\beta-\alpha$ and $F=\Q(\alpha,\beta)$, so that
$[F:\Q]\le d^2$ and $h(u)\le2H+\log 2$. Equation~\eqref{eq:grow-contract}
bounds the weight per group by $d(2H+\log 2)$. There are at most
$d-1$ groups. Using $H^{-1}\le4d^4$ gives the bound $O(d^6H)$.
Its ratio to $\ph(n)H$ is $O(s^7/n)=o(1)$.
\end{proof}

\subsection{The local estimate and the norm cutoff}
For a primitive ideal of $K$ its norm $U$ is at least $n+1$ by
\eqref{eq:order}. In the proof for rational primes we will instead
apply the local estimate to an ideal in a subfield, whose norm can
be as small as $n/(2d^4)$. We cover both ranges at once. The degree
of the field in this step may grow, so we apply \eqref{yu} directly,
keeping the dependence on that degree in every factor.

\begin{lemma}[The local estimate in growing degree]\label{lem:grow-local}
Let $\theta$ be a nonzero algebraic number of infinite multiplicative
order, let $m'=[\Q(\theta):\Q]\le d$, and let $\mathfrak r$ be an
unramified prime of $\Q(\theta)$ at which $\theta$ is a unit.
If $U=\N\mathfrak r$ satisfies $s-5Y\le\log U\le2s$, then uniformly
\begin{equation}\label{eq:growing-local}
 v_{\mathfrak r}(\theta^n-1)
 \le U h(\theta)\exp\big((-\laa+o(1))R\big).
\end{equation}
\end{lemma}

\begin{proof}
Let $p$ lie below $\mathfrak r$, and set
\[
 Z=\frac{\log U}{m'},\qquad
 k=\left\lfloor\frac{\laa Z}{\log Z}\right\rfloor .
\]
Writing $f_{\mathfrak r}=f(\mathfrak r/p)$, we have
$U=p^{f_{\mathfrak r}}$ and $1\le f_{\mathfrak r}\le m'$, whence
$\log p\ge Z$. The bounds on $U$ imply
\[
 z(1-5Y/s)=\frac{s-5Y}{d}\le Z\le2s .
\]
Thus $Z\to\infty$ uniformly, and eventually $p\ge\exp Z>2Z>5$. By monotonicity,
\[
 \frac{Z}{\log Z}\ge
 \frac{z(1-5Y/s)}{\log(z(1-5Y/s))}
 \ge (1-5Y/s)R.
\]
By Lemma~\ref{grow:scales},
$k\ge\laa(1-5Y/s)R-1=(\laa-o(1))R$. In particular $Y=o(k)$
and $k\ge10$ for all large $n$.

The prime number theorem gives $(1+o(1))Z/\log Z$ rational primes
in $(Z,2Z]$. Choose $k$ of them, which is possible since $\laa<1$.
They are all smaller than $p$ and hence units at $\mathfrak r$.
Let $F=\Q(\theta)$ and let $\mu(F)$ be its group of roots of unity.
The images of the primes in $(F^\times/\mu(F))\otimes_{\Z}\Q$
are linearly independent. Indeed, clearing denominators in a relation
would give a product of powers of distinct primes equal to a positive
rational root of unity, hence equal to one. Unique factorization
forces all exponents to vanish. The image of $\theta$ is nonzero.
If it lies in their span, delete a prime with nonzero coefficient
in its expansion. Otherwise delete any one prime. In both cases
the remaining span excludes the image of $\theta$. As in
Corollary~\ref{cor:rational}, this gives a multiplicatively independent list
$x_1=\theta,x_2,\ldots,x_k$ generating $\Q(\theta)$, with
$h(x_i)\le\log(2Z)$ for $i\ge2$.

Apply \eqref{yu} in $F$ at $\mathfrak r$ with $\delta=1$ and
exponent vector $(n,0,\ldots,0)$, so $B=n$ and $\Lambda=\theta^n-1$.
The prime $\mathfrak r$ is unramified by hypothesis, and each
entry of the list is a unit there. To identify the maximum in $\Omega$,
write $u=k/\log U$. We have $0<u\le\laa/(m'\log Z)=o(1)$, and
\[
 \frac{\log\!\big(Uu^k\big)}{\log U}=1+u\log u=1+o(1),
 \qquad
 \frac{\log(\ee^k\log U)}{\log U}
   =u+\frac{\log\log U}{\log U}=o(1).
\]
Here $u\log u\to0$ uniformly as $u\to0^+$, so $\Omega=Uu^k$ for
large $n$. Since $k\le2s$, $m'\le s$ and $\log B=s$, the definition
of the prefactor in \eqref{yu} gives
\[
 D_{m',k,B}\ll s^{1/2}s^2Y^2\max\{s,s^2\}
        \ll s^6=\exp(O(Y)).
\]
Now $\prod_{i=1}^k h(x_i)\le h(\theta)(\log(2Z))^{k-1}$.
Using $\log(2Z)\ge1$ and $m'u=k/Z$ gives
\[
 v_{\mathfrak r}(\theta^n-1)
 \le U h(\theta)\exp(O(Y))
 \left(7\ee\frac{p-1}{p-2}\frac{k}{Z}\log(2Z)\right)^k .
\]
The quantity in parentheses is at most
\[
 7\ee\laa\left(1+\frac1{p-2}\right)
 \left(1+\frac{\log2}{\log Z}\right)=\ee^{-1}(1+o(1)).
\]
Its $k$th power, together with the prefactor $\exp(O(Y))$, is
at most $\exp(-(1-o(1))k)$ since $Y=o(k)$. The coefficient of
$k$ in this exponent is negative for large $n$. Thus the lower bound
$k\ge(\laa-o(1))R$ gives \eqref{eq:growing-local}, also when
$m'$ is much smaller than $d$.
\end{proof}

In the norm problem the residue degree enters only through $U$.
We can therefore combine this estimate with the direct count of
integer norms from Section~\ref{sec:mass}.

\begin{proof}[Proof of the norm assertion of Theorem~\ref{thm:grow}]
For each unramified $\pp\in\pcal_n$ with $U=\N\pp\le X$ we have
$s\le\log U\le2s$. Apply Lemma~\ref{lem:grow-local} with
$\theta=\alpha$. As in Proposition~\ref{prop:explicit}, there are at
most $X/n$ possible integers $U\equiv1\pmod n$, and each such norm
arises from at most $d$ ideals. Indeed, a prime power fixes $p$,
and $\sum_{\pp\mid p}e(\pp/p)f_{\pp}=d$. Write $\mathcal A_n$
for the unramified primitive ideals of norm at most $X$. The factor $d$ cancels against the
normalization of $\wt_n$, so
\begin{align*}
 \frac{\wt_n(\mathcal A_n)}{\ph(n)H}
 &\le \frac{(X/n)d}{d\ph(n)H}\,XH\log X\,
                 \exp\big((-\laa+o(1))R\big)\\
 &=\frac{X^2\log X}{n\ph(n)}
              \exp\big((-\laa+o(1))R\big)\\
 &\le 4s^2\exp\big((2c-\laa+o(1))R\big)=o(1).
\end{align*}
Here $X/n=\exp(cR)$, $n/\ph(n)\le2s$ and $\log X\le2s$.
Since $Y=o(R)$ and $2c<\laa$, the exponential absorbs $4s^2$.
Adding \eqref{eq:grow-ram} proves the assertion.
\end{proof}

\subsection{A uniform count of residue classes}
For the rational-prime bound the condition $p\le X$ still allows
$\N\pp$ to exceed $X$. We will group the primes according to their
residue modulo $n$. The following estimate leaves room for a height
cost of order $n^{1/3}H$ per group.

\begin{lemma}[Counting the possible residues]\label{lem:grow-residues}
For this lemma alone allow the wider range $1\le d\le s$.
Let $\mathcal R$ consist of the residues $r$ modulo $n$ for which
$r^j\equiv1\pmod n$ for some $1\le j\le d$. Uniformly in this range,
\[
 |\mathcal R|\le n^{4/7+o(1)}.
\]
\end{lemma}
\begin{proof}
Fix $1\le j\le d$. Write $q^a\parallel n$ when $q$ is prime,
$a\ge1$, $q^a\mid n$ and $q^{a+1}\nmid n$.
For each such prime power put
$g_q=\gcd(j,\ph(q^a))$. The group of units modulo an odd prime power
is cyclic, giving exactly $g_q$ solutions. At a power of $2$ the
group is cyclic for $a\le2$. For $a\ge3$ the two cyclic factors
have orders $2$ and $2^{a-2}$, giving
$\gcd(j,2)\gcd(j,2^{a-2})\le 2g_2$ solutions. By the Chinese remainder theorem there are at most
$2\prod_{q\mid n}g_q$ solutions modulo $n$.

First consider the prime powers with $q^a/g_q\le s^{3/4}$. They
satisfy $q^a\le s^{7/4}$ since $g_q\le j\le s$, so $a=O(\log s)$.
Moreover $\ph(q^a)=g_q h_q$ where $g_q\mid j$ and the integer
$h_q$ is at most $s^{3/4}$. Each triple $(a,g_q,h_q)$ determines
at most one $q$ since $q^{a-1}(q-1)$ increases strictly with $q$.
There are at most $d_2(j)$ choices for $g_q$, where $d_2(j)$ counts
the positive divisors of $j$. By \eqref{eq:divisorcommon},
$\max_{j\le s}d_2(j)\ll_\xi s^\xi$ for every fixed $\xi>0$.
Thus this maximum is $s^{o(1)}$, with no dependence on the choice
of $j$. Counting the triples yields
\[
 \#\{q^a\parallel n:q^a/g_q\le s^{3/4}\}
 \ll(\log s)d_2(j)s^{3/4}\le s^{3/4+o(1)}.
\]
Their total contribution to $\sum_{q\mid n}\log g_q$ is bounded by
$s^{3/4+o(1)}\log s=o(s)$.

For each remaining prime power we have
\[
 \log(q^a)>\log g_q+\tfrac34\log s
            \ge\tfrac74\log g_q.
\]
Consequently these prime powers contribute at most
$(4/7)\sum_{q^a\parallel n}\log(q^a)=4s/7$ to the same sum.
Taking the product and then summing over $j$ gives
$|\mathcal R|\le 2s\exp(4s/7+o(s))=n^{4/7+o(1)}$.
\end{proof}

\subsection{Relations among three conjugates}
Return to $d\le D(n)$. The loss $n^{4/7+o(1)}$ from the previous
lemma would be too large with a two-variable relation of length
$O(\sqrt n)$, since $4/7+1/2>1$. Three variables reduce the cost
to $O(n^{1/3}H)$ in the height estimate for each relation.
If the conjugates are dependent modulo torsion, their dependence
itself restricts the possible residues of $p$.

For each unramified primitive $\pp$, keep the chosen $w$ and take a
Frobenius lift $\sigma$ at $w$ as in Section~\ref{sec:lift}.
Write $r=p\bmod n$. Since $n\mid p^{f_{\pp}}-1$ and $f_{\pp}\le d$,
we have $r\in\mathcal R$. Put $\beta_i=\sigma^i(\alpha)$ for $i\ge0$.

\begin{lemma}[Iterated lift]\label{grow:lift}
Every $\beta_i$ is a $w$-unit, and
\begin{equation}\label{eq:grow-iterates}
 \beta_i\equiv\alpha^{p^i}\pmod{w^{A_w}}.
\end{equation}
\end{lemma}
\begin{proof}
As $\sigma$ preserves $w$, each $\beta_i$ has valuation
$v_w(\alpha)=0$. The assertion is exact for $i=0$. If the congruence
holds for $i$, applying $\sigma$ preserves the modulus, so
\[
 \beta_{i+1}\equiv\sigma(\alpha)^{p^i}
 \equiv(\alpha^p)^{p^i}=\alpha^{p^{i+1}}\pmod{w^{A_w}},
\]
where the second congruence follows from \eqref{eq:lift}.
\end{proof}

Let $\mu(E)$ be the roots of unity in $E$. Denote the image of
$x\in E^\times$ in the rational vector space
$(E^\times/\mu(E))\otimes_{\Z}\Q$ by $[x]$. We use additive notation
in this space. The quotient $E^\times/\mu(E)$ is torsion-free,
since $x^a\in\mu(E)$ for some $a\ge1$ implies $x\in\mu(E)$.
Its natural map into the tensor product is therefore injective,
and the kernel of $x\mapsto[x]$ is precisely $\mu(E)$.
The action $\sigma[x]=[\sigma(x)]$ is well defined because $\sigma$
preserves roots of unity. We first count the residues for which
the initial three vectors are dependent.

\begin{lemma}[Dependent conjugates]\label{grow:dependent}
If $[\beta_0],[\beta_1],[\beta_2]$ are linearly dependent over $\Q$,
there is an integer $1\le t\le 2d^4$ such that
\[
 r^{12}\equiv1\pmod{n/\gcd(n,t)}.
\]
The set of residues $r\bmod n$ arising in this case has cardinality
at most $n^{o(1)}$.
\end{lemma}

\begin{proof}
Here $[\alpha]\ne0$. Let $i\in\{1,2\}$ be the first index for which
$[\beta_i]$ belongs to the span of the preceding vectors. The span
of $[\beta_0],\ldots,[\beta_{i-1}]$ is stable under $\sigma$ since
$\sigma[\beta_j]=[\beta_{j+1}]$. The restriction has finite order,
hence is diagonalizable over $\mathbb C$ because its minimal
polynomial divides the separable polynomial $W^b-1$ in an
indeterminate $W$, where $b$ is the order of $\sigma$.
Its characteristic polynomial is rational of degree at most two.
An eigenvalue of order $a$ has cyclotomic minimal polynomial of
degree $\ph(a)\le2$. The inequality $\ph(a)^2\ge a/2$ proved after
\eqref{eq:torsion-power} gives $a\le8$. Checking these integers gives
$a\in\{1,2,3,4,6\}$, all divisors of $12$. It follows that
$\sigma^{12}[\alpha]=[\alpha]$, or
\[
 \sigma^{12}\alpha=\xi\alpha,\qquad \xi\in\mu(E).
\]
Let $t$ be the order of $\xi$. Since
$\xi\in\Q(\alpha,\sigma^{12}\alpha)$, we have $\ph(t)\le d^2$,
whence $t\le2d^4$ by the same inequality for the totient.
Reduction of $\beta_{12}^t=\alpha^t$
and \eqref{eq:grow-iterates} give $n\mid t(p^{12}-1)$. Thus
$r^{12}\equiv1\pmod{n/\gcd(n,t)}$. For each $t$ the argument at
the start of Lemma~\ref{lem:grow-residues} gives at most
$2\cdot12^{\omega(n)}$ solutions modulo $n/\gcd(n,t)$, each with
$\gcd(n,t)\le t$ lifts modulo $n$. The number of possible residues
in the dependent case is therefore at most
\[
 \sum_{t\le2d^4}2t\,12^{\omega(n)}
 \ll d^8 12^{\omega(n)}=n^{o(1)}.
\]
Indeed $8\log d+\omega(n)\log12\ll Y+s/Y=o(s)$.
\end{proof}

In the independent case we use the smaller height of a three-variable
relation. In the dependent case Lemma~\ref{grow:dependent} permits
the two-variable relation from Section~\ref{sec:lift}.

\begin{lemma}[Reduction using three conjugates]\label{lem:grow-three}
Among the unramified primitive ideals, all except a set of total
weight at most $n^{19/21+o(1)}H$ satisfy
$\beta_1=\zeta\alpha^{\pm1}$ for a root of unity $\zeta$ of order
at most $2d^4$.
\end{lemma}
\begin{proof}
\emph{Independent triples.}
For each $r\in\mathcal R$ set $J=\lceil n^{1/3}\rceil$ and consider
the $(J+1)^3>n$ triples in $\{0,\ldots,J\}^3$. Two have the same
value of $i_0+i_1r+i_2r^2$ modulo $n$. Fix their difference
$(c_0,c_1,c_2)$ once for this residue, so it is nonzero and
\[
 |c_i|\le J,\qquad c_0+c_1r+c_2r^2\equiv0\pmod n.
\]
For an independent triple the number
$u=\beta_0^{c_0}\beta_1^{c_1}\beta_2^{c_2}-1$ is nonzero,
since its vanishing would give
$\sum_{i=0}^2 c_i[\beta_i]=0$. Lemma~\ref{grow:lift} gives
\[
 1+u\equiv\alpha^{c_0+c_1p+c_2p^2}\equiv1\pmod{w^{A_w}},
\]
because the exponent is a multiple of $n$ and
$\alpha^n\equiv1\pmod{w^{A_w}}$. These congruences hold for signed
exponents since all factors are units. All conjugates have height $H$,
so $h(u)\le3JH+\log2$.

Group these ideals by $(r,\beta_1,\beta_2)$. Within each group $u$
is fixed, and $F=\Q(\alpha,\beta_1,\beta_2)$ has degree at most $d^3$.
There are at most $|\mathcal R|d^2$ groups. Lemma~\ref{grow:contract}, in the form \eqref{eq:grow-contract},
and Lemma~\ref{lem:grow-residues} bound their total weight by
\[
 |\mathcal R|d^4(3JH+\log2)
 \le n^{4/7+1/3+o(1)}H=n^{19/21+o(1)}H,
\]
using $d\le s$ and $H^{-1}\le4d^4$.

\emph{Dependent triples.}
By Lemma~\ref{grow:dependent}, at most $n^{o(1)}$ residues occur.
We now return to the two-variable construction of \eqref{short}.
For each of these residues choose integers $c_0,c_1$, not both zero,
with $|c_i|\le\lceil\sqrt n\rceil$ and $c_0+c_1 r\equiv0\pmod n$.
Then $v_w(\alpha^{c_0}\beta_1^{c_1}-1)\ge A_w$ whenever the
difference is nonzero. Grouping by $(r,\beta_1)$ and applying
\eqref{eq:grow-contract} in $\Q(\alpha,\beta_1)$ bounds the weight
of these nonzero differences by
\[
 n^{o(1)}\cdot d\cdot\frac{d^2}{d}
      (2\lceil\sqrt n\rceil H+\log2)
     \le n^{1/2+o(1)}H.
\]
Here the first factor $d$ counts conjugates, and $d^2/d$ comes
from the degree of the smaller field divided by the normalization
in $\wt_n$. For the remaining ideals the equality
$\alpha^{c_0}=\beta_1^{-c_1}$ implies $|c_0|H=|c_1|H$, so
$|c_0|=|c_1|>0$. Thus $\varsigma=-c_0/c_1\in\{1,-1\}$ and
$\zeta=\beta_1\alpha^{-\varsigma}$ satisfies $\zeta^{c_1}=1$.
Since $\zeta\in\Q(\alpha,\beta_1)$ it has order at most $2d^4$ by the
same totient bound. Adding the two exceptional weights proves the lemma.
\end{proof}

\subsection{Descent to a prime of norm \texorpdfstring{$p$}{p}}
The order of each individual root of unity in Lemma~\ref{lem:grow-three}
has polynomial growth in $d$. Descending separately for each order
keeps the ensuing count of rational primes polynomial in $d$ as well.

\begin{lemma}[Descent for an individual order]\label{grow:descent}
Suppose $\pp\in\pcal_n$ is unramified in $K/\Q$ and its chosen lift
satisfies $\sigma(\alpha)=\zeta\alpha$ for a root of unity $\zeta$
of order $t\le 2d^4$. Then
\[
 p\equiv1\pmod{n/\gcd(n,t)},\qquad p\ge\frac{n}{2d^4}.
\]
For $p\le X$ we have the uniform bound
\[
 a_{\pp}\le 2d^4 XH\exp\big((-\laa+o(1))R\big).
\]
\end{lemma}

\begin{proof}
Set $\theta=\alpha^t$, $F=\Q(\theta)$ and $\mathfrak r=\pp|_F$.
The identity $\sigma(\theta)=\zeta^t\alpha^t=\theta$ implies that
$\sigma$ fixes $F$ pointwise. On the image of $\OO_F/\mathfrak r$
in $\OO_E/w$ it acts both trivially and by $p$th powering.
The roots of $x^p-x$ in $\OO_E/w$ form its prime field, so
$\OO_F/\mathfrak r=\F_p$ under this embedding. In particular
$\N\mathfrak r=p$. As the image of $\alpha$ at $w$ has order $n$,
that of $\theta$ has order $n/\gcd(n,t)$, which divides $p-1$.
Since $p>1$, this gives $p-1\ge n/\gcd(n,t)\ge n/(2d^4)$.

From $1=e(\pp/p)=e(\pp/\mathfrak r)e(\mathfrak r/p)$ we obtain
both $e(\mathfrak r/p)=1$ and $e(\pp/\mathfrak r)=1$. The first
allows the local estimate in $F$ and the second gives equality of
valuations on $F^\times$. In fact
\[
 \theta^n-1=(\alpha^n-1)\sum_{i=0}^{t-1}\alpha^{ni},\qquad
 a_{\pp}\le v_{\pp}(\theta^n-1)=v_{\mathfrak r}(\theta^n-1),
\]
as the sum is integral at $\pp$. For $p\le X$ we have
\[
 s-5Y\le s-\log(2d^4)\le\log p\le2s
\]
since $d\le s$ and $Y=\log s$. Also $\theta$ is a unit at
$\mathfrak r$, has infinite order and satisfies
$[F:\Q]\le d$ and $h(\theta)=tH$. Thus Lemma~\ref{lem:grow-local}
bounds the last valuation by $ptH\exp((-\laa+o(1))R)$. Applying
$t\le2d^4$ and $p\le X$ proves the result.
\end{proof}

We can now sum over the possible orders without needing a common
multiple of those orders.

\begin{proof}[Proof of Theorem~\ref{thm:grow} for rational primes]
Discard the ramified ideals in \eqref{eq:grow-ram} and the exceptional
set of Lemma~\ref{lem:grow-three}. Their combined weight divided by
$\ph(n)H$ is at most
\[
 O(d^6s/n)+2s\,n^{-2/21+o(1)}=o(1),
\]
using $\ph(n)\ge n/(2s)$. The conjugate hypothesis excludes
$\beta_1=\zeta\alpha^{-1}$, so Lemma~\ref{grow:descent} applies to
every remaining ideal. Write $\mathcal S$ for those with $p\le X$.

For each $t$ the number of integers $p>1$ up to $X$ congruent to
$1$ modulo $n/\gcd(n,t)$ is
$\lfloor (X-1)\gcd(n,t)/n\rfloor\le Xt/n$. Therefore the number of
rational primes below the ideals in $\mathcal S$ is at most
\[
 \frac Xn\sum_{t=1}^{2d^4}t
 =\frac Xn\,d^4(2d^4+1)\ll d^8\frac Xn .
\]
At each candidate prime
$\sum_{\pp\mid p}\log\N\pp=(\log p)\sum_{\pp\mid p}f_{\pp}
\le d\log p$. Using the bound on $a_{\pp}$ from
Lemma~\ref{grow:descent} yields
\begin{align*}
 \frac{\wt_n(\mathcal S)}{\ph(n)H}
 &\ll \frac{d^8X}{n}\frac{2d^4 XH}{d\ph(n)H}
              \,d\log X\,\exp\big((-\laa+o(1))R\big)\\
 &\ll d^{12}\frac{n\log X}{\ph(n)}
                 \exp\big((2c-\laa+o(1))R\big).
\end{align*}
The prefactor is at most $4s^{14}=\exp(o(R))$ by
Lemma~\ref{grow:scales}. Since $2c<\laa$, the right-hand side
tends to zero. Adding the discarded contribution proves the
rational-prime assertion.
\end{proof}

\section*{Use of artificial intelligence}
OpenAI ChatGPT and Codex assisted with mathematical arguments, literature
searches, computational verification and drafting.

\end{document}